\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\abcproof}[2]{\hfill\textup{\small\hyperlink{proof.#1}{Proof in Section~\ref*{#2}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]
\title[Divisibility failures at marked points]{Counting divisibility failures at marked points of the projective line}
\hypersetup{pdftitle={Counting divisibility failures at marked points of the projective line},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
Fix distinct rational marks on the projective line over a number field. We count points by the primes at which a prescribed order fails to divide the local intersection multiplicity. For powers of a common prime and total orbifold weight greater than two, the count grows at most exponentially in the number of permitted primes and collision primes of at most five marks. The constants are uniform in the exponents. A covering argument treats mixed orders and separates the cost of two varying exceptional sets.

Averaging over squarefree supports gives a different problem, since each point contributes to every support containing its failures. When the available prime-power tests can omit each mark in turn, we obtain power-saving asymptotics for all positive integral moments and identify the limiting law. For the signatures \((2,2,2,3)\) and \((2,2,3,3)\) no primary test has sufficient weight. For fixed marks we nevertheless obtain unconditional moments of orders \(0.5024\) and \(0.5036\), respectively, without a height cutoff. The argument combines genus-two twists, quadratic class groups and a spherical cap estimate. For exact divisibility in either signature, restricting the relative height to a fixed multiple of the failure product raised to an exponent below one gives asymptotics for every positive integral moment. We also quantify the cost of varying the collision primes. A separate application to weak multiplicity conditions on progressions uses an explicit seven-full height hypothesis.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Consider a reduced fraction \(a/b\) and the mark \(0\). A prime \(\ell\) dividing \(a\) to order three meets the lower bound of two on positive orders, yet it fails the divisibility test of order two. A prime dividing the same numerator to order four passes both tests. This elementary distinction persists for any collection of marks over a number field. The divisibility condition is the Darmon condition, and its weaker counterpart is the Campana condition. We study how often the tests can fail when the permissible primes vary.

There are two natural ways to count. One can order points by the product of the norms of the primes where a test actually fails. Alternatively, one can choose a finite set of permitted primes and count the points whose failures it contains. In the second problem a point with very few failures can enter many different counts. Keeping track of this multiplicity leads to a limiting law and, in some cases, to asymptotics for all integral moments.

Darmon and Granville \cite[Sections 2--3]{dgmarks} used covers and finiteness of rational points to study superelliptic and generalized Fermat equations. Our quantitative problem allows the exceptional primes and the marks to move. The uniform rational-point theorem of Dimitrov, Gao and Habegger \cite[Theorem 1.1]{dghmarks} reduces the count on each cover to bounding a rank. A fixed field trivializing torsion would depend on the marks. We instead place this torsion in a controlled extension. The argument with cyclic subcovers is related to the torsion filtration of Rasmussen and Tamagawa \cite{rt} for cyclic covers. We give the required finite-level argument for Galois covers with a \(p\)-group of rational deck transformations.

\subsection{Notation and main results}
Let \(F\) be a number field of degree \(d_F=[F:\Q]\), with ring of integers \(\mathcal O_F\). We identify a finite place \(v\) with its prime ideal, write \(Nv=\#(\mathcal O_F/v)\), and normalize \(\operatorname{ord}_v\) to have value group \(\Z\). For a nonzero integral ideal \(\mathfrak a\) we write \(N\mathfrak a=\#(\mathcal O_F/\mathfrak a)\). Throughout the paper a support is a finite set of finite places unless explicitly stated otherwise. Put
\[
 R(U)=\prod_{v\in U}Nv,\qquad R(\varnothing)=1,\qquad
 \Lambda(x)=1+\log x\quad(x\ge1).
\]
Logarithms are natural unless indicated otherwise. All constants in \(\ll\) and \(O(\,\cdot\,)\) are independent of the counting variables. Their uniformity in the arithmetic data is specified in each statement.

Fix a finite set \(S\) of finite places where the tests are ignored. Choose distinct marks \(m_1,\ldots,m_r\in\mathbb P^1(F)\). We count \(P\in\mathbb P^1(F)\setminus\{m_1,\ldots,m_r\}\). At \(v\) choose coordinates \(P=[x:y]\), \(m_i=[s_i:t_i]\) primitive over the local ring, meaning that the minimum valuation in each pair is zero. The intersection order is
\[
 e_i(v)=\operatorname{ord}_v(xt_i-ys_i).
\]
Each change of primitive coordinates multiplies the determinant by a unit. Thus \(e_i(v)\) is a well-defined nonnegative integer, positive precisely when the two reductions agree. For an index set \(I\) let \(\Delta_I\) consist of the places where two distinct marks of \(I\) have the same reduction. Finiteness follows by clearing denominators in the finitely many nonzero determinants. The same argument shows that for fixed \(P\) only finitely many \(e_i(v)\) are positive.

For an order list \(\mathbf d=(d_i)_{i=1}^r\) of positive integers define the weight, the actual support and its norm by
\[
 \begin{aligned}
 w(\mathbf d)&=\sum_{i=1}^r(1-1/d_i),&
 T_{\mathbf d}(P)&=\{v\notin S:\ \exists i,\ d_i\nmid e_i(v)\},\\
 R_{\mathbf d}(P)&=R(T_{\mathbf d}(P)),&
 N_{\mathbf d}(T)&=\#\{P:T_{\mathbf d}(P)\subseteq T\}.
 \end{aligned}
\]
We call the order list hyperbolic if \(w(\mathbf d)>2\). An entry equal to one imposes no condition. The permitted set \(T\) may meet \(S\), even though \(T_{\mathbf d}(P)\) never does. This convention matters when we average over \(T\).

Why is two the relevant threshold? For a connected cover of smooth projective curves of degree \(n\) with ramification index \(d_i\) at every geometric point over \(m_i\) and no other branch values, the Riemann--Hurwitz formula gives
\[
 2g-2=-2n+\sum_i(n/d_i)(d_i-1)
       =n\bigl(w(\mathbf d)-2\bigr).
\]
Hence a hyperbolic list leads to a curve of genus at least two. The difficulty in a uniform estimate is to keep both the genus and the arithmetic cost of the lift under control. The next theorem does this even when the exponents and the positions of the marks vary.

\begin{introtheorem}[Uniform count by failed divisibility]\label{markmain}
Let \(p\) be prime and let each \(d_i\) be a power of \(p\). Suppose \(w(\mathbf d)>2\). For any sublist \(I\) of at most five marks with \(w(\mathbf d_I)>2\), put \(b=|S\cup\Delta_I|\). Such a sublist always exists. There are constants \(C,A\ge1\) depending only on \(F,p\) such that for every finite set \(T\) of finite places and \(Y\ge1\),
\begin{align*}
 \#\{P:T_{\mathbf d}(P)\subseteq T\}&\le C^{1+b+|T|},\\
 \#\{P:R_{\mathbf d}(P)\le Y\}&\le C^{1+b}Y(1+\log Y)^A.
\end{align*}
Both counts are over \(\mathbb P^1(F)\) off the marks.
\abcproof{markmain}{marks}
\end{introtheorem}

A mixed order can impose conditions at several distinct primes. If part of each order is satisfied away from a fixed set, we first absorb that part by a cover. The remaining conditions upstairs then involve a single prime. The roles of the two factors are different even if they share a prime divisor.

\begin{introtheorem}[Mixed orders with a fixed part]\label{mixfixed}
Fix the field, the marks and \(S\). Let \(d_i=b_i p^{a_i}\) with \(b_i\ge1,\ a_i\ge0\) integers and \(p\) a single prime. After deleting ones, suppose the list \(\mathbf b\) is empty, consists of two equal entries or has length at least three. Suppose \(w(\mathbf d)>2\). On the set of \(P\in\mathbb P^1(F)\) off the marks with \(T_{\mathbf b}(P)=\varnothing\), one has
\begin{align*}
 \#\{P:T_{\mathbf d}(P)\subseteq T\}&\le C^{1+|T|},\\
 \#\{P:R_{\mathbf d}(P)\le Y\}&\le CY(1+\log Y)^A
\end{align*}
for all finite \(T\) and \(Y\ge1\), with constants depending on \(F,S,p\), the marks and \(\mathbf b\), uniformly in the exponents \(a_i\). There is no coprimality condition on \(b_i,p\).
\abcproof{mixfixed}{fixed}
\end{introtheorem}

A useful feature of Theorem~\ref{markmain} is the dependence on the \emph{number} of collision primes. In a progression, two positions collide modulo a prime exactly when their difference vanishes modulo that prime. We can therefore average the collision cost over translated patterns of indices. For a rational prime \(\ell\) and a nonzero integer \(n\), let \(v_\ell(n)\) denote the exponent of \(\ell\) in \(|n|\).

\begin{introcorollary}[Sparse progressions]\label{sparse}
Let \(p\) be prime, \(a\ge1\) an integer and \(d=p^a\). Put \(k=5,4,3\) according as \(d=2,\ d=3,\ d\ge4\). Let \(a_0,b_0\) be relatively prime integers with \(b_0\ne0\). For an integer \(M\ge2\), count indices \(0\le i\le M\) with \(a_0+ib_0\ne0\) and every prime order of that integer divisible by \(d\) outside a common finite set \(U\). Their number \(h\) satisfies
\[
 h\le C^{1+|U|} M^{1-1/k}(1+\log M)^A,
\]
where \(C,A\) depend only on \(p\). If the prime orders of \(b_0\) are also divisible by \(d\) off \(U\), the estimate holds with \(k\) replaced by \(k-1\).
\abcproof{sparse}{sparsesection}
\end{introcorollary}

This application concerns divisibility at every prime outside \(U\). The progression estimates of Pineda Montoya \cite[Section 2]{primeorders} and the conditional classifications in \cite[Theorems 1.1--1.2]{fourthfull} address lower bounds on positive orders under height hypotheses. The distinction is important for the weak Campana conditions studied in \cite{weakcamp}. Section~\ref{sec:octic} returns to these weaker conditions under a seven-full height bound, denoted by \textup{(SH)} and stated in Section~\ref{externalSH}. It uses the explicit octics of \cite{octheight,octgeom}, also considered in \cite{companion}. All the geometry needed here is proved in Section~\ref{octicgeometry}. Theorems~\ref{markmain} and~\ref{mixfixed} and Corollary~\ref{sparse} require no such height bound.

\subsection{Moving both sets of exceptions}
If the preliminary divisibility tests also fail at varying places, the field of the first lift need no longer be fixed. We distinguish the support \(T_0\) allowed for these tests from the support \(T\) allowed for the full list. Because \(b_i\mid d_i\), the actual failures satisfy \(T_{\mathbf b}(P)\subseteq T_{\mathbf d}(P)\). We impose no nesting condition on the two permitted sets.

\begin{introtheorem}[Two moving supports]\label{markmobile}
Keep the data and order hypotheses of Theorem~\ref{mixfixed}, now allowing \(T_{\mathbf b}(P)\) to vary. For arbitrary finite \(T_0,T\) and real \(Z,Y\ge1\),
\begin{align*}
 \#\{P:T_{\mathbf b}(P)\subseteq T_0,\ T_{\mathbf d}(P)\subseteq T\}
 &\le C^{1+|T|}R(T_0)^B,\\
 \#\{P:R_{\mathbf b}(P)\le Z,\ R_{\mathbf d}(P)\le Y\}
 &\le CY(1+\log Y)^A Z^B .
\end{align*}
The constants have the same uniformity as in Theorem~\ref{mixfixed}. In particular one may allow \(Z=(1+\log Y)^M\) for any fixed \(M\), still with only a logarithmic power lost over \(Y\).
\abcproof{markmobile}{mobileproof}
\end{introtheorem}

There is a version uniform in the positions and orders for any fixed finite set of prime factors, given in Corollary~\ref{mixedfinite}. In Corollary~\ref{mixedum} we also isolate the conditional improvement from the following estimate. Write \(\mathcal N_D(m)\) for the number of subfields of \(\overline{\Q}\) of degree at most \(D\) unramified at every rational prime not dividing the positive integer \(m\). We denote by \textup{(UF)} the assertion that, for every \(D\ge1\) and \(\eta>0\),
\[
 \mathcal N_D(m)\ll_{D,\eta}m^\eta .
\]
For the two shortest mixed signatures, a different approach avoids this input. In each signature the preliminary cover is multiquadratic, so its contribution can be estimated on average. Here and below a double mark has order two and a triple mark has order three. Whenever the short signatures are compared in order, the first is \((2,2,2,3)\) and the second is \((2,2,3,3)\).

\begin{introtheorem}[A moment over all supports]\label{markmoment}
Let \(I\) consist of four distinct marks at which the respective orders are multiples of \((2,2,2,3)\) or \((2,2,3,3)\), up to permutation. Put \(V=S\cup\Delta_I\). For each \(\epsilon>0\) there exist \(\delta>0\) and \(A,C\ge1\) depending only on \(F,\epsilon\) such that
\[
 \sum_{R(T)\le Y} N_{\mathbf d}(T)^\delta
 \le C R(V)^\epsilon Y(1+\log Y)^A \qquad(Y\ge1).
\]
Thus for fixed marks and \(S\), for every \(H>0\) the count is at most \((1+\log Y)^{B_H}\) outside \(O_H(Y/(1+\log Y)^H)\) supports of product at most \(Y\), with \(B_H\) allowed to depend on \(F\). This is a statement about permitted sets of primes, with no height cutoff.
\abcproof{markmoment}{momentproof}
\end{introtheorem}

Theorem~\ref{markmoment} uses the average of quadratic \(3\)-class numbers of Datskovsky and Wright. Its mixed signatures include the boundary of the method based on a single prime downstairs. For \((2,2,2,3)\) the two primary weights are \(3/2\) and \(2/3\). Neither exceeds two.

\subsection{A first moment with an explicit constant}
We now ask when the mean has an asymptotic with a finite leading constant. For fixed marks and \(S\), write \(T(P)=T_{\mathbf d}(P)\) whenever the exact divisibility rule is in force. The incidence identity
\[
 \sum_{R(T)\le Y}N_{\mathbf d}(T)
 =\sum_{P:\,R(T(P))\le Y}\#\{T:T\supseteq T(P),\ R(T)\le Y\}
\]
explains why a saving in the number of points of bounded actual support is useful. The following choice of sublists produces that saving even when different prime powers must be used on different sublists.

 A test consists of a subset \(I\) and a prime \(p_I\) for which the orders \(p_I^{v_{p_I}(d_i)}\), \(i\in I\), have weight greater than two. A finite collection of tests may use different primes. Give them nonnegative real weights \(\lambda_I\) summing to one and define
\[
 \alpha=\max_i\sum_{I\ni i}\lambda_I.
\]
Repeated subsets are allowed, with the sums taken over the indexed collection. Let \(\zeta_F\) denote the Dedekind zeta function and put \(\rho_F=\operatorname{Res}_{z=1}\zeta_F(z)\).

\begin{introtheorem}[Support asymptotic]\label{supportmean}
If \(\alpha<1\) then
\[
 \#\{P:R(T(P))\le Y\}\ll Y^\alpha(1+\log Y)^A.
\]
For every
\(\max(\alpha,1/2,1-1/d_F)<\theta<1\) one has
\[
 \sum_{R(T)\le Y}N_{\mathbf d}(T)
 =\frac{\rho_F}{\zeta_F(2)}Y
 \sum_{P}\prod_{v\in T(P)}(1+Nv)^{-1}
 +O_\theta(Y^\theta).
\]
The sum over points converges and is positive. Every positive integral moment of \(N_{\mathbf d}(T)\) has the analogous asymptotic, with ordered tuples of points and the union of their supports in the constant. Here \(T\) ranges over all finite sets of finite places, including places in \(S\).
\abcproof{supportmean}{supportmeanproof}
\end{introtheorem}
The local factor in the constant is the probability that a squarefree ideal contains \(v\), in the limiting model. For an ordered tuple of points the required primes form a union. This is why a repeated failure at the same prime contributes only one factor. A collection with \(\alpha<1\) exists precisely when each mark can be omitted by at least one test. Indeed, give equal weight to one such test for each mark. Conversely, if every positive-weight test contains a given mark, its inclusion weight is one.

For \(r\ge3\) marks of common order four one may take \(\alpha=3/r\) by using all triples. With order two the corresponding fraction is \(5/r\) for \(r\ge5\). Thus the strict inequality requires at least four marks in the first construction and at least six in the second. For a genuinely mixed example take five marks of order two and four of order three. Each block is a test and equal weights give \(\alpha=1/2\). The hypothesis is substantive. The two minimal mixed lists in Theorem~\ref{markmoment} have no such test. We give a separate first-moment estimate for a specified subcollection of their supports below.

\subsection{All supports with an intrinsic height condition}
For the two short signatures every single-prime projection loses hyperbolicity. A different way to control the number of points is to compare the height of each point with the cost of its own failures. This permits averages over the same collection of supports as before.

Use the relative multiplicative height. For \(P=[x:y]\) choose any nonzero coordinate pair in \(F^2\), put \(\mathfrak a=x\mathcal O_F+y\mathcal O_F\), and extend ideal norms multiplicatively to fractional ideals. Then
\[
 H_F(P)=\frac{\prod_{\sigma:F\hookrightarrow\mathbb C}
             \max\{|\sigma x|,|\sigma y|\}}{N\mathfrak a}.
\]
Conjugate embeddings are counted separately. Scaling the pair multiplies numerator and denominator by the same absolute field norm. Thus \(H_F\) is well defined and equals the \(d_F\)-th power of the absolute multiplicative height. Fix \(B_0\ge1\) and \(\beta\ge0\). Put
\[
 \mathcal P_\beta=\{P:H_F(P)\le B_0 R(T(P))^\beta\},\qquad
 N_\beta(T)=\#\{P\in\mathcal P_\beta:T(P)\subseteq T\}.
\]
The height comparison uses the actual failures of the point, independently of the permitted set \(T\). Points are still required to avoid all the marks.

\begin{introtheorem}[Moments for the two shortest lists]\label{heightseven}
Take fixed distinct marks with orders \((2,2,2,3)\) or \((2,2,3,3)\). In either list one may replace divisibility by three at any mark of order three by the condition that positive orders be at least three. With \(T(P)\) defined by the chosen tests, for \(Y\ge1\) and \(\epsilon>0\),
\[
 \#\{P\in\mathcal P_\beta:R(T(P))\le Y\}\ll_\epsilon
 \begin{cases}
 Y^{(2+\beta)/3+\epsilon}&(2,2,2,3),\\
 Y^{(1+\beta)/2+\epsilon}&(2,2,3,3).
 \end{cases}
\]
In particular for every \(0\le\beta<1\), the first moment over all permitted supports has a power-saving asymptotic. More generally let \(j\ge1\) be integral and assume
\[
 \beta<1/j\quad\text{for }(2,2,2,3),\qquad
 \beta<3/(2j+1)\quad\text{for }(2,2,3,3),
\]
respectively. Then for some \(\delta>0\)
\[
 \sum_{R(T)\le Y}N_\beta(T)^j
 =\frac{\rho_F Y}{\zeta_F(2)}
  \sum_{(P_1,\dots,P_j)\in\mathcal P_\beta^j}
  \prod_{v\in\bigcup_i T(P_i)}(1+Nv)^{-1}
  +O(Y^{1-\delta}).
\]
The series converges. Its value is positive whenever \(\mathcal P_\beta\) is nonempty.
\abcproof{heightseven}{heightproofseven}
\end{introtheorem}

This result covers every permitted support for the specified subfamily. Theorem~\ref{markmoment} instead counts points of arbitrary height for its divisibility lists. The two restrictions are different. The argument below also allows additional marks. It uses factorizations of differences of powers in extensions of bounded degree and requires neither a class-group moment hypothesis nor \textup{(SH)}.

\subsection{A height bound using the failures at each mark}

The same norm of the union can arise from quite different configurations. For instance, in the first short signature the failures might all occur at one double mark, or might be distributed nearly evenly among the three double marks. A pair of forms that is useful in the first case can be less efficient in the second. We retain one cost per mark so that the choice of forms may depend on the point.

Fix \(r\ge2\), \(d_i\ge2\). At each place off \(S\) accept order zero and any prescribed subset of orders at least \(d_i\). Write \(D_i(P)\) for the product of the norms of the actual failures at mark \(i\) off \(S\) and off the fixed set of collisions. Thus
\[
 R=\prod_i D_i(P)\le R(T(P))\ll R .
\]
The permitted supports and \(T(P)\) itself still use the original \(S\). Here \(T(P)\) records failures of the prescribed local tests. The scalar \(R\) without an argument in this subsection omits collisions, whereas \(R(T(P))\) includes them. To describe the contribution of a failed test, put \(w_i=1-1/d_i\). Use the following finite set of distinct vectors \((a,\mathbf b)\) of exponents, with unspecified \(b_i\) equal to zero. These \(b_i\) are real costs, unrelated to the integer factors of Theorem~\ref{mixfixed}.
\begin{itemize}
\item For \(i\ne k\), use \(a=1/d_i+1/d_k,\ b_i=w_i,\ b_k=w_k\).
\item For distinct \(i,l,k\), use \(a=1/d_k,\ b_i=b_l=1,\ b_k=w_k\) if a single integer \(g\ge2\) divides every accepted positive order at both \(i,l\) at every place off \(S\). One witness \(g\) suffices for each triple.
\end{itemize}
The first choice counts two values of independent linear forms. The second uses a factorization of a difference of \(g\)-th powers. Put \(a_*=\min a\) over these choices. For an integer \(j\ge1\) define
\[
 L_j(P)=\max_{(a,\mathbf b)}
 \left(\prod_{i=1}^r D_i(P)^{1-b_i}\right)^{1/(a+(j-1)a_*)}.
\]
The maximizing estimate may vary with the point.

\begin{introtheorem}[Moments with separate costs at the marks]\label{localcut8}
For \(0<\delta<1\), put
\[
 \mathcal A=\{P:H_F(P)\le B_0 L_j(P)^{1-\delta}\},\qquad
 N_{\mathcal A}(T)=\#\{P\in\mathcal A:T(P)\subseteq T\}.
\]
For every integer \(1\le m\le j\) and
\[
 \max\left\{\frac{2(1-\delta)}{2(1-\delta)+\delta a_*},
               \frac12,1-\frac1{d_F}\right\}<\theta<1
\]
one has
\[
 \sum_{R(T)\le Y} N_{\mathcal A}(T)^m
 =\frac{\rho_F Y}{\zeta_F(2)}
 \sum_{(P_1,\ldots,P_m)\in\mathcal A^m}
 \prod_{v\in\bigcup_iT(P_i)}(1+Nv)^{-1}+O_\theta(Y^\theta).
\]
The series converges. Sample \(T\) uniformly from \(R(T)\le Y\). In the limit include each finite place independently with probability \(1/(1+Nv)\) and count the points of \(\mathcal A\) whose actual support is contained in this random set. As in Corollary~\ref{random6}, the limit is almost surely finite. For probability laws \(\mu,\nu\) we use \(d_{\rm TV}(\mu,\nu)=\sup_E|\mu(E)-\nu(E)|\), over measurable events \(E\). The total variation error and the errors in normalized moments of real orders \(0<t\le j\) are \(O(\exp(-c\sqrt{\log Y\log\log Y}))\) for some \(c>0\) as \(Y\to\infty\).
\abcproof{localcut8}{localcutproof8}
\end{introtheorem}

For both short lists \(L_1\ge R\), and one can have \(L_1=R^3\) at the level of the cost vector. Proposition~\ref{costfaces8} describes precisely the proportions giving equality at the lower end. For \(j\ge2\) the uniform ranges in Theorem~\ref{heightseven} extend to
\[
 \beta<\frac{11}{5j+9}\quad\text{and}\quad
 \beta<\frac{15}{7j+11},
\]
respectively. These bounds use even the simple pair estimates together with a smaller height exponent for subsequent points.

\subsection{All heights on every subset of a random support}
An average over supports also gives simultaneous information about their subsets. The distinction matters because a bound in terms of the sampled support alone can be much too large for a small subset. We divide each subcount by a logarithmic weight at its own scale and keep the largest ratio.

Keep the hypotheses of Theorem~\ref{markmoment} with fixed data. For finite supports put \(N(U)=N_{\mathbf d}(U)\), and let \(T_Y\) be uniform among \(T\) with \(R(T)\le Y\). Let \(\mathcal T\) include each finite place independently with probability \(1/(1+Nv)\). For any set \(W\) of finite places and real \(B>0\), define
\[
 Z_B(W)=\sup_{U\subseteq W,\ U\ {\rm finite}}
          \frac{1+N(U)}{\Lambda(R(U))^B}.
\]
The empty subset is included. This statistic tests all heights and every finite subset at its own norm scale. To specify a maximizing witness, fix an enumeration of the finite sets of finite places and break ties by the earliest in the enumeration.

\begin{introtheorem}[Simultaneous control of all subsets]\label{maximal9}
Fix any \(\delta,A>0\) for which the estimate of Theorem~\ref{markmoment} holds. If \(\xi=B\delta-A-1>0\), then \(Z_B(\mathcal T)\) is finite and attained almost surely. Its \(\delta\)-moment and the \(\delta\)-moments of \(Z_B(T_Y)\) are bounded uniformly in \(Y\). As \(Y\to\infty\), the total variation distance between their laws and the absolute differences of their respective moments of each real order \(0<t\le\delta\) are
\[
 O_{B,t}\big((\log Y\log\log Y)^{-\xi/2}\big).
\]
The same total variation rate holds for the joint law with the chosen maximizing subset. In either model, the probability that there is any finite subset \(U\) with \(R(U)>L\) and \(1+N(U)>\Lambda(R(U))^B\) is \(O_B(\Lambda(L)^{-\xi})\) for \(L\ge1\).
\abcproof{maximal9}{maxproof9}
\end{introtheorem}
This differs from controlling just the count for \(T_Y\), since large \(Y\) does not weaken the bound for small subsets. It does not give an unrestricted first moment of \(N(T_Y)\).

\subsection{A genus-two reduction for the shortest signatures}
For all-height moments the central question is how often a quadratic field arising in the first lift has large cubic torsion. The three double marks in the first signature provide three choices of a pair. Fixing a pair separates the number of cubic twists from the ranks of their Jacobians. One can therefore leave a different conductor unrestricted for each point.

Here the four marks, indexed by \(I=\{1,2,3,4\}\), and \(F,S\) are fixed and the tests are exact divisibilities with the orders displayed in Theorem~\ref{markmoment}. In this fixed setting let \(V\) be the union of \(S,\Delta_I\) and the places above two and three. Write \(\operatorname{Cl}(K)\) for the ideal class group of a number field \(K\), and \(A[n]\) for the subgroup of an abelian group \(A\) annihilated by \(n\). Write \(U_i(P)\) for the failed tests at double mark \(i\) outside \(V\). These sets are pairwise disjoint. For any finite set \(W\) disjoint from \(V\) put
\[
 G(W)=\max\Big(\{1\}\cup
 \{|\operatorname{Cl}(K)[3]|: [K:F]=2,\ 
    \{v\notin V:v\text{ ramifies in }K\}=W\}\Big).
\]
This maximum is finite by the square-class count. For three doubles use the three edges \(e=\{i,j\}\) among them and put \(G_e(P)=G(U_i(P)\cup U_j(P))\). Given \(B,H\ge1\), let \(N^{[2]}_{H,B}(T)\) count the permitted points for which at least two edges satisfy
\[
 G_e(P)\le H\Lambda(R(U_i(P)\cup U_j(P)))^B .
\]
There is no bound on the third edge. The test uses the maximum over fields of the indicated conductor, including fields not generated by the particular point.

\begin{introtheorem}[Leaving a conductor unrestricted]\label{twoedges10}
Over every fixed number field \(F\), for \((2,2,2,3)\) and any fixed \(B\ge1\), there are \(a,A>0\) such that
\[
 \sum_{R(T)\le Y}N^{[2]}_{H,B}(T)\ll_B H^a Y\Lambda(Y)^A
 \qquad(H,Y\ge1).
\]
There is no height restriction.
\abcproof{twoedges10}{genustwoproof10}
\end{introtheorem}

We isolate a stronger input. Write \textup{(UM2)} for a uniform bound, depending on \(F\) and the fixed marks, for the numbers of \(F\)-points of the smooth genus-two curves constructed in Lemma~\ref{twists10}. Uniform Mordell in genus two over \(F\) suffices, as in the external declaration \cite{umtwo10}. We distinguish this input from the established rank-dependent bound in \cite{dghmarks}. Neither \textup{(UF)} nor a height bound enters the next implication.

\begin{introtheorem}[Moments from genus-two uniformity]\label{conditional10}
Assume \textup{(UM2)}. Over any fixed number field, for the signature \((2,2,3,3)\) one has \(N_{\mathbf d}(T)\le C^{1+|T|}\). For \((2,2,2,3)\) and each real \(0<s\le3/2\),
\[
 \sum_{R(T)\le Y} N_{\mathbf d}(T)^s\ll_s Y\Lambda(Y)^{A_s}.
\]
For \((2,2,3,3)\) this estimate holds for all \(s>0\). These estimates have no class-group filter and include all heights. They hold as upper bounds also when additional tests are imposed or the orders are replaced by multiples.
\abcproof{conditional10}{genustwoproof10}
\end{introtheorem}
The unrestricted first-moment conclusion here is an upper bound with logarithmic loss. It does not assert the convergent-constant asymptotic of Theorem~\ref{supportmean}. For each available \(s\), the conclusions of Theorem~\ref{maximal9} apply under the same input with \(\delta=s\) and \(A=A_s\), since its proof uses just the displayed moment and the prime-set comparison.

\subsection{Determinants at the failed primes}
A height restriction gives a second way to avoid estimates for large class groups. Several points reducing to one lifted mark force a determinant of their coordinates to be divisible by a high power of the local prime. The product formula converts this divisibility into a restriction on the number of points. The weights below reflect how much divisibility is available at a double or triple mark.

Use exact divisibility for the four marks of either short signature. Omit the fixed collisions in the products, as in Theorem~\ref{localcut8}. Let \(D_2^*\) be the product of the \(D_i(P)\) at the double marks and \(D_3^*\) that at the triple marks. Define
\[
 W(P)=
 \begin{cases}
 D_2^*(D_3^*)^2 & (2,2,2,3),\\
 \max\{(D_2^*)^{1/2}D_3^*,(D_2^*)^{3/2}(D_3^*)^{1/2}\}
 &(2,2,3,3).
 \end{cases}
\]
The next estimate allows every class group, even if all three conductors tested in Theorem~\ref{twoedges10} have large class groups.

\begin{introtheorem}[All moments from local determinants]\label{conic11}
For fixed \(B_0\ge1\), let \(\mathcal B=\{P:H_F(P)\le B_0 W(P)\}\) and let \(N_{\mathcal B}(T)\) count its points with \(T(P)\subseteq T\). Then
\[
 N_{\mathcal B}(T)\le C^{1+|T|},\qquad
 \sum_{R(T)\le Y}N_{\mathcal B}(T)^s\ll_s Y\Lambda(Y)^{A_s}
 \quad(s>0).
\]
For every fixed \(0<\delta<1\), restrict further to
\[
 \mathcal B_\delta=\{P\in\mathcal B:H_F(P)\le B_0 L_1(P)^{1-\delta}\}.
\]
For this one set, independent of the moment order, the power-saving asymptotic of Theorem~\ref{localcut8} holds for every positive integral moment, with an exponent \(\theta<1\) possibly depending on the order. The same conclusion holds on \(\mathcal P_\beta\) for
\[
 0\le\beta<1\quad (2,2,2,3),\qquad
 0\le\beta\le5/6\quad (2,2,3,3).
\]
\abcproof{conic11}{detproof11}
\end{introtheorem}

Theorem~\ref{conic11} uses a height bound. Theorem~\ref{twoedges10} allows every height. Proposition~\ref{mordell11} specializes the external declarations in \cite{umtwo10,bridgecurve11} to Theorem~\ref{conditional10}.

\subsection{Determinants on a fixed covering curve}
Sections of increasing degree on the covering curve can detect coincidences that a determinant on the preliminary conic misses. The gain in height is paid for by counting the twists on which the sections are evaluated. This trade-off differs for the two signatures.

Keep the exact tests and fixed data of Theorem~\ref{conic11}. Write \(D= D_2^*D_3^*\) and distinguish the following two heights, according to the signature:
\[
 Z(P)=
 \begin{cases}
   (D_2^*)^3(D_3^*)^2 &(2,2,2,3),\\
   (D_2^*)^{3/2}D_3^* &(2,2,3,3).
 \end{cases}
\]
For fixed \(0\le\epsilon<1\), let \(N_\epsilon^\circ(T)\) count permitted points satisfying \(H_F(P)\le B_0 Z(P)^{1-\epsilon}\).

\begin{introtheorem}[Moments on the two mixed covers]\label{fixedcover12}
Without a uniformity hypothesis on genus-two curves or a class group filter,
\[
 \sum_{R(T)\le Y} N_\epsilon^\circ(T)^s\ll_s Y\Lambda(Y)^{A_s}
\]
for \(0<s\le3/2\) in the first signature and for every \(s>0\) in the second. The constants can depend on \(\epsilon\) and the fixed data. In particular one may use any fixed exponent \(0\le\beta\le2\) in the first signature and \(0\le\beta\le1\) in the second in the definition of \(\mathcal P_\beta\).

In the second signature every positive integral moment on the same \(\mathcal P_\beta\), \(0\le\beta<1\), has the power-saving asymptotic of Theorem~\ref{heightseven}. More generally the asymptotic holds for the points of the second signature satisfying both
\[
 H_F(P)\le B_0 Z(P)^{1-\epsilon},\qquad
 H_F(P)\le B_0 L_1(P)^{1-\delta}\quad(0<\delta<1).
\]
\abcproof{fixedcover12}{fixedproof12}
\end{introtheorem}
The first estimate concerns moments with a logarithmic loss. Only the second signature has the necessary pointwise bound up to a logarithm from this argument. The gain over the conic estimate comes from using sections of increasing degree on the full mixed cover.

\subsection{Simultaneous cubic lifts and explicit moment ranges}
The four branch points on the preliminary rational curve provide three independent ratios of linear forms modulo cubes. Adjoining one cubic root uses only part of this information. Each additional independent equation increases the degree of the cover by a factor of three, while also increasing the number of possible twists.

Keep the fixed exact data of Theorem~\ref{fixedcover12}. In this subsection \(r\) counts independent cubic equations, while the number of original marks remains four. Number the
signatures in the order \((2,2,2,3)\), \((2,2,3,3)\). Define
\[
 Z_r(P)=\left\{
 \begin{array}{ll}
  ((D_2^*)^3(D_3^*)^2)^{3^{r-1}} &\text{in the first case},\\
  ((D_2^*)^{3/2}D_3^*)^{3^{r-1}} &\text{in the second}.
 \end{array}\right.
\]
For \(r=1,2,3\) let \(M_r(T)\) count the permitted points
with \(H_F(P)\le B_0 Z_r(P)\). The index counts independent
cubic equations on a conic or a line.

\begin{introtheorem}[The full cubic system at the four branches]\label{two13}
For every fixed number field and either signature,
\[
 \sum_{R(T)\le Y}M_r(T)^s\ll_s Y\Lambda(Y)^{A_s}
\]
whenever \(0<s\le3/(2r)\) in the first case or \(s>0\) and
\((r-1)s\le1\) in the second. The following pairs give respectively
an admissible height exponent \(\beta\) for \(\mathcal P_\beta\)
and the upper endpoint of the moment range:
\[
\begin{array}{c|ccc}
 &r=1&r=2&r=3\\ \hline
 (2,2,2,3)&(2,3/2)&(6,3/4)&(18,1/2)\\
 (2,2,3,3)&(1,\infty)&(3,1)&(9,1/2).
\end{array}
\]
Here infinity means every fixed finite positive order.
\abcproof{two13}{mixedproof13}
\end{introtheorem}
The gain in height reduces the available moments. The first
column is included for comparison with Theorem~\ref{fixedcover12}.

To remove the height cutoff we use repulsion of rational points in the Mordell--Weil lattice. The estimate now depends on the rank through a spherical code bound. The following constant records its exponential rate in base three. Set
\[
 x_*=(\sqrt2-1)/2,\qquad
 \ell_*=\frac{(1+x_*)\log(1+x_*)-x_*\log x_*}{\log 3}.
\]
Fix any \(\ell>\ell_*\). Here \(\ell_*\) is about \(0.50364\).

\begin{introtheorem}[A fixed-data exponent without a height restriction]\label{small13}
For the full counts of the same fixed data,
\[
 \sum_{R(T)\le Y}N_{\mathbf d}(T)^s\ll_s Y\Lambda(Y)^{A_s}
 \quad\text{if}\quad
 \begin{cases}
 0<s\le 3/(2(1+4\ell)) & (2,2,2,3),\\
 0<s\le 1/(4\ell)& (2,2,3,3).
 \end{cases}
\]
Additional tests or multiples of the orders are allowed for this
upper bound.
\abcproof{small13}{mixedproof13}
\end{introtheorem}
Thus the two open upper limits on \(s\) are approximately
\(0.497586\) and \(0.496388\), respectively. The
dependence on varying marks in Theorem~\ref{markmoment} is a separate
assertion. Neither new bound assumes \textup{(UM2)}.

\subsection{Arbitrarily placed intervals of logarithmic height}
The global repulsion estimate treats pairs of points of very different heights. Restricting to a short interval of logarithmic heights improves the angle bound. We may choose the intervals after seeing the permitted support, provided their number grows at most polylogarithmically.

Keep the signatures and fixed data of Theorem~\ref{small13}.
Put \(L(P)=1+\log H_F(P)\), and, for \(g\ge2\), write
\[
 y_g=\tfrac12\big((1-g^{-2})^{-1/2}-1\big),\qquad
 \sigma_g=\frac{(1+y_g)\log(1+y_g)-y_g\log y_g}{\log 3}.
\]
Let \(M(T)\) be the maximum number of points counted by
\(N_{\mathbf d}(T)\) with \(L(P)\) covered by at most
\(B_1\Lambda(R(T))^{B_2}\) intervals \([a,2a]\), \(a\ge1\),
for fixed \(B_1\ge1,B_2\ge0\). Finiteness ensures existence.
Each support can use its own intervals.

\begin{introtheorem}[Maximal counts on moving scales]\label{scale14}
For \(Y\ge2\) one has
\[
 \sum_{R(T)\le Y} M(T)^s\ll Y\Lambda(Y)^{A_s}
 \quad\text{for}\quad
 \begin{cases}
 0<s<3/(2(1+4\sigma_2)) & (2,2,2,3),\\
 0<s<1/(4\sigma_2) & (2,2,3,3).
 \end{cases}
\]
The upper limits are approximately \(0.745136\) and \(0.987113\).
The same estimates apply to all points with
\(\log L(P)\le C_1\Lambda(R(T(P)))^{C_2}\) for any fixed
\(C_1,C_2\ge0\), with corresponding implied constants.
\abcproof{scale14}{scaleproof14}
\end{introtheorem}
In particular the half moment holds in both ranges. There is no
bound on the location of even the first interval. A bound on the
number of intervals is essential to this proof.

\subsection{Crossing the half moment for the full count}
The exponents in Theorem~\ref{small13} fall just short of \(1/2\). At this precision the geometry of the spherical code affects the arithmetic conclusion. Projecting points from a thin latitude band improves the angular separation at the cost of the measure of the band. The following infimum balances those two contributions.

For \(0<t<1\) write \(x(t)=((1-t^2)^{-1/2}-1)/2\) and
\(K(t)=(1+x(t))\log(1+x(t))-x(t)\log x(t)\). Put
\[
 B(a)=\frac{1}{\log 3}\inf_{0<t\le a}
 \left(K(t)+\tfrac12\log\frac{1-t}{1-a}\right)
 \quad(0<a<1),\qquad b_*=B(1/\sqrt2).
\]
For a finite extension \(L/F\), let \(\mathfrak d_{L/F}\) be its relative discriminant ideal. For \(q>1\) let \(\mathrm C_F(q)\) denote the estimate
\[
 \sum_{[L:F]=2,\ N\mathfrak d_{L/F}\le X}
    |\operatorname{Cl}(L)[3]|^q\ll X\Lambda(X)^A
\]
for some fixed \(A\), counting extensions up to \(F\)-isomorphism.

\begin{introtheorem}[Full moments from a spherical cap]\label{cap15}
Take \(q=1\) unconditionally, or \(q>1\) under \(\mathrm C_F(q)\).
For the fixed data of Theorem~\ref{small13} we have
\[
 \sum_{R(T)\le Y}N_{\mathbf d}(T)^s\ll_s Y\Lambda(Y)^{A_s}
 \quad\text{for}\quad
 \begin{cases}
 0<s<3q/(2(1+4b_*)) &(2,2,2,3),\\
 0<s<q/(4b_*) &(2,2,3,3).
 \end{cases}
\]
Here \(b_*<1/2\). In particular \(s=1/2\) is unconditional,
and \(s=1\) follows from \(\mathrm C_F(2)\), in both cases.
For \(M(T)\) replace \(b_*\) by \(B(1/2)\).
Extra tests and multiples of the orders are allowed.
\abcproof{cap15}{capproof15}
\end{introtheorem}
Taking \(t=9/20\) gives the admissible orders \(0.5024\) and
\(0.5036\), respectively, with \(q=1\) and no height condition.
The assertion includes every finite permitted support in the sum.
The use of a spherical cap is classical. The gain here comes from
its effect on the two different rank and covering costs.

\subsection{Moving the collision set in the mixed average}
Uniformity in the positions of the marks requires control of the primes at which their reductions coincide. These primes can enter the discriminant of a preliminary quadratic field even when none of the local tests fails. We distinguish the part of the ramification outside this set from the part supported on it. When the former is large, a divisibility estimate for cubic discriminants gives a saving on the latter.

Let the four distinct marks in \(\mathbb P^1(F)\) and the ignored set \(S\) move. Let \(V\) contain \(S\), all collision places of the four marks, and all primes above two and three. We can enlarge this finite set arbitrarily. In this subsection \(D=R(V)\) denotes the norm of the ignored and collision places, including the auxiliary primes in \(V\). Write \(G_V(W)\) for the maximum defining \(G(W)\) with this new \(V\). Take failures \(U_i\) outside \(V\) as in Theorem~\ref{twoedges10}.

Fix \(\alpha>3/2\) over general \(F\), allowing \(\alpha>9791/6597\) when \(F=\Q\). For three double marks call an edge \(\{i,j\}\) large if \(R(U_i\cup U_j)\ge D^\alpha\). Write \(N_{\rm large}(T)\) for the number of permitted points with at least one large edge. For \(H,B\ge1\) write \(N^{[2]}_{H,B,\rm large}(T)\) for the subcount in which some large edge can be chosen so that the other two edges pass the filters of Theorem~\ref{twoedges10}. Both counts depend on \(\alpha\) and \(V\).

For each prime \(v\mid2\) let \(e_v\) be the maximum discriminant exponent of a quadratic \'etale algebra over \(F_v\), including the split algebra, and put \(c_F=\prod_{v\mid2}(Nv)^{e_v}\). Define
\[
 \mathcal B_{F,\alpha}(D)=
 \max\Big(\{1\}\cup\{|\operatorname{Cl}(K)[3]|:
 [K:F]=2,\ N\mathfrak d_{K/F}\le c_F D^{1+\alpha}\}\Big).
\]
The local maxima exist by finiteness of the local square-class groups, and the global one by Hermite--Minkowski.

\begin{introtheorem}[Large conductors and varying collisions]\label{variable16}
For each fixed \(L_0\ge1\), uniformly in \(V\) and \(Z\ge1\),
\[
 \sum_{\substack{W\cap V=\varnothing\\D^\alpha\le R(W)\le Z}}
     L_0^{|W|}G_V(W)\ll_{F,\alpha,L_0}
     4^{|V|} Z\Lambda(Z)^A
\]
for some \(A=A(F,\alpha,L_0)\). For \(L_0=1\) we can take \(A=0\). For the same range of \(\alpha\) and signature \((2,2,2,3)\), without additional uniformity hypotheses on points or class groups,
\[
 \sum_{R(T)\le Y}N^{[2]}_{H,B,\rm large}(T)
 \ll C^{1+|V|} H^a Y\Lambda(Y)^{A'}
 \qquad (Y,H\ge1)
\]
with positive constants depending only on \(F,\alpha,B\).

Assume now a bound for the number of \(F\)-points on smooth projective geometrically integral genus-two curves over \(F\) depending only on \(F\). For \((2,2,2,3)\),
\begin{align*}
 \sum_{R(T)\le Y}N_{\rm large}(T)&\ll C^{1+|V|} Y\Lambda(Y)^{A''},\\
 \sum_{R(T)\le Y}N_{\mathbf d}(T)^s
 &\ll C_s^{1+|V|}\mathcal B_{F,\alpha}(D)^s Y\Lambda(Y)^{A_s}
 \qquad(0<s\le3/2).
\end{align*}
For \((2,2,3,3)\) the second estimate holds for all \(s>0\) with \(\mathcal B_{F,\alpha}(D)\) replaced by one. The constants in these two estimates depend only on \(F,\alpha\) and, when present, \(s\). In the full \((2,2,2,3)\) moment bound, the additional hypothesis \textup{(UF)} of Corollary~\ref{mixedum} allows the factor \(C_s^{1+|V|}\mathcal B_{F,\alpha}(D)^s\) to be replaced by \(O_{F,\alpha,s,\epsilon}(D^\epsilon)\) for every \(\epsilon>0\). A factor \(C^{1+|V|}\) alone always admits this replacement. The logarithmic powers do not depend on \(\epsilon\). No height cutoff is imposed.
\abcproof{variable16}{variableproof16}
\end{introtheorem}
The point bound here requires uniformity as the cross-ratio varies. Proposition~\ref{mordell11} identifies the relevant external statement. Proposition~\ref{transfer20} gives a separate refinement under a pointwise class group input. In Lemma~\ref{dualshell19} we impose ramification up to a modulus of norm
\((2X)^\beta\) for each fixed \(\beta<2/5\) for discriminants in \([X,2X)\). In a balanced box the
first and last coefficients alone give a range through \((2X)^{1/4}\).
For larger moduli we exploit the two-dimensional planes of cubics
with a prescribed repeated root and the restrictions on their dual
frequencies. For the largest moduli we count the dual cubic orders by quadratic resolvent, keeping the exceptional resolvents separate. Corollary~\ref{qshell19} increases the range to \(\beta<6597/16388\) over \(\Q\). In the stated range of \(\alpha\), the primes inside \(V\) leave room
for a positive proportion of the smallest primes outside \(V\).
The choice of a large edge may depend on the point.

\section{Proof strategy and dependencies}
There are three counting steps. First we lift an individual parameter to a curve and control its field of definition. Next we count the supports containing all the failed tests of one or more parameters. Finally, for the two short signatures we need a way to control the number of points on a family of twists. We describe the connections in this order, distinguishing estimates valid for every height from estimates on a restricted range.

\legendtext

\subsection{From local orders to rational points}
At a place of good reduction a root of a unit of order prime to the residue characteristic can be extracted over an unramified extension. After a power of a uniformizer is removed, the same holds for a value whose order is divisible by the root degree. This is why the number of exceptional places controls specialization. A second issue is that the covering curve varies with the marks. Lemma~\ref{ptorsion} puts its torsion into the same tower as the specialized points, which makes the rank estimate in Lemma~\ref{markpfields} uniform.

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.7,0) {Rational points\\\cite[Thm.~1.1]{dghmarks}};
\node[block] (b) at (0,0) {Torsion filtration\\Lemma~\ref{ptorsion}};
\node[ext] (c) at (4.7,0) {Covers\\\cite[Sec.~3]{dgmarks}};
\node[block] (d) at (-4.7,-1.7) {Fields and ranks\\Lemma~\ref{markpfields}};
\node[block] (e) at (0,-1.7) {Kummer equations\\Section~\ref{marks}};
\node[block] (f) at (4.7,-1.7) {Fixed lift\\Lemma~\ref{fixedlift}};
\node[main] (g) at (0,-3.4) {Primary count\\Theorem~\ref{markmain}};
\node[main] (h) at (4.7,-3.4) {Mixed orders\\Theorem~\ref{mixfixed}};
\node[main] (i) at (-4.7,-5.1) {Progressions\\Corollary~\ref{sparse}};
\node[block] (j) at (0,-5.1) {Omissions\\Corollary~\ref{markomit}};
\node[main] (k) at (4.7,-5.1) {Moving supports\\Theorem~\ref{markmobile}};
\foreach \p/\q in {a/d,b/e,c/f,d/g,e/g,f/h,g/h,g/i,g/j,h/k}
\draw[arr] (\p)--(\q);
\end{tikzpicture}
\end{center}
The fixed lift can have genus zero, one or at least two. In genus zero we apply the primary count directly, while in genus one a further cyclic cover is required. In higher genus the fixed-curve point estimate already suffices. For Theorem~\ref{markmobile}, Lemmas~\ref{basecost} and~\ref{fieldabsorb} quantify the price of letting the preliminary field move. Corollary~\ref{mixedfinite} restricts the preliminary choices to a finite list. Only the improvement in Corollary~\ref{mixedum} uses \textup{(UF)}. The varying-field version of the primary argument is Corollary~\ref{variablefield}.

\subsection{From incidences to moments}
In an ordered tuple let \(U_i\) be the union of the failures of the first \(i\) points, with \(U_0=\varnothing\). The essential bookkeeping is the exact factorization
\[
 R(U_j)=\prod_{i=1}^{j}R(T(P_i)\setminus U_{i-1}).
\]
A prime already used by an earlier point is free for the remaining choices. This identity permits a new choice of test at each point. It avoids any assumption that distinct points in a tuple meet the same mark at a common prime.

\begin{center}
\begin{tikzpicture}
\node[main] (a) at (-4.7,0) {Primary count\\Theorem~\ref{markmain}};
\node[ext] (b) at (0,0) {Ideal count\\\cite[Thm.~19.8]{ideals6}};
\node[block] (c) at (4.7,0) {Height and costs\\Lemma~\ref{heightcostseven}};
\node[block] (d) at (-4.7,-1.7) {Projection\\Lemma~\ref{packing6}};
\node[main] (e) at (0,-1.7) {Support average\\Theorem~\ref{supportmean}};
\node[block] (f) at (4.7,-1.7) {Ordered tuples\\Prop.~\ref{heighttupleseven}};
\node[block] (g) at (-4.7,-3.4) {Limiting law\\Corollary~\ref{random6}};
\node[main] (h) at (0,-3.4) {Individual costs\\Theorem~\ref{localcut8}};
\node[main] (i) at (4.7,-3.4) {Height ranges\\Theorem~\ref{heightseven}};
\foreach \p/\q in {a/d,d/e,b/e,c/f,e/g,e/h,f/h,f/i}
\draw[arr] (\p)--(\q);
\end{tikzpicture}
\end{center}
The asymptotics on the right use the squarefree ideal summation in the proof of Theorem~\ref{supportmean}. They do not assume its primary-test hypothesis. Proposition~\ref{costfaces8} optimizes the separate costs. The random-set comparison in Theorem~\ref{localcut8} also applies to a different statistic. Combined with the fractional moment in Theorem~\ref{markmoment}, it gives the maximizing subset of Theorem~\ref{maximal9}. Propositions~\ref{clean6} and~\ref{conductor9} quantify the effect of truncating the quadratic class groups.

\subsection{Three uses of the mixed covers}
For three double marks, the choice of an edge determines one quadratic class group that counts twists. The other two class groups control the rank. Lemma~\ref{twists10} separates these roles. Theorem~\ref{twoedges10} uses the rank-dependent bound of \cite{dghmarks} on the filtered family. Theorem~\ref{conditional10} uses \textup{(UM2)} on every twist. The determinant bounds use the geometric models of Proposition~\ref{mordell11} independently of its conditional point bound.

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.7,0) {Local determinants\\Section~\ref{detproof11}};
\node[block] (b) at (0,0) {Genus-two twists\\Lemma~\ref{twists10}};
\node[hyp] (c) at (4.7,0) {Point bound\\\textup{(UM2)}};
\node[main] (d) at (-4.7,-1.7) {Conic bound\\Theorem~\ref{conic11}};
\node[block] (e) at (0,-1.7) {Fixed models\\Prop.~\ref{mordell11}};
\node[main] (f) at (4.7,-1.7) {All heights\\Theorem~\ref{conditional10}};
\node[block] (g) at (-4.7,-3.4) {Sections\\Lemma~\ref{section12}};
\node[main] (h) at (0,-3.4) {Cover bound\\Theorem~\ref{fixedcover12}};
\node[block] (i) at (4.7,-3.4) {Class average\\Lemma~\ref{weighted10}};
\foreach \p/\q in {a/d,b/e,b/f,c/f,e/h,g/h,i/f,i/h}
\draw[arr] (\p)--(\q);
\end{tikzpicture}
\end{center}

Additional cubic equations enlarge the height range in Theorem~\ref{two13}. To reach all heights, we instead control the distribution of points in the Mordell--Weil lattice. A short interval uses the Mumford inequality alone. The full range also uses the large-height gap, and the latitude argument sharpens the angular bound in either range.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.7,0) {Gap estimates\\\cite[Ch.~6]{gapalp13}};
\node[block] (b) at (0,0) {All heights\\Lemma~\ref{gap13}};
\node[main] (c) at (4.7,0) {Full counts\\Theorem~\ref{small13}};
\node[block] (d) at (-4.7,-1.7) {Short intervals\\Lemma~\ref{localgap14}};
\node[block] (e) at (0,-1.7) {Latitude band\\Lemma~\ref{band15}};
\node[main] (f) at (4.7,-1.7) {Cap estimate\\Theorem~\ref{cap15}};
\node[main] (g) at (-4.7,-3.4) {Moving scales\\Theorem~\ref{scale14}};
\foreach \p/\q in {a/b,a/d,b/c,d/g,e/f,b/f}
\draw[arr] (\p)--(\q);
\end{tikzpicture}
\end{center}
Corollary~\ref{interp14} interpolates between the short-interval bound and the all-height bound. The varying-collision problem requires a further ingredient. Lemma~\ref{shell18} starts the count with a prescribed discriminant divisor. Lemmas~\ref{split19}, \ref{orders19} and~\ref{skew19} control the dual terms in Lemma~\ref{dualshell19}. Its rational refinement is Corollary~\ref{qshell19}. Theorem~\ref{variable16} applies these bounds to large conductors. Proposition~\ref{transfer20} records the exact dependence of the admissible range on a pointwise torsion exponent.

\subsection{The separate height argument}
The local conditions in Section~\ref{sec:octic} allow every sufficiently large positive order. We therefore pass to a four-term relation and then to a relation among squares. The geometric exclusions cost only a bounded number of parameters, or can be avoided by changing the relation. The height input is confined to this application.
\begin{center}
\begin{tikzpicture}
\node[block] (e) at (-4.65,0) {Octic geometry\\Section~\ref{octicgeometry}};
\node[hyp] (h) at (0,0) {Height bound\\(SH) \cite{octheight}};
\node[block] (o) at (-4.65,-1.8) {Four marks\\Prop.~\ref{markprop}};
\node[block] (u) at (0,-1.8) {Varying positions\\Prop.~\ref{markuniform}};
\node[block] (v) at (4.65,-1.8) {Conic of squares\\Prop.~\ref{marksquare}};
\foreach \p/\q in {e/o,h/o,h/u,h/v,o/u,u/v}
\draw[arr](\p)--(\q);
\end{tikzpicture}
\end{center}

\section{Uniform point counts in a common tower}\label{fieldsection}
A point on the line will lift to a curve defined over an extension that depends on the marks.
The field of definition of the lifted point can depend on the point as well.
We first count the fields and control the Mordell--Weil ranks by the same finite set of generators.
This makes the resulting bound uniform in the curve.

Fix an algebraic closure of a number field \(K\), a prime \(p\), and a finite set \(U\) of finite places of \(K\).
Write \(\mu_n\) for the group of \(n\)-th roots of unity and assume \(\mu_p\subset K\).
Let \(K_U(p)\) be the compositum of all finite Galois extensions of \(K\) of \(p\)-power degree unramified at the finite places outside \(U\).
We impose no condition at infinity.
For a number field \(L\), \(\mathcal O_L\) denotes its ring of integers and \(\operatorname{Cl}(L)\) its ordinary ideal class group.
The notation \(\mathcal O_{K,U}\) allows denominators at the places in \(U\).
For an abelian group \(A\), \(A[n]\) denotes the subgroup killed by \(n\).
For a Jacobian we use the same notation for its geometric torsion points with their Galois action.

\begin{lemma}[Uniformity in the base curve]\label{markpfields}
Fix \(K,p\) as above and integers \(g\ge2,\ D\ge1\). Let \(U\) contain the places above \(p\). Suppose \(K\subseteq K'\subseteq K_U(p)\) with \([K':K]<\infty\) and \(X/K'\) is a smooth geometrically integral projective curve of genus \(g\). Assume \(J=\operatorname{Jac}X\) has good reduction away from the places above \(U\), and \(J[p]\) is rational over \(K_U(p)\). For the Galois extensions \(L/K\) in \(K_U(p)\) of degree at most \(D\) containing \(K'\) and trivializing \(J[p]\), one has
\[
 \#\bigcup_L X(L)\le C^{1+|U|},\qquad C=C(K,p,g,D).
\]
For a single fixed curve over a number field, the same shape of bound holds for all Galois \(p\)-extensions of bounded degree unramified outside \(U\), with the constant also allowed to depend on that curve.
\end{lemma}
\begin{proof}

Let \(G\) be the Galois group of the maximal pro-\(p\) extension of \(K\) unramified outside \(U\) at finite places. The dimension over \(\F_p\) of \(\operatorname{Hom}_{\rm cont}(G,\F_p)\) is at most \(|U|+O_K(1)\). Indeed Kummer theory embeds it into the classes in \(K^\times/K^{\times p}\) with valuations divisible by \(p\) off \(U\). Sending a representative to its ideal outside \(U\), with all exponents divided by \(p\), maps this group into \(\operatorname{Cl}(\mathcal O_{K,U})[p]\). More precisely, put
\[
 \mathcal K_U=\{aK^{\times p}: v(a)\in p\Z\text{ for every finite }v\notin U\}.
\]
For \(\mathfrak a^p=(a)\) in the group of fractional \(\mathcal O_{K,U}\)-ideals, the map \(a\mapsto[\mathfrak a]\) gives
\[
 0\longrightarrow
 \mathcal O_{K,U}^{\times}/(\mathcal O_{K,U}^{\times})^p
 \longrightarrow\mathcal K_U
 \longrightarrow\operatorname{Cl}(\mathcal O_{K,U})[p]
 \longrightarrow0 .
\]
Indeed \(\mathfrak a\) is principal exactly when \(a\) is a \(p\)-th power times a \(U\)-unit.
Every ideal class killed by \(p\) has such a representative, and a \(p\)-th root in \(K\) of a \(U\)-unit is a \(U\)-unit.
Thus the kernel consists of classes of \(U\)-units. Their dimension is at most \(|U|+[K:\Q]\) by the unit theorem, and the class group is a quotient of the fixed ordinary class group. In particular its order, and hence its \(p\)-rank, is bounded independently of \(U\).

Write \(k=\dim_{\F_p}\operatorname{Hom}_{\mathrm{cont}}(G,\F_p)\) and fix a basis of characters.
Their joint evaluation \(G\to\F_p^k\) is onto, since a proper image would yield a nontrivial linear dependence.
Choose lifts of the standard basis. They topologically generate \(G\), since otherwise their images lie in a proper subgroup of some finite \(p\)-group quotient and hence in the kernel of a nonzero character to \(\F_p\). There are at most \((D!)^k\) possible fields \(L\). Indeed each corresponding quotient acts faithfully on at most \(D\) letters by the regular action, extended by fixed points, and the homomorphism into the symmetric group is determined by the \(k\) images.

For any such \(L\), the subgroup of \(G\) fixing \(L\) has at most \(2Dk\) topological generators. To see this, choose coset representatives from the dense group of words in the generators. Rewrite a word in the subgroup by inserting representatives for successive prefixes and their inverses. The resulting factors consist of a representative times a generator or its inverse times the inverse of the next representative. These words are dense in the open subgroup. Every cyclic extension of \(L\) of degree \(p\) unramified outside the places above \(U\) lies in the same tower. Its normal closure over \(K\) is a compositum of conjugate cyclic extensions over \(L\), so its Galois group over \(K\) is a \(p\)-group, with no new ramified primes outside \(U\).

Write \(G_L=\operatorname{Gal}(\overline K/L)\) and \(H_L=\operatorname{Gal}(K_U(p)/L)\).
For \(P\in J(L)\) choose \(Q\) with \(pQ=P\). Since \(J[p]\) is constant over \(L\), the formula
\[
 J(L)/pJ(L)\longrightarrow
 \operatorname{Hom}_{\rm cont}(G_L,J[p]),\qquad
 [P]\longmapsto\big(\tau\mapsto\tau Q-Q\big)
\]
defines an injection. Changing \(Q\) by \(p\)-torsion or translating it by an \(L\)-rational point does not affect the differences, and their vanishing is equivalent to a division point being \(L\)-rational.
Identify \(J[p]\) with \(\F_p^{2g}\). Consider the component characters of the resulting homomorphisms. They are unramified away from \(U\) since multiplication by \(p\) is finite \'etale on the good abelian scheme there and a local point extends by properness. Each component therefore factors through the subgroup just considered. Each can be specified by its values on at most \(2Dk\) generators of \(H_L\). Hence
\[
 \rk J(L)\le \dim_{\F_p}J(L)/pJ(L)
 \le 2g\dim_{\F_p}\operatorname{Hom}_{\rm cont}(H_L,\F_p)
 \le 4gDk .
\]
By \cite[Theorem 1.1]{dghmarks}, \(\#X(L)\le c(g,D[K:\Q])^{1+\rk J(L)}\). The hypotheses hold over \(L\), since smoothness, geometric integrality and genus are preserved by extension and \([L:\Q]\le D[K:\Q]\). Summing gives the explicit intermediate bound
\[
 \#\bigcup_L X(L)\le (D!)^k c(g,D[K:\Q])^{1+4gDk}
 \le C^{1+|U|}.
\]
 In the fixed-curve assertion, first enlarge the base once to contain \(\mu_p\) and the coordinates of \(J[p]\). A compositum with any of the old fields is still Galois of \(p\)-power degree at most \(D\) over this new base. Include places above \(U\), above \(p\) and of bad reduction. Their number is \(O(1+|U|)\), which proves the assertion.
\end{proof}

To use the preceding lemma we need to know that the field of \(p\)-torsion is accessible in the chosen tower.
Rationality of the branch values controls the ramification divisors, and a filtration for each cyclic step then controls the entire torsion module.

\begin{lemma}[Torsion on the upper cover]\label{ptorsion}
Let \(Z\to\mathbb P^1\) be a geometrically connected Galois cover of smooth projective curves over a number field \(K'\), whose geometric deck group is a \(p\)-group. Suppose the deck transformations and branch values are defined over \(K'\). Then the Galois image on \(\operatorname{Jac}(Z)[p]\) is a \(p\)-group.
\end{lemma}
\begin{proof}
Over a rational branch value, the geometric fiber in \(Z\) is a transitive set under the deck group, hence has cardinality a power of \(p\). The Galois action commutes with this group. Any element of the permutation image fixing one point therefore fixes every point. The permutation image acts freely, so its order divides the cardinality of the fiber. Thus all such fibers split over one Galois \(p\)-extension, and the same holds for their images in intermediate covers. It suffices to prove the claim over that extension.

Factor the cover into cyclic steps of order \(p\) using a composition series of the deck group. Every subgroup in the series is stable under Galois since the deck transformations are rational. For a step \(\pi:X\to Y\) let \(\sigma\) generate its deck group. The ramification points are rational by the preceding paragraph. Inductively suppose the image on \(J_Y[p]\) is a \(p\)-group, where \(J_Y=\operatorname{Jac}(Y)\). This holds on the line. It also holds on \(J_Y[p^2]\), since the kernel of reduction of the matrix group modulo \(p\) at level \(p^2\) is a \(p\)-group.

Put \(V=J_X[p](\overline K')\). Each element of \(V^\sigma\) has an invariant divisor representative. Indeed, for a representative \(D\) write \(\sigma D-D=\operatorname{div}(f)\). The norm of \(f\) is a constant. Rescale \(f\) over the algebraic closure to have norm one and use Hilbert's theorem 90 to write \(f=\sigma g/g\). Now \(D-\operatorname{div}(g)\) is invariant. Every such divisor is the sum of a pullback and a divisor supported on the ramification points, by grouping the free orbits. Hence for \(\xi\in V^\sigma\) and every Galois element \(\tau\),
\[
 \tau\xi-\xi\in W:=V\cap\pi^*J_Y(\overline K').
\]
In detail, write the invariant representative as \(\pi^*D_0+D_{\rm ram}\) with \(D_{\rm ram}\) supported on the rational ramification points.
The difference is \(\pi^*[\tau D_0-D_0]\), a pullback from degree zero even if \(D_0\) has nonzero degree.
Conversely, every class in \(W\) is \(\sigma\)-invariant, because \(\pi\circ\sigma=\pi\). If \(\pi^*z\in W\), then \(p^2 z=0\) by applying the norm to \(p\pi^*z\). More precisely the preimage
\[
 B_\pi=\{z\in J_Y[p^2]:p\pi^*z=0\}
\]
is Galois stable and maps onto \(W\). Hence the image on \(W\)
is a \(p\)-group. The action on \(V^\sigma/W\) is trivial, and
the kernel of the action on both pieces embeds into the additive
group \(\operatorname{Hom}_{\F_p}(V^\sigma/W,W)\) by
\(\tau\mapsto(\bar v\mapsto\tau v-v)\), where \(\tau\) belongs
to the image on \(V^\sigma\). Indeed the difference is independent
of the lift \(v\), and composition adds differences since \(W\)
is fixed pointwise in this kernel. Thus the image on \(V^\sigma\)
is itself a \(p\)-group.

Finally \(N=\sigma-1\) commutes with Galois and \(N^p=0\) on \(V\). Each successive quotient of \(\ker N^j\) by \(\ker N^{j-1}\) embeds into \(V^\sigma\) via \(N^{j-1}\). The kernel of the action on the graded pieces is contained in an upper unitriangular group in a compatible basis. Its order is a power of \(p\), completing the induction.
\end{proof}

\section{The uniform count for a common prime}\label{marks}
The construction has two stages. A power map first separates the inverse images of each mark other than zero and infinity. Ratios of linear forms then supply the remaining ramification without introducing additional branch values. We keep the exponents bounded to control the genus of the cover as the original local conditions vary.

\begin{proof}[Proof of Theorem~\ref{markmain}]\hypertarget{proof.markmain}{}
Discard orders equal to one. A list with at least five remaining entries has a hyperbolic sublist of length five since \(5/2>2\). Here hyperbolic means weight greater than two. Fix any admissible \(I\) and retain only its orders. Replace each order by its minimum with
\[
 D_p=\begin{cases}8 &p=2,\\9 &p=3,\\p &p\ge5.\end{cases}
\]
This weakens divisibility and preserves hyperbolicity. For three entries at two, two orders equal to two are impossible. With one equal to two the next two are at least four and eight in increasing order. With none equal to two all are at least four. For four entries at two, at least one order exceeds two. At three, a triple must have some order at least nine. All other cases follow by using the minimum possible weight of each entry.

Use \(d_1,\ldots,d_s\) locally for the truncated orders, relabelled so that \(2\le d_1\le\cdots\le d_s\), with \(3\le s\le5\).
Write \(\mathbf d_{\rm orig}\) for the original list.
The powers of a single prime are totally ordered by divisibility, so \(d_1\mid d_2\mid\cdots\mid d_s\). Normalize marks one, two and three to \(0,\infty,1\) in a coordinate \(t\). Write \(\lambda_i\) for the resulting marks with \(i\ge3\), and \(d=d_1\). Put \(K=F(\mu_{D_p})\). Let \(U\) be the places of \(K\) above \(S\cup T\cup\Delta_I\) or above \(p\), so \(|U|\ll_{F,p}1+b+|T|\). Away from \(U\) the coordinate change is integral with unit determinant up to scaling. In fact the first two primitive representatives form a local basis, and the third has unit coordinates in that basis. Thus the \(\lambda_i\) are distinct units modulo each such place. Adjoin to \(K\) all the roots \(\alpha_{ij}\), \(1\le j\le d\), of \(x^d=\lambda_i\) for \(i\ge3\), obtaining \(K'\). This is a Galois \(p\)-extension of degree at most \(d^{s-2}\), unramified outside \(U\) by the unit condition and Hensel's lemma. The \(\alpha_{ij}\) remain distinct units at all places away from \(U\).

Start with \(t=x^d\). Over the \(x\)-line take roots
\[
 y_{ij}^{\,d_i}=\frac{x-\alpha_{ij}}{x-\alpha_{i1}}
 \quad(3\le i\le s,\ 2\le j\le d),\qquad
 z^{\,d_2/d}=x-\alpha_{s1}.
\]
Let \(X\) be the smooth projective curve obtained by normalizing this cover. To see that the equations define a geometrically connected cover, first adjoin the root \(z\). The valuation at \(\alpha_{s1}\) proves its degree is \(d_2/d\). Then adjoin the \(y_{ij}\) in any order. At \(\alpha_{ij}\) with \(j\ge2\) all earlier radicands are units, so that point is unramified in the earlier steps. The new radicand has valuation one, proving degree \(d_i\). Indeed the valuation of a root of a radicand of valuation one is \(1/d_i\) in the old normalization, forcing ramification index at least \(d_i\).
This argument works over \(\overline{K'}\), and gives
\[
 n_X:=\deg(X/\mathbb P^1_t)
 =d\frac{d_2}{d}\prod_{i=3}^{s}d_i^{\,d-1}
 \le D_p^{1+(s-2)(D_p-1)} .
\] In particular above the complement of the marks the displayed equations give the full finite \'etale cover.

Over \(0\) the index of \(X\to\mathbb P^1_t\) is \(d\), and over infinity it is \(d(d_2/d)=d_2\). At each \(\alpha_{ij}\) the index above the \(x\)-line is \(d_i\), including \(j=1\). In fact a ratio has a simple zero or pole and all roots involved locally have orders dividing \(d_i\), since \(d_2/d\mid d_s\). Over the algebraic closure every local unit in the power series ring has roots of these orders, so adjoining several such roots produces no larger index. There is no other branching. Riemann--Hurwitz gives
\[
 2g(X)-2=n_X
 \left(\sum_i(1-1/d_i)-2\right)>0 .
\]

Take \(P\) off the marks with \(T_{\mathbf d_{\rm orig}}(P)\subseteq T\). Specialize the roots at \(t(P)\). Their field lies in a Galois \(p\)-extension \(L_0/K'\) of bounded degree. Indeed the first root defines a cyclic extension of degree dividing \(d\). Over this extension adjoin all later roots for every choice of the first root. This is a compositum of cyclic extensions of bounded \(p\)-power degrees, preserved under conjugation over \(K'\). For each of the \(d\) choices the remaining radical degrees have product \(n_X/d\). Thus
\[
 [L_0:K']\le d(n_X/d)^d,\qquad
 t(P)\in\operatorname{im}\bigl(X(L_0)\to\mathbb P^1_t(L_0)\bigr).
\]

We check ramification outside the places above \(U\). For a root of order prime to the residue characteristic, divisibility of the valuation by that order suffices for an unramified extension. Indeed one may divide by a power of a uniformizer and then take a root of a unit over an unramified extension by Hensel's lemma.

The first root is unramified since positive orders of \(t\) are divisible by \(d\) and pole orders by \(d_2\). These divisibilities persist under base change. If \(x\) has negative valuation, its pole order is divisible by \(d_2/d\) and all ratios are units. For integral \(x\) at most one difference \(x-\alpha_{ij}\) can have positive valuation. Its order then equals the order of \(t-\lambda_i\) by factorization, hence is divisible by \(d_i\). More precisely, writing \(v\) for the extended valuation,
\[
 v(t-\lambda_i)=\sum_{j=1}^{d}v(x-\alpha_{ij})
 =v(x-\alpha_{ij_0})
\]
if \(x\) reduces to \(\alpha_{ij_0}\). In this case \(v(t-\lambda_i)\) is the intersection multiplicity with the \(i\)-th mark after base change.
In particular \(d_2/d\mid d_s\) gives the required divisibility for the root \(z\). The same check applies for every choice of \(x\).

To verify good reduction of \(X\) at the same places, normalize the projective \(x\)-line over the local discrete valuation ring in the covering function field. All zeros and poles of the displayed radicands lie on disjoint sections, and there are no vertical divisor components. At a geometric closed point of the special fiber, in the strict henselian local ring each radicand is a unit times a power of one local parameter \(u\) cutting out such a section, or just a unit. The units admit all the required roots since the exponents are invertible. The local normalization is thus a disjoint union of rings obtained by adjoining \(u^{1/e}\), where \(e\) is the least common multiple of the denominators of the resulting fractional exponents in lowest terms. Indeed their integral linear combinations with \(1\) generate \(\frac1e\Z\). For clarity, after completion at a geometric closed point the base ring is \(A[[u]]\), with \(A\) a complete strictly henselian discrete valuation ring. In each field factor, Bézout's identity for the exponents gives an element \(w\) with \(w^e=u\) after multiplying by a root of unity. The finite algebra \(A[[w]]\) is regular and integrally closed, and has this factor as its fraction field. It is therefore the integral closure there. Smoothness follows from the formal parameter criterion, which can be checked after strict henselization and completion since the local rings are excellent. Away from the sections the extension is \'etale. This gives a smooth proper model and good reduction of the Jacobian.

Write \(J=\operatorname{Jac}(X)\) and \(g=g(X)\). The deck group over the \(x\)-line is a product of cyclic \(p\)-groups acting by multiplication on the separate roots. All branch values and these transformations are rational over \(K'\). By Lemma~\ref{ptorsion}, the field \(K'(J[p])\) is a \(p\)-extension of degree at most \(|\operatorname{GL}_{2g}(\F_p)|\). It is unramified at every good place away from \(p\), since the kernel of multiplication by \(p\) extends to a finite \'etale group scheme. Take the compositum of the specialization field, the torsion field and all their conjugates over \(K\). Over \(K'\) this is a compositum of at most \(2[K':K]\) Galois \(p\)-extensions of bounded degree. It is therefore Galois of bounded \(p\)-power degree over \(K\) and unramified outside \(U\). Every degree and the genus are bounded in terms of \(p\), because there are only finitely many truncated lists. Lemma~\ref{markpfields}, applied for each possible genus, gives the first estimate by projection to the \(t\)-line.

For the second bound each exact support corresponds to one squarefree integral ideal, and its fiber is bounded by the count allowing that support.
Sum over squarefree ideals of \(F\) of norm at most \(Y\). With \(\sigma=1+1/(1+\log Y)\) and \(C\ge1\), the sum is at most
\[
 C^{1+b}Y^\sigma\prod_v(1+C(Nv)^{-\sigma})
 \le C^{1+b}eY\,\zeta(\sigma)^{[F:\Q]\lceil C\rceil}.
\]
Here the product is over finite places and the estimate uses at most \([F:\Q]\) places above each rational prime. Indeed \(1+Cx\le(1-x)^{-\lceil C\rceil}\) for \(0\le x<1\), and \(Y^{\sigma-1}\le e\).
The integral bound \(\zeta(\sigma)\le1+1/(\sigma-1)\) proves Theorem~\ref{markmain} after increasing the outside constant.
\end{proof}

\subsection{Varying fields for the parameters}
The torsion argument also avoids a field-dependent class group in the following variant. All extensions are inside a fixed algebraic closure.

\begin{corollary}[Points of bounded degree in a \(p\)-extension]\label{variablefield}
Let \(E/F\) be Galois of \(p\)-power degree at most \(D\). Allow the marks in Theorem~\ref{markmain} to be rational over \(E\). For a parameter \(P\) off the marks write \(E_P\) for the Galois closure of \(E(P)/F\), and count all \(P\) for which \([E_P:F]\) is a power of \(p\) at most \(D\). Define \(T(P)\) on the finite places of \(F\) outside \(S\) by charging a place if \(E_P/F\) ramifies there or some divisibility fails at some place of \(E_P\) above it. Let \(b\) be the size of the union of \(S\) and the places of \(F\) below collisions of the selected marks in \(E\). Then
\[
 \#\{P:T(P)\subseteq T\}\le C^{1+b+|T|},\qquad
 \#\left\{P:\prod_{v\in T(P)}Nv\le Y\right\}
 \le C^{1+b}Y(1+\log Y)^A,
\]
where \(C,A\) depend only on \(F,p,D\).
\end{corollary}
\begin{proof}
For a fixed \(T\) assume there is a point counted. Over \(K=F(\mu_{D_p})\) take \(U\) as in the theorem with all the indicated places over \(F\). The fields \(KE\) and \(KE_P\) are Galois \(p\)-extensions of \(K\) of degree at most \(D\), unramified outside \(U\). Normalize the marks over \(KE\) and adjoin the roots of the \(\lambda_i\) there to define a single \(K'\) and curve \(X\), independent of \(P\). The Galois closure of \(K'/K\) lies in \(K_U(p)\) because over \(KE\) it is a compositum of at most \(D\) conjugate Galois \(p\)-extensions unramified outside \(U\). Its degree is bounded in terms of \(D,p\).

For each \(P\), take the compositum of this closure with \(KE_P\). The same bounds hold for this Galois base. All the local divisibilities used in the specialization argument persist there, and the Jacobian has good reduction away from \(U\). Adjoin the torsion and specialization fields and all their conjugates over \(K\) as above. This produces a Galois \(p\)-extension of \(K\) of uniformly bounded degree unramified outside \(U\). The single projection from \(X\) recovers the original parameters. Lemma~\ref{markpfields} thus counts them simultaneously. Summing supports over \(F\) proves the second bound.
\end{proof}

\section{Mixed orders and a preliminary cover}\label{fixed}
The fixed part of the local test permits a preliminary cover of arbitrary degree. Only the extensions needed after this first lift must be controlled by a single prime.

\begin{lemma}[Fixed lifts]\label{fixedlift}
For \(\mathbf b\) as in Theorem~\ref{mixfixed}, over some fixed finite extension of \(F\) there exists a smooth projective geometrically connected curve \(X_0\) with a finite map \(\pi:X_0\to\mathbb P^1\) having index \(b_i\) at every point of the fiber of \(m_i\) and no further ramification. One fixed number field contains all points of the fibers of all \(P\) satisfying \(T_{\mathbf b}(P)=\varnothing\).
\end{lemma}
\begin{proof}
Ignore entries equal to one. For the empty list take the identity, and for two equal entries take the power map after a change of coordinate. For three entries use \cite[Proposition 3.1]{dgmarks}. The three-point maps will serve as building blocks. We record why the gluing construction preserves every local index. The three-point monodromy can be taken with each permutation a union of cycles all of its prescribed length. In the triangle group argument one must preserve all the orders in a finite quotient. For instance realize the generators as products of consecutive side reflections of the spherical, Euclidean or hyperbolic triangle of angles \(\pi/b_i\). They have product one and exact orders \(b_i\). In the corresponding linear models, including homogeneous coordinates for affine motions, reduce the matrices modulo a maximal ideal of the finitely generated \(\Z\)-algebra of entries and inverse determinants, after inverting one nonzero entry of each \(g^j-1\) for \(1\le j<\operatorname{ord}(g)\) for each generator \(g\). The residue field is finite and all orders survive. The regular action gives the asserted cycle shapes.

For a list of length \(r\ge4\), form the shorter lists
\[
 (b_1,b_2,2),\qquad (2,b_3,\ldots,b_r).
\]
By induction each has a permutation tuple of product one with the indicated cycle shapes. Repeat the actions on disjoint copies to reach a common degree. Conjugate the second tuple to make its first permutation the inverse of the last one in the first tuple, possible since both are fixed-point-free involutions. Concatenate and cancel those two permutations. Restriction to any orbit of the resulting group preserves all cycle lengths. Riemann existence gives a connected cover with the chosen branch values. As in \cite[Section 3]{dgmarks}, the cover descends to a number field. More explicitly, spread the finite map and the finitely many marked points of its fibers over a finitely generated algebra over the field of the marks. After shrinking the base the source is smooth proper with geometrically connected fibers, the finite map is flat of the same degree, and the identities of pullback divisors with disjoint sections persist. The ramification away from those sections is empty after shrinking, by the constructibility of its image in the base. Specialize at a closed point, whose residue field is a finite extension of the field of the marks.

Enlarge the field to split the marked fibers. Outside a fixed finite set including \(S\), the map extends with the same properties on smooth models, all indices are units and all indicated sections remain disjoint. Above a reduction away from the branch values, a fiber is unramified. At a point above a branch value the completed local form over an unramified extension is \(t=u^{b_i}\), where \(t,u\) are parameters along the sections. Indeed the pullback divisor gives this identity up to a unit, which has a \(b_i\)-th root after unramified extension by Hensel's lemma. The divisibility of the order of \(t(P)\) by \(b_i\) persists on base change, so the specialized roots require only unramified extensions there as well. The residue fields of lifts have degree at most \(\deg\pi\). Hermite--Minkowski finiteness for bounded-degree extensions unramified outside a fixed set puts them all in a single number field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mixfixed}]\hypertarget{proof.mixfixed}{}
Write \(n=\deg\pi\), let \(g_0\) be the genus of \(X_0\), and fix the field of Lemma~\ref{fixedlift}. Mark the \(n/b_i\) points above each \(m_i\) with order \(p^{a_i}\). Outside a fixed set, at a place meeting a lift the downstairs intersection order after base change equals \(b_i\) times the upstairs order. Thus each failure upstairs is over a failure downstairs or a fixed place. Riemann--Hurwitz gives
\[
 2g_0-2+\sum_i\frac{n}{b_i}(1-p^{-a_i})
 =n\bigl(w(\mathbf d)-2\bigr)>0.
\]
If \(g_0=0\), identify the curve with a projective line after a fixed extension and apply Theorem~\ref{markmain}. The number of places above \(T\) is at most a fixed multiple of \(|T|\). If \(g_0\ge2\), \cite[Theorem 1.1]{dghmarks} gives finiteness on this single curve over the fixed field.

Suppose \(g_0=1\). Choose an origin after a fixed extension. At least one lifted mark \(Q\) has \(a_i>0\). Precompose with multiplication by \(p\) on \(X_0\), an \'etale cover of degree \(p^2\). The preimages of all points now under consideration lie in a single fixed number field by the unramified case of the last paragraph of Lemma~\ref{fixedlift}. Choose two distinct preimages \(Q_1,Q_2\) of \(Q\) and enlarge this field to contain them and \(\mu_p\). Over a further fixed extension choose a degree-zero divisor \(D\) and a function \(f\) with
\[
 \operatorname{div}(f)=(Q_1)-(Q_2)+pD.
\]
Such \(D\) exists because multiplication by \(p\) on the geometric degree-zero Picard group is surjective. The order at \(Q_1\) is \(1\bmod p\), so the normalization \(\widetilde X\) of \(y^p=f\) is geometrically connected. The only orders prime to \(p\) occur at \(Q_1,Q_2\). Both points are totally ramified, hence
\[
 2g(\widetilde X)-2=p(2g_0-2)+2(p-1)=2p-2 .
\] Remove from consideration the finitely many points in the support of \(\operatorname{div}(f)\). Away from fixed places the valuation of \(f\) at a remaining point is the sum of its intersection orders with the divisor, with multiplicities. Only \(Q_1,Q_2\) can contribute modulo \(p\), and the \'etale map preserves their orders. Thus the cyclic specialization is unramified away from fixed places and those above \(T\). The fixed-curve assertion of Lemma~\ref{markpfields} proves the first bound also in this case.

The field for \(X_0\) and its marked fibers depends only on the fixed part. In genus zero use uniformity in the orders in Theorem~\ref{markmain}, and in genus one fix the auxiliary data once for each of the finitely many possible \(Q\). Thus the constants can be taken independent of the exponents \(a_i\). In all cases sum over supports in \(F\) itself, as in the proof of Theorem~\ref{markmain}. This avoids raising \(Y\) to the degree of the field of lifts and proves Theorem~\ref{mixfixed}.
\end{proof}

For instance the fixed list \((2,3,5,1)\) and full list \((2,3,5,7)\) give sixty marks of order seven upstairs. No single prime dividing the full list gives a hyperbolic list by retaining its primary parts downstairs. Indeed \(w(2,3,5)=59/30\), so the spherical three-point cover has genus zero and degree \(2/(2-59/30)=60\). The fourth mark is unramified on it.
A lone nontrivial fixed order or two unequal ones are excluded from Lemma~\ref{fixedlift}. The product-one relation on one or two monodromy generators forbids those signatures. One may still discard factors whenever the remaining conditions meet either theorem.

\subsection{Changing the preliminary field}\label{mobileproof}
Once the preliminary support is allowed to move, the lifted points still have bounded degree. The field containing them varies. We retain its class group explicitly in the rank bound and then encode that factor by further extensions.

Let \(\mathcal N_D(m)\) count the subfields of \(\overline{\Q}\) of degree at most \(D\) unramified at all rational primes not dividing the positive integer \(m\). Write \(h_p(L)=|\operatorname{Cl}(L)[p]|\) for the size of the torsion killed by \(p\).

\begin{lemma}[Uniform cost of a change of base]\label{basecost}
In the first assertion of Lemma~\ref{markpfields}, as \(K\) varies with \([K:\Q]\le n\), the upper bound can be taken to be
\[
 C^{1+|U|}h_p(K)^a,\qquad C,a\ge1
\]
with \(C,a\) depending only on \(n,p,g,D\). Consequently the first estimate of Theorem~\ref{markmain} holds over such fields containing \(\mu_{D_p}\), with the additional factor \(h_p(K)^a\) and constants depending only on \(n,p\). For four orders equal to three it suffices to contain \(\mu_3\).
\end{lemma}
\begin{proof}
The generator count in Lemma~\ref{markpfields} is at most
\(k=|U|+n+\log_p h_p(K)\). Indeed passing to a quotient of a finite abelian group cannot increase its dimension modulo \(p\), which is its \(p\)-rank. Both the field count and the point bound there are at most a constant to the power \(1+k\) with the indicated dependencies. In Section~\ref{marks} every further degree and genus is bounded in terms of \(p\), and the places above \(p\) cost at most \(n\). When all four orders are three, the displayed equations in that proof take only cube roots, so the same proof starts with \(\mu_3\).
\end{proof}

\begin{lemma}[Absorbing class groups into a field count]\label{fieldabsorb}
For positive integers \(a,n\) one has
\[
 \sum_{\substack{[L:\Q]\le n\\L\text{ unramified outside }m}}h_p(L)^a
 \ll_{n,p,a}\mathcal N_{np^a}(m),\qquad
 \mathcal N_D(m)\ll_D m^{D^2(D+1)/4}.
\]
All fields are embedded in the chosen algebraic closure and ramification here concerns finite places.
\end{lemma}
\begin{proof}
By the Hilbert class field theorem there are \(h_p(L)\) characters of the ordinary class group into \(\F_p\). Each nonzero character cuts out a cyclic extension of degree \(p\) unramified at finite places, with at most \(p-1\) characters per such extension. The zero character gives \(L\). Send an ordered \(a\)-tuple to the compositum of its fields. Its degree is at most \(np^a\) and it is unramified outside \(m\). The multiplicity is bounded since each output has boundedly many subfields, by taking its normal closure of degree at most \((np^a)!\).

For the second assertion a field of degree \(j\le D\) in the count has absolute discriminant at most \(c_D m^D\). At primes greater than \(D\) ramification is tame, with discriminant exponent at most \(j-1\). At the finitely many smaller primes use the local different bound \(e-1+e v_\ell(e)\) for ramification index \(e\) over \(\Q_\ell\). For absolute discriminant \(d\), Minkowski's second theorem gives \(j\) independent algebraic integers of archimedean sup norm \(\ll_j \sqrt d\), since the first minimum is at least one by the norm. A bounded integral combination is primitive: equality of the images under each pair of embeddings forbids one proper hyperplane of coefficients, and a grid of side \(1+\binom j2\) has a point off their union. Indeed each hyperplane contains at most \((1+\binom j2)^{j-1}\) grid points, by fixing all but a coordinate with nonzero coefficient. The coefficient of degree \(j-i\) in the minimal polynomial is \(O_D(m^{Di/2})\). Counting polynomials and their at most \(j\) roots gives
\[
 \mathcal N_D(m)\ll_D\sum_{j=1}^D\prod_{i=1}^j m^{Di/2}
 =\sum_{j=1}^D m^{Dj(j+1)/4}
 \ll_D m^{D^2(D+1)/4}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{markmobile}]\hypertarget{proof.markmobile}{}
We prove the more precise bound
\[
 C^{1+|T|}\mathcal N_D(m_* R(T_0))
 \tag{*}\label{mobstar}
\]
for the first count, with fixed integers \(D,m_*\ge1\). We may replace \(T_0\) by \(T_0\cap T\) since \(b_i\mid d_i\). Use the cover of Lemma~\ref{fixedlift}. Over a fixed field define that cover, split its marked fibers and include \(\mu_{D_p}\). Include also the following fixed data according to the genus. In genus zero include an identification with a line. In genus at least two include the Jacobian's \(p\)-torsion. In genus one include the origin, the data for all choices of \(Q\) in the proof of Theorem~\ref{mixfixed}, and the \(p\)-torsion of the Jacobians of the resulting cyclic covers.

For a given parameter adjoin a lift to \(X_0\) and, in genus one, a lift under multiplication by \(p\). Call the resulting field \(L\). It has bounded degree and is unramified over \(\Q\) outside \(m_*R(T_0)\), by the local calculation of Lemma~\ref{fixedlift} and good reduction of the multiplication map off fixed places. Here \(m_*\) includes all rational primes below the fixed exceptional places and all primes ramifying in the fixed field. There is no requirement that \(L\) be normal.

For each \(L\) the number of parameters is at most
\(C^{1+|T|}h_p(L)^a\) with fixed integral \(a\). In genus zero apply Lemma~\ref{basecost} to the lifted marks, whose weight exceeds two by the identity in the proof of Theorem~\ref{mixfixed}. In genus at least two apply that lemma to \(X_0/L\) with no further extension. In genus one the remaining cyclic specializations lie in Galois extensions of \(L\) of degree at most \(p\), unramified outside places over \(T\) and the fixed places. Use Lemma~\ref{basecost} for the fixed cyclic covers, allowing for the finitely many omitted points as before. In each case the number of places used is \(O(1+|T|)\). Sum over \(L\) and apply Lemma~\ref{fieldabsorb} to obtain \eqref{mobstar}, hence the first inequality.

For the second inequality one must avoid paying an extra factor for every possible preliminary product. Sum first over the exact full support \(T\). There are at most \(2^{|T|}\) subsets \(T_0\subseteq T\) with \(R(T_0)\le Z\). Absorb this factor into the exponential and use the Euler product of Section~\ref{marks}.
\end{proof}

\subsection{Uniformity over mixed orders}
The preceding estimate allows the preliminary map to depend on every mark. To remove this dependence we select at most three branch values for the preliminary cover, so that a single projective change of coordinate normalizes them.
Fix a finite set of primes \(\Pi\). Take the part of each \(d_i\) supported on \(\Pi\) and suppose this new list has weight greater than two. Discard ones and retain a hyperbolic sublist of length at most five. For each \(q\in\Pi\), cap its power in each remaining order at the least power of \(q\) at least seven. This preserves hyperbolicity. Indeed in a changed triple a changed entry is now at least seven and the other two cannot both be two, so the sum of reciprocals is at most \(1/7+1/2+1/3<1\). For four entries a single order above two suffices, and five always suffice. Capping at the first power at least five instead would change \((2,3,25)\) into a spherical triple.

Choose an inclusion-minimal hyperbolic sublist \(I\) of the capped orders. Define a preliminary divisor list \(\mathbf b\) on the original marks, setting all unspecified entries to one.
\begin{itemize}
\item For a triple take the three capped orders as the preliminary orders.
\item For a quadruple of all threes or a quintuple take all preliminary orders equal to one. A minimal quintuple consists only of twos.
\item For any other quadruple take as preliminary orders the three smallest capped orders. Their weight is strictly less than two: if it were equal to two, replacing the smallest by the largest could not increase it, forcing all four equal to three.
\end{itemize}

\begin{corollary}[Uniform choice of a preliminary triple]\label{mixedfinite}
With this choice put \(V=S\cup\Delta_I\). The two bounds of Theorem~\ref{markmobile} hold for the original orders, with \(R(T_0)^B\) and \(Z^B\) replaced by \((R(V)R(T_0))^B\) and \((R(V)Z)^B\), respectively. All constants depend only on \(F,\Pi\).
\end{corollary}
\begin{proof}
The single-prime cases with trivial preliminary list follow from Theorem~\ref{markmain}, absorbing \(C^{|V|}\) into a power of \(R(V)\). Otherwise normalize the preliminary triple to \(0,1,\infty\). The coordinate change preserves the local tests off \(V\). There are only finitely many normalized triples, so all their covers and fixed data may be chosen from a finite collection over fixed fields. For a hyperbolic triple use the genus at least two case of \eqref{mobstar}, with \(p=2\). Here the subsidiary full list consists just of the three preliminary orders, and all remaining exponents are zero. It is legitimate to count with these relaxed tests because each preliminary order divides the corresponding original one.

In the remaining case write \(u\) for the weight of the preliminary triple. If \(u=3/2\), the fourth order exceeds two, so it has a prime power divisor \(r\ge3\). If \(u>3/2\), take any prime divisor \(r\) of the fourth order. Then \(u+1-1/r>2\). Write \(r=p^\nu\) in either case. In applying Lemma~\ref{basecost}, enlarge the fixed field by \(\mu_{D_p}\) for each of the finitely many possible \(p\). The preliminary cover has genus zero. Its unramified fiber above the fourth mark gives a hyperbolic list of orders \(r\) by Riemann--Hurwitz. Adjoin all points of this fiber to the field \(L\) in the proof of \eqref{mobstar}. This costs bounded degree. Away from fixed places and \(V\), the fourth mark avoids the branch sections even in reduction, so the fiber is finite étale on the local model. Thus the additional extension is unramified there and the lifted marks remain disjoint in the fixed line coordinate, after excluding any fixed bad places of that coordinate. Lemma~\ref{basecost} applies uniformly. In both cases the resulting bound is
\[
 C^{1+|V|+|T|}\mathcal N_D\big(m_*R(V)R(T_0)\big)
\]
for constants depending only on \(F,\Pi\). This gives both assertions as before.
\end{proof}

For precision, isolate the following external field estimate, in the form recorded in \cite{unramfields}:
\[
 \textup{(UF)}\qquad
 \mathcal N_D(m)\ll_{D,\eta} m^\eta\qquad(\eta>0).
\]
The statement for arbitrary finite collections of fields there suffices, since the whole collection is finite by Lemma~\ref{fieldabsorb}. We separate this input from the preceding unconditional estimates.

\begin{corollary}[Using \textup{(UF)}]\label{mixedum}
Assume \textup{(UF)}. In Theorem~\ref{markmobile} and Corollary~\ref{mixedfinite} one may replace \(B\) by any \(\epsilon>0\), allowing constants to depend on \(\epsilon\). In particular, for the data of Corollary~\ref{mixedfinite},
\[
 N_{\mathbf d}(T)\ll_{F,\Pi,\epsilon}(R(V)R(T))^\epsilon,\qquad
 \#\{P:R_{\mathbf d}(P)\le Y\}\ll_{F,\Pi,\epsilon} R(V)^\epsilon Y^{1+\epsilon}.
\]
This applies to every fixed hyperbolic list by taking all its prime factors.
\end{corollary}
\begin{proof}
Set \(\eta=\epsilon/2\). By \textup{(UF)} the field count in \eqref{mobstar} is at most a constant times \(R(T_0)^\eta\). In the uniform version it is at most a constant times \((R(V)R(T_0))^\eta\). In both cases the fixed factor \(m_*^\eta\) is absorbed in the implied constant. For every finite set \(W\),
\[
 C^{|W|}=R(W)^\eta\prod_{v\in W}\frac{C}{(Nv)^\eta}
 \le R(W)^\eta\prod_{Nv<C^{1/\eta}}\frac{C}{(Nv)^\eta}
 \ll_{F,C,\eta}R(W)^\eta.
\]
Use this inequality first with \(W=V\). This leaves the factor \(C^{1+|T|}\) in the pointwise estimate and costs at most \(R(V)^\epsilon\) in total. The summation over exact supports in the proof of Theorem~\ref{markmobile} now gives the two moving-support estimates, since \(Z^\eta\le Z^\epsilon\).

For the first displayed conclusion take \(T_0=T\) and apply the same product inequality with \(W=T\). The two factors of \(R(T)^\eta\) give exactly \(R(T)^\epsilon\). For the last conclusion take \(Z=Y\) before increasing its exponent from \(\eta\) to \(\epsilon\). The resulting upper bound is
\[
 \ll R(V)^\epsilon Y^{1+\eta}\Lambda(Y)^A
 \ll_{\epsilon,A} R(V)^\epsilon Y^{1+\epsilon},
\]
since \(\sup_{u\ge0}(1+u)^A e^{-\eta u}<\infty\).
\end{proof}

\subsection{Quadratic preliminary lifts and a fractional moment}\label{momentproof}
For the two four-point signatures the first lift uses only square roots. A single quadratic extension can carry a large part of the \(3\)-torsion of the lifted field. Bounding its contribution on average will therefore suffice for a fractional moment.

\begin{proof}[Proof of Theorem~\ref{markmoment}]\hypertarget{proof.markmoment}{}
Retain only the four indicated orders, reduced to their displayed values. Enlarge \(V\) by the places over two and three, which changes \(R(V)\) by a bounded factor. The first stage of the cover can be taken multiquadratic.

For \((2,2,2,3)\) put the double marks at \(0,1,\infty\) and the remaining mark at \(\lambda\), in coordinate \(t\). Use
\[
 t=(x^2+1)^2/(4x^2),\qquad
 x=\sqrt t+\sqrt{t-1}.
\]
Indeed \(x^{-1}=\sqrt t-\sqrt{t-1}\), so
\[
 t=\tfrac14(x+x^{-1})^2,\qquad t-1=\tfrac14(x-x^{-1})^2 .
\]
The four points over \(\lambda\) are obtained by independent choices of signs. For \((2,2,3,3)\) put the doubles at \(0,\infty\), the triples at \(1,\lambda\), and take \(t=x^2\). Here the four points are \(\pm1,\pm\sqrt\lambda\). In both cases there is a multiquadratic extension \(L/F\) of degree at most \(32\) containing \(\mu_3\), the four points and a lift of the parameter. Indeed adjoin \(\sqrt{-3}\) and the indicated square roots for the marks and parameter. Off \(V\cup T\) the radicands have even valuation by the double orders and the noncollision of the marks. Hence \(L/F\) is unramified there. The four points remain disjoint off \(V\), by the displayed maps, which there are étale over the indicated triple marks. A failure of divisibility by three at one of these points lies over \(V\cup T\).

The number of possible fields \(L\) is at most \(C_F^{1+|V|+|T|}\) by the square-class count in Lemma~\ref{markpfields} over \(F\) at two, applied to at most five radicands. Define
\[
 \mathcal H_V(T)=\max_{K} h_3(K),
\]
where \(K=F\) or \(K/F\) is quadratic and unramified off \(V\cup T\). Then \(h_3(L)\le \mathcal H_V(T)^{32}\). Indeed the commuting involutions on \(\operatorname{Cl}(L)[3]\) diagonalize simultaneously over \(\F_3\). Each character space is invariant pointwise under the kernel of the character. The norm to its fixed field is injective on that space because extension after norm is multiplication by the size of the kernel, prime to three. For a character \(\chi\) put \(H_\chi=\ker\chi\), \(K_\chi=L^{H_\chi}\), and let \(\iota\) denote extension of ideals. On its eigenspace, written additively,
\[
 \iota\big(N_{L/K_\chi}c\big)=\sum_{\sigma\in H_\chi}\sigma c
 =|H_\chi|c,\qquad
 h_3(L)\le \prod_\chi h_3(K_\chi)\le \mathcal H_V(T)^{[L:F]} .
\]
The trivial character uses \(F\). Lemma~\ref{basecost}, used with four orders three over \(L\), now gives
\[
 N_{\mathbf d}(T)\le C^{1+|V|+|T|} \mathcal H_V(T)^a
\]
with \(C,a\ge1\) depending only on \(F\). Adjoining ninth roots of unity at this point would invalidate the multiquadratic argument.

For a quadratic \(K/F\) put \(r_K=R(\{v\notin V:v\text{ ramifies in }K\})\). The relative discriminant has norm \(\ll_F R(V)r_K\), since outside two the ramification is tame and at two the different is bounded. The Datskovsky--Wright estimate \cite[Theorem 6.9]{loww} yields
\[
 \sum_{K/F\text{ quadratic},\ r_K\le X} h_3(K)\ll_F R(V) X
 \qquad(X\ge1).
\]
Indeed, if \(h_3(K/F)\) denotes the size of the \(3\)-torsion in the kernel of the class-group norm, then
\[
 h_3(K)\le h_3(F)h_3(K/F),\qquad
 \sum_{\substack{[K:F]=2\\ N_{F/\Q}\mathfrak d_{K/F}\le W}} h_3(K/F)\ll_F W.
\]
Here \(\mathfrak d_{K/F}\) is the relative discriminant ideal. The second inequality follows by summing the cited asymptotic over the finitely many archimedean signatures and enlarging the constant on a bounded interval of \(W\ge1\). For each such field the number of supports containing its ramified primes outside \(V\) is \(O_F(Y/r_K)\) for \(r_K\le Y\), by counting integral ideals of norm at most \(Y/r_K\). Consequently, bounding the maximum by a sum and grouping \(r_K\) dyadically gives
\[
 \sum_{R(T)\le Y} \mathcal H_V(T)\ll_F Y R(V)(1+\log Y).
\]
In fact the contribution for \(2^i\le r_K<2^{i+1}\) is \(\ll_F (Y/2^i)R(V)2^{i+1}\), and \(K=F\) contributes \(O_F(Y)\).
Choose \(\theta=\min(1/2,\epsilon/2)\) and \(\delta=\theta/a\). Hölder's inequality bounds the required moment by
\[
 C^{\delta(1+|V|)}
 \left(\sum_{R(T)\le Y} \mathcal H_V(T)\right)^\theta
 \left(\sum_{R(T)\le Y} C^{\delta |T|/(1-\theta)}\right)^{1-\theta}.
\]
Apply the Euler product in Section~\ref{marks} to the last sum and absorb \(C^{\delta|V|}\) into \(O_{F,\epsilon}(R(V)^{\epsilon/2})\). This proves the moment estimate. Markov's inequality with \(B_H\delta\ge A+H\) proves the exceptional-set assertion.
\end{proof}

A moment below one cannot be summed as a first moment. In particular the estimate does not give a near-linear count of all points with \(R_{\mathbf d}\le Y\) for these two signatures. Large exceptional fibers must still be controlled. Nor does it count points subject only to lower bounds on positive orders.

\section{Projection to sublists and moments over permitted supports}\label{supportmeanproof}
The essential distinction in taking a first moment is between the exact support of a point and a larger set of permitted exceptional primes. A point can occur in many such sets. We account for that multiplicity explicitly.

\begin{lemma}[Projection to one inexpensive test]\label{packing6}
In Theorem~\ref{supportmean} the bound for points of exact cost at most \(Y\) holds also when \(\alpha=1\). For every integer \(j\ge1\) and every \(\epsilon>0\),
\[
 \#\{(P_1,\ldots,P_j):R(\bigcup_iT(P_i))\le Y\}
 \ll_{j,\epsilon}Y^{\alpha+\epsilon}.
\]
\end{lemma}
\begin{proof}
Ignore the fixed set of collisions of the marks. For a test \(I\), let \(T_I(P)\) be its failed places outside this enlarged ignored set. At a remaining place the reduction of \(P\) can equal at most one mark. If a primary test fails there, the original test at the same mark also fails because the primary order divides \(d_i\). Hence each prime in \(T(P)\) contributes its logarithm with coefficient at most \(\alpha\) to the sum
\[
 \sum_I\lambda_I\log R(T_I(P))\le\alpha\log R(T(P)).
\]
Since \(\sum_I\lambda_I=1\), at least one test of positive weight has \(\log R(T_I(P))\le\alpha\log R(T(P))\). For \(R(T(P))\le Y\) the corresponding test therefore costs at most \(Y^\alpha\), and the second bound of Theorem~\ref{markmain}, summed over the fixed collection of tests, proves the first claim. The same argument applies to any nonnegative weights of the places in the averaging step.

For tuples write \(U=\bigcup_iT(P_i)\). A place can then encounter several marks, so averaging the costs of the union directly would be unjustified. We choose the test for \(P_i\) only after removing the places already charged to \(P_1,\ldots,P_{i-1}\).

Given the first \(i-1\) points, put \(U_{i-1}=\bigcup_{l<i}T(P_l)\). Enlarge the ignored set by \(U_{i-1}\). The same projection bounds the number of choices with \(R(T(P_i)\setminus U_{i-1})\le Z\) by
\[
 C^{1+|U_{i-1}|}Z^\alpha(1+\log Z)^A.
\]
For \(R(U_{i-1})\le Y\) the first factor is \(O_{\epsilon,j}(Y^{\epsilon/(2j)})\), since only finitely many places have \(Nv<C^{2j/\epsilon}\). The disjoint decomposition of the union yields
\[
 \prod_{i=1}^{j} R\bigl(T(P_i)\setminus U_{i-1}\bigr)
 =R\left(\bigsqcup_{i=1}^{j}\bigl(T(P_i)\setminus U_{i-1}\bigr)\right)=R(U).
\] Round each up to a power of two \(Z_i\). Then \(\prod_i Z_i\le2^jY\). For each box use the bounds successively, discarding prefixes of cost greater than \(Y\). With at most \(O_j((1+\log Y)^j)\) boxes, the resulting upper bound is
\[
 \ll_{j,\epsilon}Y^{\epsilon/2}(2^jY)^\alpha(1+\log Y)^{j(A+1)}
 \ll_{j,\epsilon}Y^{\alpha+\epsilon}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{supportmean}]\hypertarget{proof.supportmean}{}
The count of points follows from Lemma~\ref{packing6}. Fix \(j\ge1\) and choose
\(\max(\alpha,1/2,1-1/d_F)<\beta<\theta\).
Let \(B_{\mathfrak u}(x)\) count squarefree integral ideals of norm at most \(x\) coprime to a squarefree ideal \(\mathfrak u\), and put \(u=N\mathfrak u\). For every \(\gamma>0\),
\[
 B_{\mathfrak u}(x)=
 \frac{\rho_F x}{\zeta_F(2)}
 \prod_{v\mid\mathfrak u}(1+(Nv)^{-1})^{-1}
 +O_{\beta,\gamma}(x^\beta u^\gamma).
\]
For the unit ideal let \(A_F(z)\) count integral nonzero ideals of norm at most \(z\), and let \(\mu_F\) be the ideal M\"obius function.
The ordinary ideal estimate in \cite[Theorems 19.8 and 19.12]{ideals6} gives \(A_F(z)=\rho_F z+O_F(z^{1-1/d_F})\) for \(z\ge1\). Inverting on square divisors gives
\begin{align*}
 B_{(1)}(x)
 &=\sum_{N\mathfrak a\le\sqrt{x}}
   \mu_F(\mathfrak a) A_F\bigl(x/(N\mathfrak a)^2\bigr)\\
 &=\rho_F x\sum_{N\mathfrak a\le\sqrt{x}}
   \frac{\mu_F(\mathfrak a)}{(N\mathfrak a)^2}
   +O_{F,\beta}\left(x^\beta\sum_{\mathfrak a}(N\mathfrak a)^{-2\beta}\right).
\end{align*} The error is summable since \(2\beta>1\), and extending the main sum costs \(O_F(\sqrt x)\) for \(x\ge1\). For \(0<x<1\) the assertion follows directly. In general convolve with the coefficients of \(\prod_{v\mid\mathfrak u}(1+(Nv)^{-z})^{-1}\). Their absolute series at \(\beta\) is at most \(\prod_{v\mid\mathfrak u}(1-(Nv)^{-\beta})^{-1}\ll_{\beta,\gamma}u^\gamma\), by separating small norms.

Identify the union \(U\) for each ordered tuple with its squarefree ideal \(\mathfrak u\). Its multiplicity among the permitted supports is exactly \(B_{\mathfrak u}(Y/u)\). Choose \(\gamma,\epsilon>0\) with \(\alpha+\epsilon+\gamma<\beta\). Lemma~\ref{packing6} and dyadic summation give
\(\sum_{\mathrm{tuples}}u^{-\beta+\gamma}<\infty\).
Thus the formula may be summed even over \(u>Y\), with total error \(O(Y^\beta)\). Each prime in \(U\) contributes \(1/(1+Nv)\) to the leading coefficient after extracting \(\rho_F Y/\zeta_F(2)\). Thus for every ordered tuple the local factors are precisely
\[
 u^{-1}\prod_{v\mid\mathfrak u}(1+(Nv)^{-1})^{-1}
 =\prod_{v\in U}\frac{1}{1+Nv}.
\]
All tuples here may have repeated entries, as required by the expansion of \(N_{\mathbf d}(T)^j\). The sum is positive since there are rational points off the finite list.
\end{proof}

The local factors also describe the limiting law. A prescribed prime enters a random squarefree ideal with a bias coming from the condition of squarefreeness. Only finitely many primes need to be observed to determine whether a fixed finite list of points is allowed.

\begin{corollary}[Limiting random count]\label{random6}
Choose \(T\) uniformly from \(R(T)\le Y\). Under Theorem~\ref{supportmean} the count \(N_{\mathbf d}(T)\) converges in distribution and in every positive real moment to the number of points \(P\) for which \(T(P)\subseteq\mathcal T\), where \(\mathcal T\) includes finite places independently with probabilities \(1/(1+Nv)\). This limiting count is almost surely finite.
\end{corollary}
\begin{proof}
For any fixed finite collection of primes the inclusion probabilities follow from the formula for \(B_{\mathfrak u}\) divided by \(B_{(1)}(Y)\). Inclusion-exclusion gives all patterns. Restricting to the finite list of points with \(R(T(P))\le L\) therefore gives convergence in law. The expectation of the omitted count is bounded uniformly for large \(Y\) by a constant times \(\sum_{R(T(P))>L}R(T(P))^{-1}\), since \(B_{\mathfrak u}(Y/u)\ll_F Y/u\). The same estimate holds in the independent model. This tail tends to zero by Lemma~\ref{packing6}. Monotone convergence gives every integral moment of the limit from the tuple sums. For \(q>t>0\) with \(q\) integral and \(M\ge1\), a nonnegative count \(N\) satisfies
\[
 \mathbb E\bigl[N^t\mathbf 1_{\{N>M\}}\bigr]\le M^{t-q}\mathbb E N^q.
\]
The \(q\)-th moments are uniformly bounded by Theorem~\ref{supportmean} after division by \(B_{(1)}(Y)\asymp_F Y\), and the same bound holds in the limiting model. Truncation now yields convergence of the \(t\)-th moments.
\end{proof}

\subsection{Relative height and the cost of the failed tests}\label{heightproofseven}

The projection argument can fail when omitting any one mark loses hyperbolicity. A height bound offers two other ways to count.
We may specify two values of linear forms, or specify one value together with two classes modulo powers. The second approach saves a power of the height in exchange for an increased cost at the exceptional places.

For this subsection let there be \(r\ge2\) fixed marks with integers \(d_i\ge2\), without a condition on the weight. At each place outside \(S\), each mark accepts order zero and any prescribed subset of the integers \(\ge d_i\). Write \(T(P)\) for the union of the failures. Set \(w_i=1-1/d_i\). We use the following two kinds of estimates, recording a height exponent \(a\) and a vector \(\mathbf b\) of costs. Unspecified entries are zero.
\begin{enumerate}
\item For distinct \(i,k\) use \(a=1/d_i+1/d_k\), \(b_i=w_i\), \(b_k=w_k\).
\item For distinct \(i,l,k\) suppose every accepted order at \(i,l\) is divisible by a fixed integer \(g\ge2\). Use \(a=1/d_k\), \(b_i=b_l=1\), \(b_k=w_k\).
\end{enumerate}
In the second case the same \(g\) is required at the two marks and at every prime off the fixed exceptional set. In the divisibility problem one can use any common divisor \(g\ge2\) of the two orders.

\begin{lemma}[Counting with previously allowed places]\label{heightcostseven}
Let \((a,\mathbf b)\) be any convex combination of the listed estimates and \(c=\max_i b_i\). For \(H,Z\ge1\), a finite set \(E\) of places and \(\epsilon>0\), one has
\[
 \#\{P:H_F(P)\le H,\ R(T(P)\setminus E)\le Z\}
 \ll_\epsilon C_\epsilon^{|E|}H^{a+\epsilon}Z^{c+\epsilon}.
\]
Here \(C_\epsilon\) and the implied constant depend only on the fixed data and \(\epsilon\). It suffices that the local tests satisfy the indicated acceptance and divisibility conditions.
\end{lemma}
\begin{proof}
Choose integral coordinates \(x,y\) with coordinate ideal \(\mathfrak c=x\mathcal O_F+y\mathcal O_F\) in a fixed finite system of integral ideal class representatives. This amounts to multiplying arbitrary coordinates by a generator of the quotient between two ideals in the same class. Multiplication by a unit arranges
\[
 \max(|\sigma x|,|\sigma y|)\ll_F H^{1/d_F}
 \qquad(\sigma:F\hookrightarrow\mathbb C).
\]
Indeed put \(M_\sigma=\max(|\sigma x|,|\sigma y|)\). With conjugate complex embeddings counted separately, the height formula is
\[
 H_F([x:y])=\frac{\prod_{\sigma:F\hookrightarrow\mathbb C} M_\sigma}{N\mathfrak c},
 \qquad
 \frac1{d_F}\sum_\sigma\log M_\sigma
 \le\frac{\log H+\log N\mathfrak c}{d_F}.
\] Subtract the mean of their logarithms and reduce in a bounded fundamental region of the logarithmic unit lattice, with the usual equal coordinates for complex conjugate embeddings. Fix integral linear forms \(L_i\) for the marks and put \(u_i=L_i(x,y)\ne0\). All conjugates satisfy the same upper bound up to fixed factors and \(|N_{F/\Q}u_i|\ll H\).

Add to \(S\) a fixed finite set including the collisions, primes of the coordinate ideals and primes where the chosen forms fail to be primitive. For counting new failures also ignore \(E\). Elsewhere at most one mark is met and its order is \(v(u_i)\). Write \(D_i\) for the product of norms of new failures at \(i\) after these exclusions. Then \(\prod_i D_i\le Z\). Round the \(D_i\) up to powers of two \(Z_i\), so that \(\prod_i Z_i\le2^r Z\). We count in this box.

First the number of possible values of \(u_i\) is
\[
 \ll_\eta C_\eta^{|E|} H^{1/d_i+\eta}Z_i^{w_i+\eta}
 \qquad(\eta>0).
\]
To see this, fix its squarefree ideal of new failures \(\mathfrak b\), of norm \(D_i\). For \(\sigma_0=1/d_i+\eta/2<1\), bound the number of possible integral ideals of norm at most \(O(H)\) by weighting them with the inverse \(\sigma_0\)-th power of their norm and multiplying by \(O(H^{\sigma_0})\). The Euler product outside the exceptions and \(\mathfrak b\) is bounded by
\[
 \prod_v\left(1+\sum_{t\ge d_i}(Nv)^{-\sigma_0t}\right)<\infty.
\]
At an exceptional prime the unrestricted factor is bounded by \(C_\eta\). At \(v\mid\mathfrak b\) the exponent is positive, giving a factor at most \(C_\eta(Nv)^{-\sigma_0}\). Write \(\omega(\mathfrak b)\) for the number of distinct prime divisors. Only finitely many primes have \(Nv<C_\eta^{2/\eta}\), so \(C_\eta^{\omega(\mathfrak b)}\ll_\eta D_i^{\eta/2}\). Summing over \(\mathfrak b\) costs
\[
 \sum_{N\mathfrak b\le Z_i} (N\mathfrak b)^{-\sigma_0+\eta/2}
 = \sum_{N\mathfrak b\le Z_i} (N\mathfrak b)^{-1/d_i}
 \ll_F Z_i^{\,1-1/d_i},
\]
by dyadic summation and \(A_F(z)\ll_F z\). Large \(\eta\) follow by decreasing it. For each ideal the generators in the archimedean box differ by units with logarithms \(O(1+\log H)\), since a nonzero integral norm is at least one. The resulting logarithmic power is absorbed in \(H^{\eta/2}\). Any two of the \(u_i\) determine the representative, proving the first type of estimate before maximizing the costs.

For the second type, multiply a relation between the three forms by a fixed scalar to write
\[
 A u_i+B u_l=D u_k,\qquad A,B,D\in\mathcal O_F\setminus\{0\}.
\]
The possible residues of the ideal valuations of \(u_i\) modulo \(g\) give at most
\(O_\eta(C^{|E|} Z_i^{1+\eta})\) choices. Indeed they vanish off the exceptions and new failures, and for a fixed failure ideal there are at most \(g\) choices at each of its primes. The ordinary ideal count and the bound on \(g^{\omega(\mathfrak b)}\) suffice. The same holds for \(u_l\). Each residue pattern gives only boundedly many classes in \(F^\times/F^{\times g}\). The kernel of the valuation map modulo \(g\) is an extension of a subgroup of \(\operatorname{Cl}(F)[g]\) by the units modulo \(g\)-th powers, as seen by taking the ideal whose \(g\)-th power is principal. Both groups are finite.

Fix the two classes and an actual value of \(u_k\). We claim that only \(O_\eta(H^\eta)\) pairs \(u_i,u_l\) remain, uniformly even as the classes vary. Choose any representatives \(a_i,a_l\) of the two classes. Work in the field
\[
 K=F(\mu_g,(A a_i)^{1/g},(-B a_l)^{1/g}),
\]
of degree bounded in terms of the fixed data. There are \(\xi,\upsilon\in K\) satisfying
\[
 \xi^g=A u_i,\qquad \upsilon^g=-B u_l,\qquad
 \prod_{\zeta\in\mu_g}(\xi-\zeta\upsilon)=D u_k .
\]
These roots are integral because their powers are integral, irrespective of the sizes and denominators of the chosen representatives. All conjugates of each factor have size \(O(H^{1/(g d_F)})\). Each factor ideal divides \((D u_k)\) in \(K\). The number of divisors is \(O_\eta(H^\eta)\) for every \(\eta>0\), uniformly in \(K\), by the ordinary integer divisor bound applied to the ideal norm, raised to a bounded degree power since at most \([K:\Q]\) prime ideals lie above each rational prime. The norm of the product is \(O(H^{[K:F]})\).

For each divisor the number of possible generators with the stated bound is uniformly polylogarithmic. All absolute values at the embeddings are bounded below by a fixed negative power of \(2H\) by integrality of the norm. In bounded degree, logarithmic vectors of units modulo roots of unity have uniformly positive separation. Indeed the multiplicative absolute heights of nontorsion units of bounded degree are bounded away from one by Northcott's theorem and Kronecker's theorem. The number of roots of unity is also uniformly bounded. Packing in the logarithmic box proves the assertion. In fact if \(w_1=\xi-\zeta_1\upsilon\) and \(w_2=\xi-\zeta_2\upsilon\) with \(\zeta_1\ne\zeta_2\), then
\[
 \upsilon=\frac{w_1-w_2}{\zeta_2-\zeta_1},\qquad
 \xi=w_1+\zeta_1\upsilon,\qquad
 (u_i,u_l)=\bigl(\xi^g/A,-\upsilon^g/B\bigr).
\] Taking the divisor estimates with smaller exponents proves the claim about pairs. Combining it with the value estimate for \(u_k\) gives the second type.

For each box let \(M\) denote the number of parameters under consideration. For a convex combination \((a,\mathbf b)=\sum_{\nu}\lambda_\nu(a_\nu,\mathbf b_\nu)\), take the weighted geometric mean of the separate bounds for \(M\). Choosing their auxiliary exponents sufficiently small gives
\[
 M\ll_\eta C_\eta^{|E|} H^{a+\eta}\prod_i Z_i^{b_i+\eta}
 \le C_\eta^{|E|}H^{a+\eta}(2^r Z)^{c+\eta}.
\]
Summing over \(O((1+\log Z)^r)\) boxes and taking \(\eta\) small proves the lemma.
\end{proof}

For example, using only pairs put \(c=2/\sum_i w_i^{-1}\). If \(c/w_i\le1\) for all \(i\), choose pair weights giving inclusion probabilities \(c/w_i\). This is possible because the polytope \(\{0\le t_i\le1,\ \sum t_i=2\}\) has only pair indicators as vertices. Two fractional entries could be perturbed oppositely and a unique fractional entry is impossible. The resulting \(a\) is \(2-rc\). This argument works even when every test is a lower bound on positive orders.

For an ordered tuple the first point bears the cost of its entire support. Later points need only pay for newly appearing primes. Their heights still depend on their individual supports, which explains why the two height exponents appear with different coefficients below.

\begin{proposition}[A height range for integral moments]\label{heighttupleseven}
Let \(a,c\) be as in Lemma~\ref{heightcostseven}. Let \(a_*\) be the smallest height exponent of any available estimate. For an integer \(j\ge1\) put
\[
 \lambda_j=c+\beta(a+(j-1)a_*).
\]
If \(\lambda_j<1\), the asymptotic of Theorem~\ref{heightseven} holds for these tests with \(1-\delta\) any number strictly between
\(\max(1-(1-\lambda_j)/j,1/2,1-1/d_F)\) and one. The random count in Corollary~\ref{random6}, restricted to \(\mathcal P_\beta\), gives the limiting law and the moments of orders \(0<t\le j\).
\end{proposition}
\begin{proof}
For an ordered tuple of points of \(\mathcal P_\beta\) with union of cost at most \(Y\), permute the tuple so the largest individual cost occurs first, at bounded multiplicity. Round that first cost up to a dyadic \(X\le2Y\). Every point now has height at most \(B_0 X^\beta\). Lemma~\ref{heightcostseven} bounds the first count by \(O_\epsilon(X^{c+\beta a+\epsilon})\).

For each subsequent point take as \(E\) the union of previous supports and round the product of newly added primes up to a power of two. The product of all these rounded costs is
\[
 \ll_j\min(Y/X,X^{j-1}).
\]
Indeed the first exact cost exceeds \(X/2\), and each remaining point contributes at most \(X\). The lemma with exponent \(a_*\) costs at most the first power of each new product up to an arbitrarily small loss, because all listed costs are at most one. The factors \(C_\epsilon^{|E|}\) are \(O_{\epsilon,\eta}(Y^\eta)\) for any \(\eta>0\), since \(R(E)\le Y\). Absorbing the dyadic choices and taking all intermediate losses sufficiently small, the tuple count is
\[
 \ll_\epsilon Y^\epsilon
 \max_{1\le X\le 2Y} X^{\lambda_j}\min(Y/X,X^{j-1})
 \ll_\epsilon Y^{1-(1-\lambda_j)/j+\epsilon}.
\]
Indeed, on \(X\le Y^{1/j}\) use \(X^{\lambda_j+j-1}\le Y^{(\lambda_j+j-1)/j}\).
On \(X\ge Y^{1/j}\) use \(YX^{\lambda_j-1}\le Y^{1+(\lambda_j-1)/j}\), where the direction of the inequality uses \(\lambda_j<1\). This use of new primes is essential since the largest individual support need not contain the others.

The coprime ideal summation in the proof of Theorem~\ref{supportmean} now applies with the displayed tuple exponent replacing \(\alpha\). The same argument works for every smaller positive integral order. The finite truncation and first moment tail in Corollary~\ref{random6} give convergence in law. Monotone convergence in the independent model identifies its \(j\)-th moment with the normalized series, so the endpoint moment converges too. Smaller real powers follow by uniform integrability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{heightseven}]\hypertarget{proof.heightseven}{}
Label the marks in the given order. For \((2,2,2,3)\) average equally over the three ways to take two quadratic marks in the second estimate and the last mark as \(k\). Each quadratic mark has cost \(2/3\) and the last also has cost \(2/3\). Thus \(c=2/3,\ a=a_*=1/3\). For \((2,2,3,3)\) give weight \(1/2\) to the first estimate on the two cubic marks, and weight \(1/4\) to each second estimate with the two quadratic marks and one cubic mark. All four costs equal \(1/2\) and \(a=1/2,\ a_*=1/3\). The bounds on points follow from the lemma with \(E=\varnothing,\ H=B_0 Y^\beta,\ Z=Y\). In order of the two signatures, the exponents in Proposition~\ref{heighttupleseven} become
\[
 \lambda_j=\frac23+\frac{j\beta}{3},
 \qquad
 \lambda_j=\frac12+\frac{(2j+1)\beta}{6}.
\]
The inequalities \(\lambda_j<1\) are exactly the stated moment ranges. Only the quadratic marks are used to extract roots, so the cubic tests allow either interpretation.
\end{proof}

For comparison the pair estimates alone give the first moment ranges \(\beta<11/14\) and \(\beta<5/6\), respectively. Those ranges apply even when all tests impose lower bounds on positive orders. For the two signatures with exact quadratic tests, every \(\beta<1\) is available even if further marks are added, by using the same estimates with zero costs on the other marks. The height comparison in this assertion uses the full exact support including the new marks. In particular this is a restriction on the points themselves. The estimate does not bound the contribution of points above the stated height range.

\begin{corollary}[Longer lists and larger orders]\label{familyheightseven}
Suppose \(r\ge4\) and all accepted orders at the first two marks are multiples of a common \(g\ge2\). At the other marks require only that accepted positive orders be at least \(d_i\). Put \(s'=\sum_{i=3}^r1/(d_i-1)\). The first moment formula with a power saving holds for
\[
 \beta<\tfrac12+\frac{r-3}{2s'}.
\]
In particular the range for \((2,2,m,m)\) with \(m\ge3\) is \(\beta<(m+1)/4\). For \((2,2,2,m)\) with \(m\ge3\) and the first three tests requiring even orders, one can take \(\beta<(2m-1)/(m+2)\).
\end{corollary}
\begin{proof}
Treat the first two marks together as a single index of weight one, retaining weights \(w_i\) at the remaining indices. Choose pairs of indices with inclusion probabilities \(c\) for the combined index and \(c/w_i\) for the others, where \(c=2/(r-1+s')\). These numbers sum to two and are at most one, since each reciprocal weight is at most two and there are at least two other indices of reciprocal weight at least one. A pair containing the combined index uses the second estimate in Lemma~\ref{heightcostseven}. This gives \(a=\sum_{i=3}^r c/(w_i d_i)=cs'\) and maximal cost \(c\). Hence
\[
 \frac{1-c}{a}=\frac{r-3+s'}{2s'}=\frac12+\frac{r-3}{2s'} .
\]
Apply Proposition~\ref{heighttupleseven}.

For the last assertion use only the second estimate with \(g=2\). With probability \(5m/(7m-6)\) use the last mark for \(k\) and choose two of the first three uniformly. Otherwise choose \(k\) among the first three uniformly and use the remaining two quadratic marks for the roots. Writing \(q=5m/(7m-6)\), one obtains
\[
 c=\frac{2q}{3}+\frac{5(1-q)}{6}=q(1-1/m)=\frac{5m-5}{7m-6},
 \qquad
 a=\frac q m+\frac{1-q}{2}=\frac{m+2}{7m-6}.
\]
Thus \((1-c)/a=(2m-1)/(m+2)\), as asserted.
\end{proof}

\subsection{Choosing the estimate from the point}\label{localcutproof8}

A fixed convex combination treats each point with the same estimate. Keeping the individual products \(D_i(P)\) lets us choose an estimate after seeing how the failures are distributed. In a tuple we make this choice for a point of greatest height. The remaining points can then use the smallest available height exponent.

\begin{proof}[Proof of Theorem~\ref{localcut8}]\hypertarget{proof.localcut8}{}
Put \(A=a+(j-1)a_*\) for each estimate. The maximum defining \(L_j\) is unchanged by admitting convex combinations. Indeed the quotient defining \(\log L_j\) for a mixture is a weighted mean of the individual quotients, with the mixture weights multiplied by the respective \(A\)'s and renormalized. To see this, write \(A_\nu=a_\nu+(j-1)a_*\) and \(Q_\nu=\sum_i(1-b_{\nu,i})\log D_i(P)\) for the elementary estimates. For weights \(\lambda_\nu\) summing to one, the quotient of the mixture is
\[
 \frac{\sum_\nu\lambda_\nu Q_\nu}{\sum_\nu\lambda_\nu A_\nu}
 =\sum_\nu\frac{\lambda_\nu A_\nu}{\sum_\kappa\lambda_\kappa A_\kappa}
     \frac{Q_\nu}{A_\nu}
 \le \max_\nu\frac{Q_\nu}{A_\nu}=\log L_j(P).
\]
In particular a mixture with largest cost \(c\) gives \(L_j\ge R^{(1-c)/A}\). Thus every earlier strict uniform range from Proposition~\ref{heighttupleseven} is included for sufficiently small \(\delta\), with a fixed change to \(B_0\) for collisions. All tuple bounds below are inherited by arbitrary fixed subsets of \(\mathcal A\).

Fix \(1\le m\le j\). Consider ordered \(m\)-tuples in \(\mathcal A^m\) with union of cost at most \(Y\). Put a point of largest height first, at multiplicity at most \(m\). Round its height and its individual products up to powers of two \(H,Z_i\), and write \(X=\prod Z_i\). Then
\[
 X\ll Y,\qquad H\ll X^{(1-\delta)/(j a_*)}.
\]
Separate the finitely many choices of a maximizing estimate for this first point. It gives
\[
 H^{A/(1-\delta)}\ll\prod_i Z_i^{1-b_i}.
\]
Before maximizing the costs, the box estimate in the proof of Lemma~\ref{heightcostseven} bounds the first count, up to \(O_\epsilon(Y^\epsilon)\) factors, by
\[
 H^a\prod_i Z_i^{b_i}
 \ll X H^{-(j-1)a_*-\delta A/(1-\delta)} .
\]
The extra fixed exclusions made there do not affect this estimate. They remove only bounded factors from each \(D_i\). For each later point use the previous union as \(E\) and the estimate of height exponent \(a_*\). Its count costs at most \(H^{a_*}\) times the rounded product of its new failures, up to arbitrarily small powers of \(Y\). The argument of Proposition~\ref{heighttupleseven} applies since the running union has cost at most \(Y\). If \(P_1\) is the first point, then \(X\le 2^r R(T(P_1))\) because the products outside collisions are pairwise coprime as ideals. Thus the product of all later rounded new costs is at most \(2^{m-1}Y/R(T(P_1))\ll Y/X\). Since \(m\le j\) and \(A\ge ja_*\), the count in a height box is therefore
\[
 \ll_\epsilon Y^\epsilon
 \min\{H^{2j},\, YH^{-j\delta a_* /(1-\delta)}\}.
\]
Here the first bound counts arbitrary points using the balanced integral coordinates in Lemma~\ref{heightcostseven}. The lattice of integers in the archimedean box gives \(O_F(H)\) choices per coordinate. All dyadic specifications cost only powers of \(1+\log Y\). Splitting at
\(H=Y^{1/(2j+j\delta a_* /(1-\delta))}\)
gives the tuple exponent
\[
 \sigma=\frac{2(1-\delta)}{2(1-\delta)+\delta a_*}
\]
up to arbitrarily small losses. The ideal summation of Theorem~\ref{supportmean} gives the stated asymptotics.

We prove the distributional rate in a form also valid for Theorem~\ref{supportmean} at any fixed moment order. It suffices that the union count for each integral order through \(j\) be \(O(Y^\tau)\) for a common \(\tau<1\). Let \(L>2\) and retain only points whose failures all have norm at most \(L\). For this step also require \(R(T(P))\le L\). The expected loss in every integral moment through \(j\) is \(O(L^{\tau-1})\) in both models. Indeed any omitted tuple has union cost \(u>L\), and its probability is \(O(1/u)\) by the ideal count or independence. Sum dyadically. This works for every real \(0<t\le j\) as well, since \(x^t-y^t\le x^j-y^j\) for integers \(x\ge y\ge0\). For \(y=0\) this follows from \(x\in\{0\}\cup[1,\infty)\), and for \(y\ge1\) it follows by integrating \(tz^{t-1}\le jz^{j-1}\) on \([y,x]\). The probability of changing the count is bounded by the first moment loss.

Let \(\mathfrak q\) be the product of all primes of norm at most \(L\). A particular intersection of the random support with these primes, represented by \(\mathfrak b\mid\mathfrak q\), has empirical probability
\[
 B_{\mathfrak q}(Y/N\mathfrak b)/B_{(1)}(Y).
\]
Fix \(\theta_0\) strictly between \(\max(1/2,1-1/d_F)\) and one. In the ideal estimate of Theorem~\ref{supportmean}, first use the unrestricted squarefree count with error \(O(x^{\theta_0})\) for \(x\ge1\). We may replace \(\theta_0\) by any \(\xi\in[\theta_0,1)\) uniformly, extending the estimate to \(0<x<1\) by the empty count. Convolution gives error at most
\[
 C x^\xi\prod_{v\mid\mathfrak q}(1-(Nv)^{-\xi})^{-1}.
\]
After division by \(\rho_F Y/\zeta_F(2)\), the main term is exactly the independent probability
\[
 \frac1{N\mathfrak b}\prod_{v\mid\mathfrak q}(1+(Nv)^{-1})^{-1}
 =\prod_{v\mid\mathfrak b}\frac1{1+Nv}
   \prod_{\substack{v\mid\mathfrak q\\v\nmid\mathfrak b}}\frac{Nv}{1+Nv}.
\] Summing the errors over \(\mathfrak b\) and including the denominator error bounds the total variation distance of the two intersection laws by
\[
 \ll Y^{\xi-1}\prod_{v\mid\mathfrak q}
       \frac{1+(Nv)^{-\xi}}{1-(Nv)^{-\xi}}.
\]
For large \(L\) put \(\xi=1-(\log\log L)/(2\log L)\). The logarithm of the product satisfies the bound \(O_F(\sqrt{\log L}\log\log L)\), which is \(o(\log L)\).
Indeed \((Nv)^{-\xi}\le\sqrt{\log L}/Nv\) and
\(\sum_{Nv\le L}1/Nv\le e\log\zeta_F(1+1/\log L)\)
by the Euler product. The retained count is \(O(L^\tau)\), so comparison of all its indicated moments costs at most an extra \(O(L^j)\). Write \(\ell=\log L=c_0\sqrt{\log Y\log\log Y}\). Then
\[
 (1-\xi)\log Y=\frac{\log\ell}{2\ell}\log Y
   \sim \frac{\ell}{4c_0^2}.
\]
Choose \(c_0>0\) sufficiently small that \(1/(4c_0^2)>j+1\). Combining the intersection estimate with both truncation errors proves the rate for moments and for total variation of the count. The limiting count is finite almost surely by its finite first moment.
\end{proof}

The next optimization identifies which cost proportions force the smallest height range. It is a finite problem on the real simplex because each elementary estimate contributes an affine function of the normalized logarithmic costs.

\begin{proposition}[Smallest height ranges over all cost proportions]\label{costfaces8}
Use either list of Theorem~\ref{heightseven}, with either permitted cubic convention. For \(R>1\) write \(x_i=\log D_i/\log R\) and \(u=\sum_{d_i=3}x_i\). Regard \(f_j=\log L_j/\log R\) as a function on the whole simplex \(x_i\ge0,\ \sum x_i=1\). Then \(f_1\ge1\), with equality precisely as follows.
\begin{enumerate}
\item For \((2,2,2,3)\) the three quadratic proportions are equal and \(u\le2/5\).
\item For \((2,2,3,3)\) both cubic proportions are \(1/4\), and the two quadratic proportions have sum \(1/2\).
\end{enumerate}
For \(j\ge2\) the minima of \(f_j\) on the simplex are \(11/(5j+9)\) and \(15/(7j+11)\), respectively.
\end{proposition}
\begin{proof}
Here \(a_*=1/3\). First suppose \(j=1\). For the first list, taking roots at two quadratics and using the cubic value gives \(3x_i+u\) for the omitted quadratic \(i\). These three numbers average to one. Equality therefore forces \(x_i=(1-u)/3\). Taking the third quadratic value in place of the cubic then gives \(2u+(1-u)/3\), at most one precisely when \(u\le2/5\). The two types of simple pairs give \((2+u)/3\) and \(1-3u/5\), both at most one.

For the second list the cubic pair gives \(3/2-u\). The two estimates using roots at the quadratics give \(3u-2x_i\) for each cubic value \(i\), averaging \(2u\). The maximum is at least one and equality requires \(u=1/2\) and equal cubic proportions. Conversely, the quadratic pair then gives \(3/4\), and any mixed pair gives \((5/6-x_i/2)/(5/6)\) with \(i\) quadratic. If both cubic tests require divisibility, roots can also be taken at the cubics. Using a quadratic value then gives \(1-x_i\). All these bounds are at most one.

For \(j\ge2\) average the simple pair estimates as after Lemma~\ref{heightcostseven}. The resulting \((c,a)\) are \((4/15,14/15)\) and \((2/7,6/7)\), giving the two stated lower bounds by \((1-c)/(a+(j-1)a_*)\). To verify attainment, distribute the mass equally within each type of mark, using
\[
 u=\frac{j+4}{5j+9}\quad\text{or}\quad
 u=\frac{3j+9}{7j+11},
\]
respectively. For the first list the simple pair values
\[
 \frac{2+u}{j+2},\qquad\frac{5-3u}{2j+3}
\]
are both \(11/(5j+9)\). The remaining values \(1/j\) and \((1+5u)/(2j+1)\) are no larger for \(j\ge2\). Indeed after substitution the two differences from \(11/(5j+9)\) are
\[
 \frac{6j-9}{j(5j+9)},\qquad
 \frac{12j-18}{(2j+1)(5j+9)}.
\] For the second list the simple pair values
\[
 \frac{3(1+u)}{2(j+2)},\qquad
 \frac{9-u}{2(2j+3)},\qquad
 \frac{3-2u}{j+1}
\]
are all \(15/(7j+11)\). Roots at the quadratics give \(2u/j\), and roots at the cubics, when available, give \(9(1-u)/(2(2j+1))\). Subtracting these two root estimates from \(15/(7j+11)\) gives
\[
 \frac{9j-18}{j(7j+11)},\qquad
 \frac{12j+6}{(2j+1)(7j+11)},
\]
respectively. Both are nonnegative for \(j\ge2\).
\end{proof}

In the first list, if one quadratic accounts for all the failures, taking roots at the other two and the cubic value gives \(L_1=R^3\). In the second list the same value occurs if all failures are at one cubic, by using the other cubic value and the two quadratic roots. Indeed \(L_j\le R^{3/j}\) and these choices attain this upper bound for every \(j\). More generally if the indicated mark accounts for at least a fraction \(1-\eta\) of the logarithmic cost, the same estimates give \(L_j\ge R^{3(1-\eta)/j}\). For example, the first moment includes points of height at most \(B_0R^2\) when this fraction is at least \(3/4\), by taking \(\delta=1/9\). If \(R=1\), every \(L_j=1\). The optimization concerns the elementary estimates on real cost proportions. It asserts neither realization of all proportions by points nor failure of an asymptotic above the resulting ranges.

\subsection{Truncation by quadratic class groups}
The following estimate separates control of a typical support from control of the sum over all supports. It shows where a high moment of quadratic \(3\)-torsion would enter if the height restriction were removed.

\begin{proposition}[Truncating the class-group obstruction]\label{clean6}
Use \(V,\mathcal H_V(T),a,r_K\) from the proof of Theorem~\ref{markmoment}, including the primes above two and three in \(V\). For \(L\ge1\) and integers \(j\ge1\),
\begin{align*}
 \sum_{\substack{R(T)\le Y\\\mathcal H_V(T)\le L}} N_{\mathbf d}(T)^j
 &\le C_j^{1+|V|} L^{aj}Y(1+\log Y)^{A_j},\\
 \#\{T:R(T)\le Y,\ \mathcal H_V(T)>L\}
 &\ll_F Y R(V)(1+\log Y)/L.
\end{align*}
The constants in the first line depend only on \(F,j\). For fixed \(V\), a sufficient additional hypothesis to bound the unrestricted \(j\)-th moment by \(O(Y(1+\log Y)^{A'})\) is that, for some \(b>aj\) and \(B\ge0\),
\[
 \sum_{K/F\ {\rm quadratic},\ r_K\le x} h_3(K)^b\ll x(1+\log x)^B\qquad(x\ge1).
\]
\end{proposition}
\begin{proof}
For the first line sum \(C^{j(1+|V|+|T|)} L^{aj}\) by the squarefree Euler product of Section~\ref{marks}. For the second apply Markov's inequality to the bound for \(\sum_T \mathcal H_V(T)\) established above. Under the extra hypothesis, summing the upper bound \(O_F(Y/r_K)\) for the multiplicity of a field over dyadic intervals yields \(\sum_{R(T)\le Y}\mathcal H_V(T)^b\ll Y(1+\log Y)^{B+1}\), including the constant contribution from \(F\). Set \(q=b/(aj)>1\) and \(q'=b/(b-aj)\). H\"older's inequality yields
\[
 \sum_{R(T)\le Y} N_{\mathbf d}(T)^j
 \le C^{j(1+|V|)}
 \left(\sum_{R(T)\le Y}\mathcal H_V(T)^b\right)^{1/q}
 \left(\sum_{R(T)\le Y}C^{jq'|T|}\right)^{1/q'} .
\]
The squarefree Euler product again bounds the second sum by \(Y\) times a power of \(1+\log Y\).
\end{proof}
An exceptional set of small cardinality need not make a small contribution to a moment. No bound of the hypothesized order for these higher class-group moments is assumed in the two unconditional inequalities.

\subsection{A maximal estimate without height restrictions}\label{maxproof9}
The fractional moment also controls a different statistic without discarding any point. Each candidate subset has a small probability of lying in the permitted support. A logarithmic weight makes these probabilities summable after weighting by the counts.

\begin{proof}[Proof of Theorem~\ref{maximal9}]\hypertarget{proof.maximal9}{}
Write \(W=T_Y\) or \(W=\mathcal T\). For any finite \(U\) one has \(\Pr(U\subseteq W)\ll_F 1/R(U)\), by the ideal estimate in the proof of Theorem~\ref{supportmean} in the first case, and by multiplication in the second. For \(L\ge1\) put
\[
 \mathcal E_L(W)=\sum_{\substack{U\subseteq W,\ U\ {\rm finite}\\R(U)>L}}
        \frac{(1+N(U))^\delta}{\Lambda(R(U))^{B\delta}}.
\]
There are countably many finite subsets. Nonnegativity allows expectation inside the sum. On \(2^i\le R(U)<2^{i+1}\), Theorem~\ref{markmoment} and the ordinary ideal count show that the contribution to the expectation is \(O((1+i)^{A-B\delta})\). More explicitly, \((1+x)^\delta\le 2^{\max(\delta-1,0)}(1+x^\delta)\) for \(x\ge0\), so
\begin{align*}
 \mathbb E \mathcal E_L(W)
 &\ll\sum_{i\ge\lfloor\log_2 L\rfloor}
 \frac{\displaystyle\sum_{R(U)\le2^{i+1}}(1+N(U)^\delta)}
      {2^i(1+i)^{B\delta}}\\
 &\ll \sum_{i\ge\lfloor\log_2 L\rfloor}(1+i)^{-1-\xi}
 \ll \Lambda(L)^{-\xi},
\end{align*}
uniformly in \(Y\). This proves the probability bound by Markov's inequality. Adding the empty subset bounds the \(\delta\)-moment of the supremum. In particular almost surely only finitely many terms in the supremum can be at least one, while the empty subset contributes at least one. This proves attainment.

For \(0<t\le\delta\) let \(Z_{B,L}\) denote the same supremum restricted to \(R(U)\le L\). A change to the maximum or the chosen subset forces an omitted term at least one. Hence
\[
 0\le Z_B(W)^t-Z_{B,L}(W)^t\le \mathcal E_L(W),\qquad
 \Pr(\mathcal E_L(W)\ge1)\le\mathbb E \mathcal E_L(W).
\]
The truncated statistic together with its maximizing subset is a function of the intersection with primes of norm at most \(L\). The \(t\)-th power of the truncated maximum is deterministically \(O(L\Lambda(L)^A)\), by the same moment estimate summed over \emph{all} \(U\) of norm at most \(L\). The intersection comparison in the proof of Theorem~\ref{localcut8} depends only on the two laws on primes. Taking \(\log L=c_0\sqrt{\log Y\log\log Y}\) with \(c_0>0\) small enough makes its total variation bound \(O(L^{-3})\), since \(1/(4c_0^2)>4\) suffices. Thus the difference of the truncated moments is \(O(L^{-2}\Lambda(L)^A)\). For fixed \(B,\delta,A\) the sum of the two truncation errors and the comparison error is
\[
 \ll \Lambda(L)^{-\xi}+L^{-2}\Lambda(L)^A
 \ll (\log Y\,\log\log Y)^{-\xi/2}.
\]
The joint law obeys the same bound because the truncated count and the chosen witness are deterministic functions of the same intersection with the small primes. A deterministic map cannot increase total variation, by pulling back events.
\end{proof}

The preliminary square roots also locate the possible source of a large count more precisely. Keep the four reduced orders of Theorem~\ref{markmoment}. Use the coordinates and the enlarged \(V\) from its proof. For each point \(P\) with normalized coordinate \(t\), let \(D_i^{(2)}(P)\) now denote the product of the norms of the primes outside \(V\) where the \(i\)-th \emph{reduced double} test fails. For the three doubles order them as \(0,1,\infty\), and for two use \(0,\infty\). Write \(r_K\) as in Proposition~\ref{clean6}. Define \(L(P)\) by adjoining to \(F\) the square roots of the entries in the corresponding row of the table
\[
 \begin{array}{c|l}
 (2,2,2,3)& -3,\lambda,\lambda-1,t,t-1\\
 (2,2,3,3)& -3,\lambda,t .
 \end{array}
\]
For \(H\ge1,\ B>1\) keep the points satisfying
\[
 h_3(K)\le H \Lambda(r_K)^B\qquad
       \text{for every quadratic }F\subset K\subseteq L(P).
\]
Write \(N_{H,B}(T)\) for their count with \(T_{\mathbf d}(P)\subseteq T\). This restriction is intrinsic to the point and is independent of its permitted support.

\begin{proposition}[Conductor of the quadratic obstruction]\label{conductor9}
For fixed data and \(B>1\), the following hold with no height cutoff.
\begin{enumerate}
\item Every \(r_K\) above divides some \(D_i^{(2)}(P)D_j^{(2)}(P)\) for two distinct doubles. For three doubles the possible products are the three pair products and one.
\item For each integer \(m\ge1\) there are constants \(a,A_m\) independent of \(H,Y\) with
\[
 \sum_{R(T)\le Y} N_{H,B}(T)^m \ll_{B,m} H^{am}Y \Lambda(Y)^{A_m}.
\]
\item In either support model the probability that some point permitted by some finite subset violates the restriction at a field with \(r_K>Z\) is \(O_B(H^{-1}\Lambda(Z)^{1-B})\) for \(Z\ge1\). Including all conductors gives \(O_B(H^{-1})\).
\end{enumerate}
\end{proposition}
\begin{proof}
Every quadratic subfield is obtained by a product of radicands modulo squares. Outside \(V\) the constant radicands are units. For three doubles, at \(0\) only \(t\) can contribute odd valuation, at \(1\) only \(t-1\), and at infinity both have the same negative valuation. Thus \(t,t-1,t(t-1)\) have odd supports respectively on the pairs \((0,\infty),(1,\infty),(0,1)\), with exactly the corresponding failed tests. For two doubles \(t\) has odd support at their failures. Since primes above two are excluded, the odd supports are exactly the ramification sets outside \(V\).

In particular \(r_K\le R(T)\) for a permitted point, since the reduced orders divide the original ones. Apply the eigenspace argument and Lemma~\ref{basecost} in the proof of Theorem~\ref{markmoment} only to fields arising from retained points. These fields number at most \(C^{1+|T|}\), and the bound becomes \(C^{1+|T|}(H \Lambda(Y)^B)^a\), with \(h_3(F)\) absorbed in the constant. On raising to power \(m\), the only factors depending on \(T\) are bounded by \(C^{m|T|}\). Hence the support sum is
\[
 \ll_{B,m} H^{am}\Lambda(Y)^{Bam}
    \sum_{R(T)\le Y} C^{m|T|}
 \ll_{B,m} H^{am}Y\Lambda(Y)^{Bam+d_F\lceil C^m\rceil}.
\]
This proves the second assertion.

For the last claim a witness \(K\) requires every ramified prime outside \(V\) in the sampled support, an event of probability \(O_F(1/r_K)\). Its violation indicator is at most \(h_3(K)/(H \Lambda(r_K)^B)\). Summing over all quadratic fields with \(2^i\le r_K<2^{i+1}\) costs \(O(1/(H(1+i)^B))\) by the quadratic average used in Theorem~\ref{markmoment}. Summing the tail, or the whole series including \(i=0\), proves the assertions. This estimate of an exceptional probability supplies no bound on the contribution of the discarded points to an untruncated first moment.
\end{proof}

\subsection{Separating the cubic twists from the rank}\label{genustwoproof10}
The choice of a pair of double marks determines which quadratic
class group controls the number of cubic twists. The two remaining
pairs control the ranks of their Jacobians. This distinction lets us
average the first factor linearly, even though the bound for points
depends exponentially on the rank. Keep the data of
Theorem~\ref{twoedges10}. Constants \(C\ge1\) may increase between
lines and depend on the fixed data.

\begin{lemma}[A genus-two cover for each choice of pair]\label{twists10}
Fix \(T\) and the disjoint sets of actual failures at the four marks outside \(V\), all contained in \(T\). For \((2,2,2,3)\) choose one edge \(e\) and denote the others by \(f,g\). All points of this pattern are covered by images of at most \(C^{1+|T|}G_e\) smooth projective geometrically integral curves of genus two over \(F\). The Jacobian of each has rank at most
\[
 C(1+|T|+\log G_f+\log G_g).
\]
For \((2,2,3,3)\) the number of curves is at most \(C^{1+|T|}\).
\end{lemma}
\begin{proof}
Normalize the chosen doubles to \(0,\infty\), the remaining double to \(1\) and the triple to \(\lambda\), in coordinate \(t\). The change is integral and invertible up to scalar off \(V\). Fix representatives \(A,B'\) of the square classes of \(t,t-1\), giving
\[
 t=A x^2,\qquad B'y^2=A x^2-1,\qquad x,y\in F .
\]
Write \(U_0,U_1,U_\infty\) for the failure sets at the corresponding
double marks. For \(u\in F^\times\), let \(\mathcal O_2(u)\) be the
places outside \(V\) where \(v(u)\) is odd. At a pole of \(t\),
\(v(t-1)=v(t)\). At other places the reductions \(0,1\) are distinct.
Consequently
\[
 \mathcal O_2(t)=U_0\cup U_\infty,\qquad
 \mathcal O_2(t-1)=U_1\cup U_\infty,\qquad
 \mathcal O_2(t(t-1))=U_0\cup U_1.
\]
The first union corresponds to \(e\). Both square classes have
even valuations off \(V\cup T\), so the square-class count gives
at most \(C^{1+|T|}\) choices for the pair. Put \(a^2=\lambda/A,\ K=F(a)\) and \(g_a(x)=(x-a)/(x+a)\). At a place \(w\) of \(K\) away from \(V\cup T\), put \(u=x/a\).
The ratio \(g_a(x)\) is a unit unless \(u\) reduces to \(1\) or
\(-1\). In either case precisely one factor of
\(u^2-1=(u-1)(u+1)\) has positive valuation. If \(v\) lies below \(w\),
\[
 |w(g_a(x))|=w(t/\lambda-1)=e(w/v)e_{\lambda}(v)
           \equiv0\pmod 3 ,
\]
where \(e(w/v)\) is the ramification index and \(e_\lambda(v)\)
the intersection order at the triple mark. Here \(\lambda\) is a
unit and \(t\) reduces to \(\lambda\). Hence there are at most \(C^{1+|T|}|\operatorname{Cl}(K)[3]|\) classes \([g_a(x)]\) modulo cubes by specifying the other valuation residues and using the unit theorem. Indeed, for the set \(E\) of places of \(K\) above \(V\cup T\),
the map \(\nu_E\) recording valuations modulo three on \(E\) has
image of size at most \(3^{|E|}\) on the classes under consideration.
Its kernel, taken on all classes with valuations divisible by three
off \(E\), fits into
\[
 1\longrightarrow \mathcal O_K^\times/(\mathcal O_K^\times)^3
 \longrightarrow \ker\nu_E \longrightarrow \operatorname{Cl}(K)[3]
 \longrightarrow 1 .
\]
The last map sends a class represented by \(h\) with
\((h)=\mathfrak h^3\) to \([\mathfrak h]\). It is surjective by
the definition of the class group. Also
\(|E|\le 2(|V|+|T|)\) and \([K:\Q]\le2[F:\Q]\). If quadratic over \(F\), its ramification outside \(V\) is exactly the union for \(e\), since \(\lambda\) is a unit there and \(t\) has odd order precisely at that union. For \(K=F\) the class group costs a constant.

For each occurring class choose an actual value \(\beta\) as representative and impose
\[
 z^3=g_a(x)/\beta .
\]
When \(K\ne F\), interpret this on the norm-one torus. Namely write \(z=z_0+a z_1\), impose \(z_0^2-a^2z_1^2=1\), and equate the two coefficients in the cubic identity. A cube root in \(K\) has norm in \(\mu_3(F)\), since both factors have norm one. Multiplying by a suitable element of \(\mu_3(F)\) makes the norm one because squaring permutes this group. Thus each parameter lifts over \(F\). Geometrically the conjugate coordinate is \(z^{-1}\), and its equation is redundant. For \(K=F\) use the ordinary cubic equation.

On the smooth conic the cubic function has four simple zeros or poles over \(x=\pm a\), since \(\lambda\ne0,1\). The smooth projective model is geometrically connected by the valuation at a simple zero. Riemann--Hurwitz gives \(2g-2=-6+8=2\). This proves the curve count. For \((2,2,3,3)\) normalize the doubles to \(0,\infty\), the triples to \(1,\lambda\), and take
\[
 t=A x^2,\qquad z^3=(A x^2-1)/(\beta(A x^2-\lambda)).
\]
Here \(A\) and \(\beta\) are representatives modulo squares and cubes in \(F\). The orders of the ratio at the two triple marks are divisible by three off \(V\cup T\) and poles of \(t\) cancel. The class count over \(F\) gives \(C^{1+|T|}\) choices. Again the cubic cover of the line has four simple branch points and genus two.

Return to the first construction. Put \(b^2=(\lambda-1)/B'\) and let \(\eta_a,\eta_b\) be the quadratic characters describing the actions on \(a,b\), possibly trivial. Write \(D_{\sigma,\tau}\) for the unique ramification point above \((\sigma a,\tau b)\), with \(\sigma,\tau\in\{\pm1\}\). In the Jacobian \(J\), degree-zero divisors on these points are killed by three since three times any difference comes from the geometric conic. Their classes generate a subspace
\[
 W_{\mathrm{br}}\subset J[3],\qquad W_{\mathrm{br}}\simeq\eta_b\oplus\eta_a\eta_b .
\]
Indeed every coefficient vector of sum zero modulo three lifts to an integral degree-zero divisor. The space of coefficient vectors of sum zero has dimension three.
It has basis the functions \(\sigma,\tau,\sigma\tau\) of the sign pair,
since their pairwise dot products vanish and each has square norm
\(4\equiv1\pmod 3\). The divisor of \(z\) gives the relation \(\sigma\). There is no further relation. A function with divisor supported there is an eigenfunction for the geometric cubic deck group since dividing by a translate gives a constant. It is \(z^i\) times a function on the conic for \(0\le i\le2\), with the latter contributing orders divisible by three at the
ramification points. Thus the kernel on coefficient vectors is precisely
the line spanned by \(\sigma\). Galois permutes the two signs through
\(\eta_a,\eta_b\), so the surviving basis vectors \(\tau,\sigma\tau\)
give the indicated characters even if those characters coincide.

For the generator \(\gamma\) of the cubic deck group, \(1+\gamma+\gamma^2=0\) on \(J\) by norm to the conic. Thus \((\gamma-1)^2=-3\gamma\) and \((\deg(\gamma-1))^2=\deg[3]=3^4\). Thus the kernel of
\(\gamma-1\) consists of nine points, all killed by three.
It contains \(W_{\mathrm{br}}\) because each ramification point is fixed.
The square identity then gives
\[
 \operatorname{im}\bigl((\gamma-1)|_{J[3]}\bigr)
    =\ker\bigl((\gamma-1)|_{J[3]}\bigr)=W_{\mathrm{br}} .
\]
Here the image has dimension \(4-2=2\). The adjoint for the canonical
polarization is \(\gamma^{-1}-1\). Hence, for \(P,Q\in J[3]\),
the Weil pairing satisfies
\[
 e_3((\gamma-1)P,(\gamma-1)Q)
 =e_3(P,(\gamma^{-1}-1)(\gamma-1)Q)=1 .
\]
Thus \(W_{\mathrm{br}}=W_{\mathrm{br}}^\perp\), and the perfect pairing gives the
Galois-equivariant sequence
\[
 0\longrightarrow W_{\mathrm{br}}\longrightarrow J[3]
   \longrightarrow \operatorname{Hom}(W_{\mathrm{br}},\mu_3)\longrightarrow0 .
\]

Away from \(V\cup T\) one can make \(A,B'\) units by rescaling locally since both valuations are even. After unramified extension the four sections are disjoint since \(\lambda,\lambda-1\) are units. The valuation of \(\beta\) is divisible by three so one can rescale \(z\) too. Normalization is smooth by the local parameter argument of Section~\ref{marks}, including at poles by inversion. Thus the torsion and Kummer classes are unramified there, as in Lemma~\ref{markpfields}. Let \(\mathcal G\) be the Galois group of the maximal extension
of \(F\) unramified outside \(V\cup T\) and the infinite places.
Write \(\chi_3\) for the mod-three cyclotomic character and
\(h^1(\rho)=\dim_{\F_3} H^1(\mathcal G,\F_3(\rho))\), where
\(\F_3(\rho)\) denotes the line with action \(\rho\). By Kummer
theory \(J(F)/3J(F)\hookrightarrow H^1(\mathcal G,J[3])\).
Taking cohomology of the displayed sequence bounds the rank by
\[
 \rk J(F)\le
 \sum_{\eta\in(\eta_b,\eta_a\eta_b)}
       \bigl(h^1(\eta)+h^1(\chi_3\eta^{-1})\bigr),
\]
with both entries of the list counted with multiplicity.

For each \(\eta=\eta_b,\eta_a\eta_b\), restrict to the field \(L\) cut out jointly by \(\eta\) and \(\mu_3\). This is injective on cohomology by corestriction since \([L:F]\) divides four. The character and its cyclotomic dual both become trivial. By Kummer theory each dimension is at most \(O_F(1+|T|)+\log_3|\operatorname{Cl}(L)[3]|\). Outside \(V\), the odd supports of \(b^2\) and \(a^2 b^2\) are those of \(t-1\) and \(t(t-1)\), namely the other two edges. Multiplying by \(-3\) leaves them unchanged. The eigenspace and norm argument of Section~\ref{momentproof} bounds \(|\operatorname{Cl}(L)[3]|\) by a constant times \((G_fG_g)^2\), since the remaining quadratic field from \(\mu_3\) is fixed. This proves the rank estimate without assuming that \(J[3]\) is semisimple.
\end{proof}

The remaining problem is to sum the cost of the chosen edge over
the allowed sets of primes. We first prove an estimate that tolerates
a prescribed divisor of the discriminant. This extra uniformity will
also be needed in Section~\ref{variableproof16} when the marks vary.
In the following counting arguments \(N\mathfrak a\) is the absolute
norm of an ideal and each finite place is identified with its prime
ideal.

\begin{lemma}[Ramification in a cubic discriminant shell]\label{shell18}
Write \(\mathfrak d_{L/F}\) for the relative discriminant ideal,
\(D_L=N\mathfrak d_{L/F}\), and \(\omega(\mathfrak m)\) for the number
of distinct prime ideal factors of \(\mathfrak m\). The base field \(F\) is fixed. For \(X\ge2\) and a squarefree integral
ideal \(\mathfrak m\) of norm \(m\le (2X)^{3/8}\), one has
\[
 \sum_{\substack{[L:F]=3\\ X\le D_L<2X\\
                    \mathfrak m\mid\mathfrak d_{L/F}}}1+
 \sum_{\substack{[K:F]=2\\ X\le D_K<2X\\
                    \mathfrak m\mid\mathfrak d_{K/F}}}
                      |\operatorname{Cl}(K)[3]|
 \ll_F 3^{\omega(\mathfrak m)}X/m .
\]
Both sums count fields up to \(F\)-isomorphism.
\end{lemma}
\begin{proof}
Compare the unweighted estimate in \cite[Theorem 6.9]{loww} and
the asymptotic with local conditions over \(\Q\) in
\cite[Theorem 1.3]{btt10}. Finite Fourier analysis of singular
binary cubics and its sieve applications have been developed
by Taniguchi and Thorne \cite{orbital18,sieve18}. We give a
pointwise upper bound for the modulus over \(F\). The features
we need are a multiplicity from changing the integral basis
vectors and separate control of the last two dual coefficients
in boxes of unequal side lengths. We may omit primes over two
and three from the modulus at a bounded cost depending only on
\(F\). Henceforth \(m\) denotes the norm after this omission.
Put \(d=[F:\Q]\).

Give \(L\) the maximum norm over all archimedean embeddings. Its trace-zero integral lattice has rank \(2d\) and covolume comparable to \(X^{1/2}\). Indeed adjoining the lattice \(\mathcal O_F\) gives a subgroup of \(\mathcal O_L\) of index at most \(3^d\), by taking the trace modulo \(3\mathcal O_F\). The two summands are orthogonal for the Euclidean structure summing over all embeddings, and the usual discriminant formula gives covolume comparable to \(D_L^{1/2}\) for the full lattice. Take a shortest nonzero trace-zero vector \(\gamma\), then a shortest trace-zero vector \(\eta\) independent of \(\gamma\) over \(F\). Write \(u,v\) for their sizes. We have \(1\le u\le v\). Among the successive minima the first \(d\) are at least \(u\) and the last \(d\) at least \(v\), since all shorter vectors lie in \(F\gamma\). Minkowski's second theorem therefore gives
\((uv)^d\ll_F X^{1/2}\).

At any embedding of \(F\) label the three extensions by subscripts \(1,2,3\), and form the determinant \(\Delta\) with rows \((1,\gamma_i,\eta_i)\). Its absolute value is \(O(uv)\). The product of these absolute values over all embeddings of \(F\), counting both in each complex pair, is \(D_L^{1/2}\) times the additive index of
\(\mathcal O_F+\mathcal O_F\gamma+\mathcal O_F\eta\)
in \(\mathcal O_L\), by the discriminant-index identity. It follows that the index is bounded solely in terms of \(F\), that \((uv)^d\asymp_F X^{1/2}\), and that \(|\Delta|\gg_F uv\) at every embedding.

Use indeterminates \(s,t'\) and put \(\xi=s\gamma+t'\eta\). Form the binary cubic
\[
 J(s,t')=M\,\frac{\det(1,\xi,\xi^2)}{\det(1,\gamma,\eta)}
       =a_0s^3+a_1s^2t'+a_2s(t')^2+a_3(t')^3
\]
using the three embeddings as rows. Choose the same positive rational integer \(M\) for all fields, divisible by every possible bounded index. Expanding \(\gamma^2,\gamma\eta,\eta^2\) in the basis \(1,\gamma,\eta\) shows that \(M\) clears all denominators, so \(a_i\in\mathcal O_F\). The three linear factors in the numerator are the differences of the conjugates of \(\xi\). The determinant of each pair of these linear factors is
\(\pm\Delta\). A product of three linear forms has discriminant
equal to the product of the squares of their pairwise determinants.
Since the discriminant is homogeneous of degree four,
\[
 \operatorname{disc}(J)=(M/\Delta)^4\Delta^6=M^4\Delta^2.
\]
The ideal generated by \(\Delta^2\) is the relative discriminant
times the square of the index ideal. This gives the required
divisibility even when the maximal order is not free over
\(\mathcal O_F\). The form determines \(L\) up to \(F\)-isomorphism. Its three distinct projective roots correspond equivariantly to pairs of embeddings, hence by complementation to individual embeddings. In particular \(a_0\ne0\).

By expanding the differences and dividing by the determinant, the four
coefficient sizes at the infinite places are bounded up to constants by
\(u^2/v,u,v,v^2/u\), respectively.

Put \(W_0=X^{1/4}\) and \(\tau=(v/u)^{d/2}\ge1\). Divide the
range of \(\tau\) into dyadic intervals \([t,2t)\) starting at
\(t=1\). The four coefficients belong to boxes with embedding
bounds \(O_F(\mathsf B_i^{1/d})\), where
\[
          (\mathsf B_0,\mathsf B_1,\mathsf B_2,\mathsf B_3)
          =W_0(t^{-3},t^{-1},t,t^3),\qquad
          \prod_i \mathsf B_i=X .
\]
Here \(\mathsf B_0\gg_F1\) by \(a_0\ne0\). Moreover we can count each
field with multiplicity \(\gg_F t^2\) in these boxes, enlarging
the implicit constants once. Replace \(\eta\) by
\(\eta+\lambda\gamma\) for all \(\lambda\in\mathcal O_F\) of
maximum norm at most \(v/u\). There are \(\gg_F(v/u)^d\)
choices, by taking a small box of integral coefficients in a
fixed integral basis and including zero. These substitutions
preserve the discriminant, give the forms \(J(s+\lambda t',t')\)
in variables \(s,t'\), and change the second coefficient to
\(a_1+3\lambda a_0\). The forms are distinct, still determine
the same field and still satisfy the enlarged bounds. We use
the original choice of the interval for each field.

For any integral ideal \(\mathfrak n\) the number of representatives
of a fixed residue class in the maximum norm ball of radius \(R\)
is \(O_F(1+R^d/N\mathfrak n)\). Indeed any nonzero difference
has absolute field norm at least \(N\mathfrak n\). Packing
disjoint balls of half the resulting minimum separation proves
the bound.

\emph{Boxes with a long final coordinate.}
Suppose first that \(\mathsf B_3\ge m\). Set
\(\mathfrak m_0=\gcd(\mathfrak m,(a_0))\) and
\(\mathfrak m_1=\mathfrak m/\mathfrak m_0\).
There are \(O_F(\mathsf B_0/N\mathfrak m_0)\) choices of nonzero
\(a_0\), because any such choice implies \(N\mathfrak m_0\ll_F \mathsf B_0\).
The next two coefficients have \(O_F(\mathsf B_1\mathsf B_2)\) choices.
The discriminant is
\[
 -27a_0^2a_3^2+(18a_0a_1a_2-4a_1^3)a_3
            +a_1^2a_2^2-4a_0a_2^3 .
\]
The quadratic coefficient is invertible at primes of
\(\mathfrak m_1\), so there are at most
\(2^{\omega(\mathfrak m_1)}\) admissible classes for \(a_3\)
modulo \(\mathfrak m_1\). Each costs \(O_F(\mathsf B_3/N\mathfrak m_1)\).
Summing over \(\mathfrak m_0\) and dividing by the multiplicity
bounds the number of fields in this interval by
\(O_F(3^{\omega(\mathfrak m)}X/(mt^2))\).

\emph{Boxes requiring Fourier expansion.}
Now assume \(\mathsf B_3<m\), so \(t\ll W_0^{1/6}\) and
\(\mathsf B_0\gg W_0^{1/2}\). We count all integral tuples in the
enlarged coefficient box satisfying the discriminant divisibility.
At a prime ideal \(\mathfrak p\mid\mathfrak m\) of norm \(q\),
majorize the singularity indicator by the sum of the indicators
of the \(q+1\) two-dimensional planes of forms divisible by
\((rs+zt')^2\), indexed by \([r:z]\in\mathbb P^1(\mathcal O_F/\mathfrak p)\).
Indeed a nonzero singular cubic has a unique repeated root,
necessarily rational over the residue field. This majorant
counts the zero form \(q+1\) times.

Use the additive Fourier expansion on the four coefficient
coordinates, normalized by \(q^{-4}\) in the forward transform.
With any fixed nontrivial additive character on the residue
field and the usual coordinate pairing, the coefficient at
zero is \((q+1)/q^2\). At a nonzero frequency
\(y=(y_0,y_1,y_2,y_3)\) it is zero or \(q^{-2}\).
Indeed the annihilator for one plane is given by
\[
 r^2y_0+2rzy_1+z^2y_2=0,\qquad
 r^2y_1+2rzy_2+z^2y_3=0 .
\]
Distinct planes have trivial intersection by degree, so their
annihilators also intersect only at zero. If \((y_2,y_3)\ne(0,0)\)
then \(r\ne0\), the second equation allows at most two values
of \(z/r\), and the first determines \(y_0\) for each. We will
use this precise exceptional pair.

Here are details of the archimedean truncation. Use the trace
pairing on \(F_\infty=F\otimes_\Q\R\) and let
\(\mathfrak d_F^{-1}\) be the trace dual of \(\mathcal O_F\).
For a fixed sufficiently large box at scale one choose a
nonnegative Schwartz majorant \(\Phi\) with compactly supported
Fourier transform. For instance take the squared modulus of
the inverse transform of a smooth compactly supported function
with nonzero integral, dilate its argument toward zero and
multiply by a constant. Use the product of
\(\Phi(x_i/\mathsf B_i^{1/d})\) for \(0\le i\le3\). Its Fourier transform
is bounded by \(O_F(X)\) and supported where each dual coordinate
has maximum norm \(O_F(\mathsf B_i^{-1/d})\).

By the Chinese remainder theorem the coefficients for the
product of the finite majorants are products of the local
coefficients. Write \(\mathfrak e\mid\mathfrak m\) for the product
of primes at which a frequency is nonzero, \(e=N\mathfrak e\).
Its coefficient is at most
\[
 \frac1{me}\prod_{\mathfrak p\mid\mathfrak m/\mathfrak e}
                  (1+1/N\mathfrak p).
\]
By Poisson summation of each additive character against the
product majorant on \(\mathcal O_F^4\), the corresponding term
before multiplication by this coefficient is bounded by
\(O_F(X)\) times the number of representatives in the indicated
dual box. More precisely the characters of conductor dividing
\(\mathfrak e\) are represented by
\((\mathfrak e^{-1}\mathfrak d_F^{-1}/\mathfrak d_F^{-1})^4\)
via \(\exp(2\pi\mathrm i\operatorname{Tr}_{F/\Q}(\sum_i x_i y_i))\).
The dual translates summed by Poisson give all lifts of each
class, up to a common sign which preserves the conditions.
The covolume factor is fixed. Locally, after choosing a
generator of \(\mathfrak e^{-1}\mathfrak d_F^{-1}\), reduction
gives exactly the four residue coordinates used above, with
the same additive character on each coordinate.

The zero character contributes \(O_F(X/m)\) times
\(\prod_{\mathfrak p\mid\mathfrak m}(1+1/N\mathfrak p)\), since
the fixed dual lattice has boundedly many points in the box.
For \(\mathfrak e\ne(1)\) at least one lifted coordinate is
nonzero, hence \(e\gg_F \mathsf B_0\) by its norm. Let
\(\mathfrak a\mid\mathfrak e\) be the product of the primes at
which both last residue coordinates vanish, \(a=N\mathfrak a\).
The two last lifts lie in
\(\mathfrak a\mathfrak e^{-1}\mathfrak d_F^{-1}\).
The next lift \(y_1\) lies in \(\mathfrak e^{-1}\mathfrak d_F^{-1}\).
For fixed \(y_1,y_2,y_3\), the first lift is restricted at the
primes of \(\mathfrak e/\mathfrak a\), giving at most
\(2^{\omega(\mathfrak e/\mathfrak a)}\) cosets of
\(\mathfrak a^{-1}\mathfrak d_F^{-1}\).
For any fractional ideal \(I\) the same packing argument applies
with minimum separation at least \((NI)^{1/d}\), since
\((z)\subseteq I\) for \(0\ne z\in I\). Thus the number of lifts
for this pair of ideals is at most a fixed multiple of
\[
  2^{\omega(\mathfrak e/\mathfrak a)}
  (1+e/\mathsf B_1)(1+e/(a \mathsf B_2))(1+e/(a \mathsf B_3))(1+a/\mathsf B_0).
\]

\emph{Summing the nonzero frequencies.}
The finite Fourier coefficient and the multiplicity supply
the denominator \(et^2\) once the common factor \(X/m\) has
been removed. Define
\[
 P(a)=\frac{(1+e/\mathsf B_1)(1+e/(a\mathsf B_2))(1+e/(a\mathsf B_3))(1+a/\mathsf B_0)}
                {et^2}.
\]
As a Laurent polynomial in \(a\) it has nonnegative coefficients
and powers between \(-2\) and \(1\). The terms of nonnegative
degree are bounded by \(P(e)\), and the others by \(P(1)/a\).
Since \(\mathsf B_0\gg W_0^{1/2}\), \(e\gg_F \mathsf B_0\), \(e\le m\ll W_0^{3/2}\),
\[
\begin{aligned}
 P(e)&\ll_F e^{-1}+\mathsf B_0^{-1}+e/(\mathsf B_0\mathsf B_1t^2)
         \ll_F W_0^{-1/6},\\
 P(1)&\ll_F e^{-1}+\mathsf B_1^{-1}+e/(\mathsf B_1\mathsf B_2)
                 +e^2/(\mathsf B_1\mathsf B_2\mathsf B_3t^2)\\
     &\ll_F W_0^{-1/2}+(e/m)^2 t^{-5}.
\end{aligned}
\]
In the first line \(\mathsf B_0\mathsf B_1t^2=W_0^2/t^2\). In the second
\(\mathsf B_1\mathsf B_2=W_0^2\) and \(\mathsf B_1\mathsf B_2\mathsf B_3t^2=W_0^3t^5\).

The \(O_F(W_0^{-1/6})\) terms, multiplied by the local factors
and summed over both divisors, cost \(O_F(W_0^{-1/6}5^{\omega(\mathfrak m)})\)
per interval in units of \(X/m\). Their sum over the
\(O_F(1+\log X)\) intervals is bounded, since \(5^{\omega(\mathfrak m)}
\ll_{F,\epsilon}m^\epsilon\) for any \(\epsilon>0\), by separating
the primes of small norm. The remaining terms cost at most
\[
 t^{-5}\prod_{\mathfrak p\mid\mathfrak m}
      \left(2+\frac1q+\frac{1+1/q}{q^2}\right)
 \le t^{-5} 3^{\omega(\mathfrak m)},\qquad q=N\mathfrak p .
\]
The three local terms correspond respectively to a prime in
\(\mathfrak e/\mathfrak a\), in \(\mathfrak a\), or outside
\(\mathfrak e\). The zero character also gains \(t^{-2}\) on
division by the multiplicity. Summing the geometric bounds
over dyadic \(t\) proves the cubic assertion.

\emph{Passage to quadratic fields.}
For a quadratic field \(K/F\), the invariant part of its group of cubic class characters has cardinality at most \(|\operatorname{Cl}(F)[3]|\), by restriction to extended ideals and the norm identity \(1+\sigma\) for the nonidentity automorphism \(\sigma\). Each line in the anti-invariant part gives by class field theory a cyclic unramified cubic extension of \(K\) with Galois group \(S_3\) over \(F\). Its cubic subfield \(L\) has \(\mathfrak d_{L/F}=\mathfrak d_{K/F}\). Indeed at a ramified finite prime inertia has order two and its normalizer in \(S_3\) is itself. The decomposition group therefore equals inertia, and the local cubic algebra is the ground field times the local quadratic extension. Elsewhere both are unramified. Distinct lines, including across different quadratic fields, give distinct cubic fields up to isomorphism, by taking normal closures. More explicitly, if \(r_+\) and \(r_-\) are the two eigenspace
dimensions in the cubic character group, the number of
anti-invariant lines is \(n_K=(3^{r_-}-1)/2\). Thus
\[
 |\operatorname{Cl}(K)[3]|=3^{r_++r_-}
       \le |\operatorname{Cl}(F)[3]|(1+2n_K).
\]
Consequently the sum of \(|\operatorname{Cl}(K)[3]|\) for \(X\le D_K<2X\) and \(\mathfrak m\mid\mathfrak d_{K/F}\) satisfies the same upper bound. For the constant term in the count of lines, each relative discriminant gives only \(O_F(1)\) quadratic fields by specifying the valuation parities of its square class off two and allowing all choices above two. Counting ideals divisible by \(\mathfrak m\) then costs \(O_F(X/m)\).

\end{proof}

\subsection{A second count using the dual discriminant}
For the largest conductors the estimate for \(P(1)\) counts too
many lifts because it treats the frequency coordinates independently.
The annihilator equations impose a second discriminant divisibility,
this time on the cubic formed from the dual coordinates. We count
these cubics by first bounding the number of possible orders and
then the number of representatives of each order in a skew box.
Quadratic resolvents enter the first step. We therefore begin with
a bound on their cubic torsion outside a small exceptional family.

Throughout this subsection
\(F\) is fixed, \(d=[F:\Q]\), and \(N\) on ideals denotes the absolute
norm. All constants may depend on the fixed archimedean box constants.

\begin{lemma}[Split primes and cubic torsion]\label{split19}
For each \(b>0\), outside \(O_{F,b}(B^b)\) quadratic extensions \(K/F\)
with \(B\le D_K<2B\), \(B\ge2\), we have
\[
                 h_3(K):=|\operatorname{Cl}(K)[3]|
                    \ll_{F,b} B^{1/3+b}.
\]
\end{lemma}
\begin{proof}
It suffices to take \(0<b<1/6\). Put \(Y=B^{1/6-b/3}\).
By \cite[Lemma 4.3]{loww} with upper parameter \(2B\) and
exceptional exponent \(b\), apart from the stated exceptions there
are \(\gg_{F,b}Y/\log B\) split primes of \(F\) of norm at most \(Y\).
Indeed for large \(B\) one has \(4\le Y\le2B\). Writing
\(\pi_F(x)\) for the number of prime ideals of norm at most \(x\)
and \(\pi_{\rm split}(Y)\) for the count of the split ones up to \(Y\),
the cited lemma gives, for some \(\sigma<1\),
\[
 \pi_{\rm split}(Y)\ge \tfrac18\pi_F(Y/2)
           -O_{F,b}(Y^\sigma\log^2(2B)).
\]
The error is \(o(Y/\log Y)\) since \(Y\) is a fixed positive power
of \(B\). The prime ideal theorem gives the lower bound. The finitely
many smaller \(B\)-ranges can be absorbed into the exceptional count.

Here are details of the small-prime argument of
Ellenberg and Venkatesh \cite{ev19} in this relative setting.
Take one prime \(\mathfrak P_i\) over each such prime, and group their
classes in the quotient \(\operatorname{Cl}(K)/\operatorname{Cl}(K)[3]\).
Within a group choose \(\mathfrak P_0\) and
\((a_i)=(\mathfrak P_i/\mathfrak P_0)^3\). From the vector of ordinary
logarithmic archimedean absolute values of \(a_i\) subtract the
constant vector with entry \(\log|N_{K/\Q}a_i|/(2d)\). Take its class
in the hyperplane of weighted sum zero modulo the unit logarithms,
using weights one at real places and two at complex places.

If two such points are at distance less than one, multiplication by
a unit gives \(w\) with ideal \((\mathfrak P_i/\mathfrak P_j)^3\)
and each archimedean absolute value
\(\ll (N\mathfrak P_i/N\mathfrak P_j)^{3/(2d)}\).
For \(i\ne j\), this element lies outside \(F\), by comparing the two
valuations over the prime below \(\mathfrak P_i\). Write \(\iota\) for
conjugation over \(F\). At every ramified prime \(w\) is integral,
so \(w-\iota w\) belongs locally to the different. Indeed in a local
integral basis \(1,\theta\) the different is generated by
\(\theta-\iota\theta\), as follows by taking the trace dual.
Elsewhere the denominator divides
\((\mathfrak P_j\iota\mathfrak P_j)^3\). Taking norms yields
\[
 D_K\le (N\mathfrak P_j)^6|N_{K/\Q}(w-\iota w)|
       \ll_F \max(N\mathfrak P_j,N\mathfrak P_i)^6\ll Y^6 .
\]
This is impossible for large \(B\).

The number in each group is therefore \(O_F(\operatorname{Reg} K)\).
Indeed nonzero unit logarithms have length bounded below uniformly
by Northcott finiteness in bounded degree. Disjoint balls of a fixed
small radius fit in the torus, of volume comparable to the regulator.
In rank zero each group has size at most one. Finally
\(h(K)\operatorname{Reg} K\ll_{F,b}B^{1/2+b/3}\) by the usual
bounded-degree class number and regulator bound (equivalently the
upper bound of Brauer--Siegel), with \(h(K)=|\operatorname{Cl}(K)|\).
There are \(h(K)/h_3(K)\) groups. Hence
\[
 \frac{Y}{\log B}\ll_{F,b}
 \frac{h(K)\operatorname{Reg}K}{h_3(K)},\qquad
 h_3(K)\ll_{F,b} B^{1/3+2b/3}\log B\ll_b B^{1/3+b}.
\]
This proves the asserted estimate.
\end{proof}

To use this estimate on a family of orders, we separate the part
of the discriminant coming from the quadratic resolvent from the
square contributed by total ramification and by the index of the order.

\begin{lemma}[Orders with a discriminant divisor]\label{orders19}
Let \(\mathfrak e\) be squarefree and prime to \(6\), \(e=N\mathfrak e\).
The number of isomorphism classes of cubic orders over \(\mathcal O_F\)
in \'etale algebras with discriminant ideal divisible by \(\mathfrak e\)
and discriminant norm in \([H,2H)\), \(H\ge1\), is
\[
 \ll_{F,\epsilon} H^\epsilon
                  (H^{4/3}/e+H/\sqrt e)
 \qquad(\epsilon>0).
\]
\end{lemma}
\begin{proof}
We may assume \(e\le2H\). Exponents called \(\epsilon\) in intermediate
estimates may be made arbitrarily small. Use the quadratic resolvent
\(K\), the quadratic algebra associated to the sign of the permutation
of the three embeddings. Allow \(K=F\times F\), of discriminant one
and with \(h_3(K)=h_3(F)^2\).
Write \(\mathfrak d_0\) for the part of its relative discriminant
prime to \(6\), \(d_0=N\mathfrak d_0\). Then \(D_K\asymp_F d_0\).
The prime-to-\(6\) part of the order discriminant is
\(\mathfrak d_0\mathfrak f^2\). In fact tame inertia on three letters
has orbits of types \(1+1+1,2+1,3\), giving maximal discriminant
exponents \(0,1,2\) and sign exponents \(0,1,0\), respectively.
Passing to a suborder multiplies the discriminant by the square of
its index ideal. Thus \(d_0(N\mathfrak f)^2\le2H\) and
\(\mathfrak e\mid\mathfrak d_0\mathfrak f\).

For fixed \(K,\mathfrak f\) the number of possible ambient algebras is
\(\ll_F C_F^{\omega(\mathfrak f)}h_3(K)\) for a fixed \(C_F\).
A reducible algebra is determined by the resolvent. In the
non-Galois field case its normal closure is cyclic cubic over \(K\),
unramified outside \(6\mathfrak f\) by the inertia list. In the cyclic
case one counts cyclic cubic extensions of \(F\) with the same
restriction. To see the bound, use the ray class exact sequence.
The characters trivial on all local units contribute the class
group factor. At each permitted prime the restrictions to local
units factor through units modulo cubes, of uniformly bounded size.
Away from three this follows by Hensel lifting on principal units,
and above three there are only finitely many local fields of the
given bounded degrees. Infinite places contribute no odd-order
ramification. The normal closure determines the cubic field up to
isomorphism.

For each ambient algebra bound suborders by sublattices of
the maximal order modulo \(\mathcal O_F\), locally free of rank two.
At a prime of norm \(q\), fix a uniformizer \(\pi\). For a lattice
of index exponent \(j\), the intersection with the first axis is
\(\pi^i\mathcal O_{F,v}\) and the projection on the second is
\(\pi^{j-i}\mathcal O_{F,v}\) for some \(0\le i\le j\).
A basis has columns \((\pi^i,0)\) and \((b,\pi^{j-i})\), with
\(b\) determined modulo \(\pi^i\). This gives
\(\sum_{i=0}^j q^i\) sublattices, whether or not they are closed
under multiplication after adjoining scalars. The prime-to-\(6\) index
divides \(\mathfrak f\). Denote the remaining index part supported
over \(6\) by \(\mathfrak u\) and put
\(\mathfrak g=\mathfrak u\mathfrak f\). The combined cost for a
fixed \(K,\mathfrak g\) is \(\ll_{F,\epsilon}H^\epsilon
h_3(K)N\mathfrak g\) by the divisor bound. We sum over
\(d_0(N\mathfrak g)^2\le2H\), \(\mathfrak e\mid\mathfrak d_0\mathfrak g\).

Except for \(O_{F,\epsilon}(H^\epsilon)\) resolvents we have
\(h_3(K)\ll_{F,\epsilon}d_0^{1/3+\epsilon}\) by dyadic summation of
Lemma~\ref{split19}. For fixed \(\mathfrak g\), the discriminant
part \(\mathfrak d_0\) is a multiple of
\(\mathfrak e/\gcd(\mathfrak e,\mathfrak g)\). There are \(O_F(1)\)
resolvents per such ideal by the square-class argument of
Lemma~\ref{shell18}, allowing the bounded local choices over \(6\).
Counting multiples and using \(d_0\le2H/(N\mathfrak g)^2\) gives
the nonexceptional bound, up to \(H^{O(\epsilon)}\),
\[
 \frac{H^{4/3}}e\sum_{\mathfrak g}
        \frac{N\gcd(\mathfrak e,\mathfrak g)}{(N\mathfrak g)^{5/3}}
 \le \frac{H^{4/3}}e\zeta_F(5/3)
                  \sum_{\mathfrak a\mid\mathfrak e}(N\mathfrak a)^{-2/3}.
\]
The last sum is \(O_{F,\epsilon}(H^\epsilon)\).
For each exceptional \(K\) use \(h_3(K)\ll_{F,\epsilon}d_0^{1/2+\epsilon}\).
Now \(\mathfrak g\) is a multiple of
\(\mathfrak e/\gcd(\mathfrak e,\mathfrak d_0)\). Summing \(N\mathfrak g\)
up to \((2H/d_0)^{1/2}\) costs at most a constant times
\((H/d_0)N\gcd(\mathfrak e,\mathfrak d_0)/e\), by the linear bound
for counting ideals. Since the gcd norm is at most \(\sqrt{e d_0}\),
the contribution per exception is \(O_{F,\epsilon}(H^{1+O(\epsilon)}/\sqrt e)\).
Rescaling \(\epsilon\) completes the proof.
\end{proof}

It remains to count forms representing each order. Dividing by
the discriminant in the next argument controls the contribution
of orbits with many representatives. Singular forms require a
separate count because their repeated root can move freely.

\begin{lemma}[Counting in a skew box]\label{skew19}
Take \(\mathfrak e,e\) as in Lemma~\ref{orders19}. For \(L\ge1\),
\(U=L^4\), \(1\le t\le U\), consider integral binary cubics with
coefficient of \(s^{3-i}z^i\) bounded in ordinary absolute value
at each infinite place by \(C(Lt^{3-2i})^{1/d}\), \(0\le i\le3\).
The number with nonzero discriminant divisible by \(\mathfrak e\) is
\[
 \ll_{F,C,\epsilon} t^2 U^\epsilon (U^{4/3}/e+U/\sqrt e).
\]
The number with zero discriminant is \(\ll_{F,C}(Lt^3)^2\).
\end{lemma}
\begin{proof}
For a nonsingular form \(f\) let \(\Delta_f\) be its discriminant
and \(D=|N_{F/\Q}\Delta_f|\). We have \(1\le D\ll U\) since
\(|\Delta_f|_v\ll L^{4/d}\) at every infinite place \(v\), with
ordinary absolute values. By the cubic correspondence over a
Dedekind domain \cite[Theorem 7.1]{od19}, forms up to change of
basis with determinant twist correspond here to cubic orders
with free quotient by scalars. In a basis \(1,\gamma,\eta\) the
map on a vector \(\xi=s\gamma+z\eta\) is given up to sign by
\(1\wedge\xi\wedge\xi^2\) in the induced determinant basis.
To check the discriminant without presupposing separability, write
\(f=a_0s^3+a_1s^2z+a_2sz^2+a_3z^3\). With the sign convention
giving \(-f\) for the wedge, the multiplication table is
\[
 \gamma\eta=-a_0a_3,\quad
 \gamma^2=-a_0a_2+a_1\gamma-a_0\eta,\quad
 \eta^2=-a_1a_3+a_3\gamma-a_2\eta .
\]
Substitution gives the indicated wedge and the trace matrix has
determinant
\[
 \det\begin{pmatrix}
 3&a_1&-a_2\\
 a_1&a_1^2-2a_0a_2&-3a_0a_3\\
 -a_2&-3a_0a_3&a_2^2-2a_1a_3
 \end{pmatrix}=\Delta_f .
\]
Thus the generic algebra is \'etale when \(\Delta_f\ne0\), and
the order discriminant ideal is \((\Delta_f)\).

Fix such an order. Its discriminant ideal has
\(O_F((1+\log(2U))^d)\) generators in the indicated bounds.
Indeed each absolute value is bounded below by an inverse power of
\(2U\) by the product formula, and the ratios are units in a fixed
logarithmic lattice with finite torsion. Fix a generator and one form
in the box realizing it. Every other form for this generator comes
from a matrix \(g\in\mathrm{GL}_2(\mathcal O_F)\) with determinant
\(\pm1\), since the discriminant changes by the square of the
determinant under the twisted action.

At each \(v\) change variables by \(A=\operatorname{diag}(t^{-1/d},t^{1/d})\).
Both sets of coefficients are now \(O(L^{1/d})\). In the convention
of column variables the new matrix is \(A^{-1}gA\). Its singular
values are \(h,h^{-1}\), \(h\ge1\). The two unitary factors in a
singular value decomposition act with bounded norm on cubics,
preserving the absolute discriminant. Just before applying the
diagonal substitution the coefficients of \(s^3,s^2z\) are therefore
\(O(L^{1/d}h^{-3}),O(L^{1/d}h^{-1})\), and both remaining coefficients
are \(O(L^{1/d})\). Every monomial of the discriminant either contains the leading
coefficient or contains the square of the second coefficient, as
seen in Lemma~\ref{shell18}. Therefore
\(|\Delta_f|_v\ll L^{4/d}h^{-2}\). Thus the diagonal entries of \(g\)
are bounded by \(S_v=C' L^{2/d}|\Delta_f|_v^{-1/2}\), and the
off-diagonal entries satisfy the same bounds with opposite factors
\(t^{2/d},t^{-2/d}\). Increase \(C'\) to ensure \(S_v\ge1\).
Write \(P=\prod_{v\mid\infty} S_v^{[F_v:\R]}\asymp (U/D)^{1/2}\).

There are \(O_F(P^2)\) choices for the two diagonal entries. In
fact a rectangular box of radii \(R_v\) contains
\(O_F(1+\prod R_v^{[F_v:\R]})\) integers of \(F\), by scaling the
box to unit size and using the norm of a nonzero difference to
bound the separation. The product of the other two entries is now
fixed for either determinant. If nonzero its absolute norm is
\(O_F(P^2)\), so there are \(O_{F,\epsilon}(U^\epsilon)\) possible
divisor ideals and a logarithmic power of choices of generators
for each, as above. All radii are polynomially bounded in \(2U\)
since \(t\le U\). If the product vanishes the diagonal entries are
units, with at most a logarithmic power of choices. One remaining
entry is zero and the other has \(O_F(1+Pt^2)\) choices.
The resulting bound per order is
\(O_{F,\epsilon}(t^2 U^\epsilon U/D)\).
Multiplying the dyadic estimate of Lemma~\ref{orders19} by this
bound with \(D\ge H\) gives, over all dyadic \(H\ll U\),
\[
 \ll_{F,C,\epsilon}t^2U^{1+2\epsilon}
 \sum_H\left(\frac{H^{1/3}}{e}+\frac{1}{\sqrt e}\right)
 \ll_{F,C,\epsilon}t^2 U^{1+2\epsilon}
       \left(\frac{U^{1/3}}e+\frac{\log(2U)}{\sqrt e}\right).
\]
Rescaling \(\epsilon\) proves the nonsingular assertion.

For a nonzero singular cubic write \(f=\ell^2 l\), with linear forms
over \(F\), using the unique repeated projective root. Normalize
the coefficient ideal of \(\ell\) to one of fixed integral class
representatives. Multiplication by a unit balances the maximum
coefficient norms at the infinite places to within bounded ratios,
by Dirichlet's unit theorem. If the weighted product of these maxima
is in \([J,2J)\), for dyadic \(J\ge1\), each is \(\asymp_F J^{1/d}\).
There are \(O_F(J^2)\) choices. By multiplicativity of content at
each finite place the coefficients of \(l\) lie in a fixed fractional
ideal for each representative. At infinity their sizes are
\(O_F((Lt^3/J^2)^{1/d})\), since the norm of a product of forms
is bounded below by a constant times the product of the norms
by compactness on unit spheres. Hence \(J^2\ll_F Lt^3\) and there
are \(O_F((Lt^3/J^2)^2)\) choices for \(l\). Summing in \(J\) and
adding the zero form proves the second assertion.
\end{proof}

We now use the two estimates on different parts of the Fourier sum.
Only the relatively balanced boxes with a large frequency conductor
require the second discriminant count.

\begin{lemma}[Extended ramification range]\label{dualshell19}
For any fixed \(0<\beta<2/5\) both estimates in Lemma~\ref{shell18}
hold for \(m\le (2X)^\beta\), with constants allowed to depend on
\(\beta\).
\end{lemma}
\begin{proof}
It suffices to handle \(3/8<\beta<2/5\).
Repeat the proof through the bound for \(\mathsf B_3\ge m\), again removing
the primes over \(6\). In the other case \(\mathsf B_3<m\), we now have
\(t\ll W_0^{(4\beta-1)/3}\) and \(\mathsf B_0\gg W_0^{2-4\beta}\).
The same majorant and Poisson expansion apply, with the same zero
term. For \(\mathfrak e\ne(1)\) we still have \(e\gg_F \mathsf B_0\).
The bounds there before substituting powers of \(W_0\) give
\[
 P(a)\le P(e)+P(1)\ll_F W_0^{-2/5}
             +e t^2/W_0^2+ e^2/(W_0^3 t^5).
\]
The middle term saves a power since
\(4\beta+2(4\beta-1)/3<2\). The last saves a power when
\(e\le W_0^{7/5}\) or \(t\ge W_0^{1/16}\), since
\(14/5-3<0\) and \(16/5-3-5/16<0\).

For the remaining conductors count all lifts together for each
\(\mathfrak e\). Choose a nonzero
\(\lambda\in\mathfrak e\mathfrak d_F\) of size \(O_F(e^{1/d})\)
by Minkowski's theorem, where \(\mathfrak d_F\) is the absolute
different. The map from lifts to integral forms
\[
 y\longmapsto \lambda(y_0s^3+3y_1s^2z+3y_2sz^2+y_3z^3)
\]
is injective. Write \(F_y(s,z)=y_0s^3+3y_1s^2z+3y_2sz^2+y_3z^3\).
For any \([r:b]\) over the residue field one has formally
\[
 \tfrac13\nabla F_y(r,b)=
 (r^2y_0+2rby_1+b^2y_2,\ r^2y_1+2rby_2+b^2y_3).
\]
After clearing denominators locally, the annihilator equations of
Lemma~\ref{shell18} force this vector to vanish at some projective
point at every prime of \(\mathfrak e\). Euler's identity
\(3F_y=s\partial_s F_y+z\partial_z F_y\) makes that point a
multiple root since these primes do not divide \(3\). Replacing this multiplier by \(\lambda\)
either scales the reduction by a unit or makes it zero. Thus the
discriminant is divisible by \(\mathfrak e\).
The boxes are those of Lemma~\ref{skew19} with
\(L=e/W_0\), \(U=e^4/X\). Here \(e>W_0^{7/5}\) and
\(1\le t<W_0^{1/16}\le U\).

In units of \(X/m\), after division by the multiplicity and with
the product over primes outside \(\mathfrak e\) temporarily omitted,
we divide the lift count by \(et^2\). The singular forms cost
\(O_F(e t^4/W_0^2)\), saving a power since \(8/5+1/4<2\).
For the nonsingular forms we obtain
\[
 \ll_{F,\epsilon} U^\epsilon
      \left(\frac{U^{4/3}}{e^2}+\frac{U}{e^{3/2}}\right)
 = O_{F,\epsilon}\left(U^\epsilon
      \left(\frac{e^{10/3}}{X^{4/3}}+\frac{e^{5/2}}{X}\right)\right).
\]
Since \(e\le(2X)^\beta\), the two savings in powers of \(X\)
before the factor \(U^\epsilon\) are
\((4-10\beta)/3\) and \(1-5\beta/2\), respectively. They are
both positive precisely for \(\beta<2/5\). Taking \(\epsilon\) small enough
in terms of \(\beta\) absorbs the product of local factors, all
divisor sums and the \(O_F(1+\log X)\) intervals, as in
Lemma~\ref{shell18}. Its zero-frequency and large-\(\mathsf B_3\) estimates
give the stated factor \(3^{\omega(\mathfrak m)}\). Its final
class-field argument applies verbatim to the quadratic sum.
\end{proof}

Over \(\Q\) a pointwise torsion bound removes the exceptional
resolvents. To benefit from that improvement we also keep track of
the nonzero leading coefficient in the finite Fourier majorant.

\begin{corollary}[A larger range over the rationals]\label{qshell19}
For \(F=\Q\) the conclusion of Lemma~\ref{dualshell19} holds
for every fixed
\[
 0<\beta<\beta_{\Q}:=\frac{1+\vartheta}{2+4\vartheta}
       =\frac{6597}{16388},\qquad \vartheta=0.3194 .
\]
\end{corollary}
\begin{proof}
Take \(2/5\le\beta<\beta_{\Q}<0.403\).
First, by Chan and Koymans \cite[Theorem~1.1]{ck19}, the
bound \(h_3(K)\ll d_0^\vartheta\) holds for every quadratic
resolvent in the notation of Lemma~\ref{orders19}. Indeed the
absolute value of the squarefree parameter is comparable to
\(d_0\), and the split algebra costs a constant. Thus there
are no exceptions. In the nonexceptional sum of that proof,
the bound becomes
\[
 \ll_\epsilon \frac{H^{1+\vartheta+\epsilon}}e
         \sum_{g\ge1}\frac{\gcd(e,g)}{g^{1+2\vartheta}} .
\]
The sum is at most
\(\zeta(1+2\vartheta)\sum_{a\mid e}a^{-2\vartheta}\)
and the latter divisor sum is \(O_\epsilon(H^\epsilon)\).
Repeating the nonsingular count of Lemma~\ref{skew19} therefore
gives \(O_\epsilon(t^2 U^{1+\vartheta+\epsilon}/e)\), after
rescaling \(\epsilon\).

There is also a change in the finite majorant. Work in
\(\mathsf B_3<m\) as in Lemma~\ref{dualshell19}. Expand the product
of the sums of plane indicators over primes dividing the
reduced modulus. Retain only choices of one plane per prime
such that the product of the primes with \(r=0\) is at most
\(C \mathsf B_0\), where \(|a_0|\le C \mathsf B_0\) in the enlarged box.
In fact every such prime divides \(a_0\), since its plane
consists of cubics divisible by the square of the second
variable. Every field representative has \(a_0\ne0\).
Thus all the required representatives, with their multiplicity,
are still majorized. The modified Fourier coefficients are
nonnegative and bounded by the original coefficients,
because each product of plane indicators is the indicator of
an additive subgroup.

At a prime of the frequency conductor \(e\) where both last
residues vanish, the two annihilator equations force \(r=0\).
Otherwise the second equation forces \(y_1=0\) and the first
forces \(y_0=0\), contradicting nonzero frequency. Hence the
divisor \(a\) of Lemma~\ref{shell18} is at most \(C \mathsf B_0\)
for every frequency that contributes. Consequently
\[
 P(a)\ll\frac{(1+e/\mathsf B_1)(1+e/\mathsf B_2)(1+e/\mathsf B_3)}{et^2}
 \ll e^{-1}+\mathsf B_1^{-1}+e/W_0^2+e^2/(W_0^3t^5).
\]
Here \(e\gg \mathsf B_0\gg W_0^{2-4\beta}\) and \(e\le m\ll W_0^{4\beta}\),
so the first three terms save a fixed power. The last saves
a power if \(e\le W_0^{7/5}\) or \(t\ge W_0^{1/16}\), since
\(8(0.403)-3-5/16<0\).

In the remaining case count lifts by the dual discriminant
as before. The singular cost saves a power since
\(4(0.403)+1/4<2\). The new nonsingular bound, in units
of \(X/m\) before the harmless divisor factors, is a constant
depending on \(\epsilon\) times
\[
 U^\epsilon\frac{U^{1+\vartheta}}{e^2}
    = U^\epsilon\frac{e^{2+4\vartheta}}{X^{1+\vartheta}},
       \qquad U=e^4/X .
\]
This saves a power by the choice of \(\beta\), after taking
\(\epsilon\) sufficiently small. The zero term, the case
\(\mathsf B_3\ge m\), the summation over intervals and the passage
to quadratic fields are unchanged.
\end{proof}

\paragraph{The general-field endpoint.}
Over an arbitrary number field, does the same bound, with no power of \(X\) or logarithm lost, hold
at \(\beta=2/5\)? Both savings in
Lemma~\ref{dualshell19} vanish at this value. Accordingly the
unweighted case \(\alpha=3/2\) of Theorem~\ref{variable16}
remains open here over general \(F\). The rational cutoffs in
Corollary~\ref{qshell19} come from a rounded exponent. We return
to this distinction after Proposition~\ref{transfer20}.

\paragraph{Summing over the ramified places.}
We now return to the genus-two curves. The first task is to
preserve a fixed exponential weight in the number of ramified
primes when passing from discriminants to supports. For fixed
\(V\) the shorter range of Lemma~\ref{shell18} already suffices.

\begin{lemma}[A weighted quadratic average]\label{weighted10}
For every fixed number field \(F\) and \(L_0\ge1\), there is \(A>0\) such that
\[
 \sum_{R(W)\le Y,\ W\cap V=\varnothing} L_0^{|W|}G(W)
 \ll_{F,V,L_0} Y\Lambda(Y)^A .
\]
\end{lemma}
\begin{proof}
With the notation of Lemma~\ref{shell18} take the dyadic shell
\(X\le D_K<2X\), initially with \(X\ge2\).
For a field \(K\) contributing to \(G(W)\), the product of the primes in \(W\) divides \(\mathfrak d_{K/F}\), and \(R(W)\le D_K\ll_{F,V}R(W)\) by bounded local discriminants at the fixed places. In the indicated shell the product of the smallest \(\lfloor |W|/3\rfloor\) primes of \(W\) by norm has norm at most \((2X)^{1/3}\) by averaging logarithms. Thus
\[
 L_0^{|W|}\le L_0^{3}
 \sum_{\substack{\mathfrak m\mid\prod_{v\in W}v\\N\mathfrak m\le (2X)^{1/3}}}
 (L_0^{3})^{\omega(\mathfrak m)}.
\]
Replace the maximum by one plus the sum over fields. Apply the quadratic estimate of Lemma~\ref{shell18} and use
\(\sum_{N\mathfrak m\le 2X} (3L_0^{3})^{\omega(\mathfrak m)}/N\mathfrak m\ll\Lambda(X)^A\)
over squarefree ideals. Indeed for \(c\ge1\) the sum with numerator
\(c^{\omega(\mathfrak m)}\) is bounded by
\[
 \prod_{Nv\le2X}(1+c/Nv)\le
 \exp\left(c\sum_{Nv\le2X}(Nv)^{-1}\right)
 \ll_{F,c}\Lambda(X)^{O_{F,c}(1)}
\]
by partial summation of the prime ideal theorem. The contribution
of \(1\) in the maximum is bounded by the same Euler product
times \(Y\), using \(1\le Y/R(W)\). Summing the shells up to \(O_{F,V}(Y)\) and including the bounded first range proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{twoedges10}]\hypertarget{proof.twoedges10}{}
Fix the four disjoint sets of failures and choose the unrestricted edge \(e\), summing over the three choices. For \(R(T)\le Y\), the other two edge quantities are at most \(H\Lambda(Y)^B\). Lemma~\ref{twists10} and \cite[Theorem 1.1]{dghmarks} give at most
\[
 C^{1+|T|} G_e (H\Lambda(Y)^B)^a
\]
points by exponentiating the rank bound. For fixed \(T\), there are at most \(5^{|T|}\) patterns. Replacing the designated \(G_e\) by a sum over all \(W\subseteq T\setminus V\) majorizes every pattern. For each \(W\), summing \(C^{|T|}\) over the remaining primes of \(T\) costs at most \(C^{|W|}(Y/R(W))\Lambda(Y)^A\), by the squarefree ideal count with weights. In detail, writing \(M_C(x)\) for the sum in
Lemma~\ref{weighted10} with \(L_0=C\), we have
\[
 \sum_{\substack{R(W)\le Y\\W\cap V=\varnothing}}
 \frac{C^{|W|}G(W)}{R(W)}=
 \frac{M_C(Y)}Y+\int_1^Y\frac{M_C(x)}{x^2}\,dx
 \ll \Lambda(Y)^{A+1}.
\]
The power \(aB\) from the other two edges can be absorbed into the
final logarithmic exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{conditional10}]\hypertarget{proof.conditional10}{}
For two double marks the cover count immediately gives \(C^{1+|T|}\), absorbing the number of patterns, and the Euler product gives all moments. For three double marks, the count per pattern under \textup{(UM2)} is at most \(C^{1+|T|}\min_e G_e\). Raising to \(s\) and summing over patterns costs only a further fixed exponential in \(|T|\), since a sum is bounded by its maximum times the number of terms. Use
\[
 (\min_e G_e)^s\le\prod_e G_e^{s/3}.
\]
Write \(U_1,U_2,U_3\) for the three double supports. The unused primes and triple support may first be summed with their exponential weights as above. It remains to bound by a power of \(\Lambda(Y)\) the sum of the displayed product with measure \(\prod_i C^{|U_i|}/R(U_i)\) over disjoint triples of product at most \(Y\). Drop the product cutoff and retain the separate cutoffs \(R(U_i)\le Y\). Define
\(f(U,U')=G(U\cup U')^{s/3}\) for disjoint pairs outside \(V\) and zero otherwise. With \(\mu(U)=C^{|U|}/R(U)\) on these individual finite sets, Cauchy--Schwarz gives
\[
 \sum_{U_1,U_2,U_3}\prod_{i=1}^3\mu(U_i)
       \prod_{i<j} f(U_i,U_j)
 \le \left(\sum_{U,U'}\mu(U)\mu(U') f(U,U')^2\right)^{3/2}.
\]
Indeed, put \(b(U)^2=\sum_{U'}\mu(U')f(U,U')^2\). The sum in
\(U_3\) of its two incident factors with weight \(\mu(U_3)\)
is at most \(b(U_1)b(U_2)\) by Cauchy--Schwarz. A second application
to \(f(U_1,U_2)\) and \(b(U_1)b(U_2)\) gives the displayed bound,
because
\(\sum_U\mu(U)b(U)^2=\sum_{U,U'}\mu(U)\mu(U')f(U,U')^2\). The sum in parentheses is at most
\[
 \sum_{R(W)\le Y^2,\ W\cap V=\varnothing}
 \frac{(2C)^{|W|}G(W)^{2s/3}}{R(W)}
\]
since a disjoint ordered decomposition has at most \(2^{|W|}\) choices. Since \(G(W)\ge1\) and \(2s/3\le1\), Lemma~\ref{weighted10} and partial summation give the asserted ranges.
\end{proof}

The unconditional rank argument permits an arbitrarily large class group at the selected pair. A remaining difficulty is simultaneous growth for two other pairs. The two-edge filter need not contain the earlier pointwise filter because it tests all fields of a specified ramification set.

\subsection{Products of local determinants}\label{detproof11}
A failed divisibility test gives a lower bound on the valuation of a coordinate of a lift. The other coordinates give additional information. On the conic determined by three double marks, they satisfy a linear relation to first order. We combine these two constraints in a determinant and compare its norm with an archimedean bound. This comparison explains why a triple mark contributes twice as much as a double mark to the first weight in Theorem~\ref{conic11}.

\begin{proof}[Proof of Theorem~\ref{conic11}]\hypertarget{proof.conic11}{}
Represent \(P\) by \(x,y\) as in Lemma~\ref{heightcostseven}. Put \(u_i=L_i(x,y)\) for fixed integral linear forms defining the marks. Enlarge the fixed set to include the ignored places, those above six, all collisions, the primes of the coordinate ideals and the divisors of the nonzero determinants between the forms. In the pointwise bound we may omit these places from both products, increasing \(B_0\) by a fixed factor. Fix the four failure sets outside these places. They are disjoint subsets of \(T\), so there are at most \(5^{|T|}\) choices. Within one pattern the two products and hence \(W=W(P)\) are fixed. Until the end of the determinant comparison, \(D_2^*,D_3^*\) and \(W\) denote the products after these fixed exclusions. This convention is harmless since the ratio of each original product to the restricted one is bounded in terms of the excluded places.

For any selected group of marks of the same order \(k=2\) or \(3\), specify the classes of \(u_i\) in \(F^\times/F^{\times k}\). Each has at most \(C^{1+|T|}\) possibilities by the valuation, unit and class group argument of Lemma~\ref{heightcostseven}. Adjoin one \(k\)-th root for a representative of each selected class to obtain a field \(L/F\). For \(n\) selected marks and representatives \(a_i\), one has
\[
 L=F(\sqrt[k]{a_i}: i\text{ selected}),\qquad [L:F]\le k^n,
 \qquad u_i=a_i b_i^k\quad(b_i\in F^\times).
\]
Thus this field works simultaneously for every point with the chosen classes. For all points with these data choose \(Z_i\in L\) with \(Z_i^k=u_i\). Every \(Z_i\) is integral and at every embedding its absolute value is at most
\[
 M_k=C_0(B_0 W)^{1/(k d_F)}.
\]
The constant depends only on the fixed forms and the balancing of the original coordinates, independently of the sizes of class representatives.

At each prime \(v\) in either product use every place \(w\) above \(v\) in \(L\), with valuation normalized here to extend \(v\). Exactly one form has positive order. Whenever two selected coordinates are units there, the residue of their ratio is one of at most \(k\) choices. Indeed its \(k\)-th power is the fixed ratio of the corresponding forms at the mark met by \(P\). Sort rows into parts by these residues for all such pairs and places. The number of parts is at most \(C^{|T|}\) because the degree is bounded. When two such ratios in one part have \(k\)-th powers congruent to order at least one, the ratios are congruent to order at least one too. The divided difference of the power map on units with the same residue is a unit since \(v\nmid k\). In detail, if \(r,r'\) are the two unit ratios and \(r\equiv r'\) in the residue field of \(w\), then
\[
 r^k-(r')^k=(r-r')\sum_{j=0}^{k-1}r^{k-1-j}(r')^j,
 \qquad \sum_{j=0}^{k-1}r^{k-1-j}(r')^j\equiv kr^{k-1}\ne0
 \pmod{\mathfrak p_w}.
\]
For ratios of the forms at two parameters reducing to the same mark, the difference of their \(k\)-th powers belongs to \(\mathfrak p_v\mathcal O_{L,w}\). The identity therefore gives \(w(r-r')\ge1\), even when \(L_w/F_v\) is ramified.

First suppose there are three double marks and take their square roots. The rows \((Z_1,Z_2,Z_3)\) lie projectively on a smooth conic
\[
 c_1 Z_1^2+c_2 Z_2^2+c_3 Z_3^2=0 .
\]
The \(c_i\) are the signed determinants of pairs of forms and are units at every prime being counted. Within a part consider the determinant \(\Delta\) of any three rows. At a failed double mark, reorder so that the first coordinate has order at least \(1/2\). Divide each row locally by the unit third coordinate. The second entries have equal residues and their squares agree to order at least one by the conic equation. Write \((z_j,t_j,1)\), \(1\le j\le3\), for the new rows. Up to a unit the determinant is
\[
 (z_2-z_1)(t_3-t_1)-(z_3-z_1)(t_2-t_1).
\]
Each \(z_j-z_1\) has order at least \(1/2\) and each \(t_j-t_1\) has order at least one. Both summands therefore have order at least \(3/2\), and so does \(\Delta\).

At a failed triple mark all three entries are units. After the same division write a row as \((z,t,1)\). The squares of the first two entries agree across rows to order at least one, by reduction of the original parameter modulo \(v\) to the specified mark. Hence the entries agree to order at least one. Fix the first row \((z_0,t_0,1)\). For another row put \(a=z-z_0\), \(b=t-t_0\). Subtraction gives
\[
 2c_1 z_0 a+2c_2 t_0 b=-c_1 a^2-c_2 b^2 .
\]
Replacing the second difference column by the left side changes the determinant by a unit. Its entries have order at least two. Thus \(w(\Delta)\ge 1+2=3\). For clarity, let \(e(w/v)\) and \(f(w/v)\) be the ramification index and residue degree. Our normalization gives \(\operatorname{ord}_w(\Delta)=e(w/v)w(\Delta)\), where \(\operatorname{ord}_w\) takes integer values. For an integral nonzero determinant we obtain
\[
 |N_{L/\Q}\Delta|
 =\prod_v(Nv)^{\sum_{w\mid v}e(w/v)f(w/v)w(\Delta)},\qquad
 \sum_{w\mid v}e(w/v)f(w/v)=[L:F].
\]
Consequently the lower bound from the failed primes is
\[
 |N_{L/\Q}\Delta|\ge
 \big((D_2^*)^{3/2}(D_3^*)^3\big)^{[L:F]}
 =W^{3[L:F]/2}.
\]

For two doubles and two triples, take the square roots at the doubles if the first expression in the maximum defining \(W\) is larger or equal, and the cube roots at the triples otherwise. Use determinants of two rows. At a failure of a selected mark each determinant has order at least \(1/k\) in every \(w\) above it. At a failure of an unselected mark both entries are units. The argument for their ratio gives order at least one. The lower bounds are respectively
\[
 \left((D_2^*)^{1/2}D_3^*\right)^{[L:F]},\qquad
 \left(D_2^*(D_3^*)^{1/3}\right)^{[L:F]} .
\]
For \(k=2\), the base of the first power is the first candidate for \(W\). For \(k=3\), raising the base of the second power to \(3/2\) gives \((D_2^*)^{3/2}(D_3^*)^{1/2}\). The chosen lower bound is therefore \(W^{2[L:F]/k}\) in either case.

Let \(l\) be the number of columns, three or two. Subdivide each real and imaginary coordinate of each embedded row into intervals of length at most \(\xi M_k\), for \(0<\xi<1\) fixed. The number of boxes is bounded in terms of the fixed data, \(B_0,\xi\), since \([L:\Q]\) is bounded. For \(l\) rows in one box subtracting the first from the others gives
\[
 |N_{L/\Q}\Delta|
 \le (C_l \xi^{l-1} M_k^l)^{[L:\Q]} .
\]
Choose \(\xi\) so small that \(C_l\xi^{l-1}C_0^l B_0^{l/(k d_F)}<1\) for every possibility. This contradicts the lower bound \(W^{l[L:F]/k}\) unless \(\Delta=0\). In two columns there is at most one projective row in the box. In three columns the rows lie on a line and a line meets the smooth conic in at most two points. The ratio of the \(k\)-th powers of any two entries recovers \(P\) because the corresponding forms are independent. Multiplying the numbers of choices proves the pointwise bound. For the moment bound let \(z=1+1/\Lambda(Y)\), so \(Y^z\le eY\). Summation over supports gives
\[
 \sum_{R(T)\le Y}N_{\mathcal B}(T)^s
 \le C^sY^z\prod_v(1+C^s(Nv)^{-z})
 \le eC^sY\zeta_F(z)^{C^s}
 \ll_{F,s} Y\Lambda(Y)^{C^s}.
\]
Here \(1+ax\le(1-x)^{-a}\) for \(a>0\) and \(0\le x<1\), and the last estimate uses the simple pole at one.

For the asymptotic fix an integer \(j\ge1\). The proof of Theorem~\ref{localcut8} with index one gives
\[
 \#\{P\in\mathcal B_\delta:R(T(P))\le X\}\ll X^\sigma
 \quad\left(\frac{2(1-\delta)}{2(1-\delta)+\delta a_*}<\sigma<1\right).
\]
In an ordered tuple with union product in \([Z,2Z)\), one point has cost at least \(Z^{1/j}\). Choose it first. For a fixed such point with cost \(D\), there are \(O_F(Z/D)\) choices of the union, by counting the remaining squarefree ideals. For each union \(U\) the remaining \(j-1\) points have at most \(C^{(1+|U|)(j-1)}\ll_{\epsilon,j} Z^\epsilon\) choices. Indeed for any fixed \(A\ge1\) only finitely many places violate \(A\le (Nv)^\epsilon\), so \(A^{|U|}\ll_{A,\epsilon,F} R(U)^\epsilon\). For each dyadic range \(M\le D<2M\), the first point has \(O(M^\sigma)\) choices. Summing the geometric series, the tuple count is bounded by
\[
 \ll_{\epsilon,j} Z^{1+\epsilon}
 \sum_{\substack{M\text{ dyadic}\\ Z^{1/j}/2\le M\le 2Z}} M^{\sigma-1}
 \ll_{\epsilon,j} Z^{1-(1-\sigma)/j+\epsilon}.
\]
The choice of position of the first point contributes a factor of at most \(j\), already absorbed in the bound. Use the squarefree ideal summation of Theorem~\ref{supportmean} with any error exponent strictly between \(\max(1-(1-\sigma)/j,1/2,1-1/d_F)\) and one.

Finally \(L_1\ge D_2^*D_3^*\) in both signatures. For three doubles \(W\ge D_2^*D_3^*\). For two doubles the weighted geometric mean of the two alternatives, with weights \(2/3,1/3\), is \((D_2^*D_3^*)^{5/6}\). Fixed exceptional places cost a bounded factor. Thus the asserted \(\mathcal P_\beta\) are subsets of a set \(\mathcal B_\delta\) with a possibly larger fixed constant, taking \(0<\delta<1-\beta\). The tuple estimate passes to subsets and the summation gives their own leading constants. This proves Theorem~\ref{conic11}.
\end{proof}

The two determinant constructions also apply when the list of marks is longer. A pair contributes a gain at every failed mark outside the pair, whereas a triple of even orders makes the tangent estimate available. Taking the best of these finitely many choices separately for each pattern retains uniformity in the support.

\begin{corollary}[Selecting the lifted marks]\label{select11}
Fix any list of \(r\) distinct marks with exact orders \(d_i\ge2\). Write \(D=\prod_iD_i(P)\) outside the fixed collisions. For each pair \(i,j\) and each common divisor \(k\ge2\) of \(d_i,d_j\), and for each triple \(i,j,l\) of even orders, respectively, form the numbers
\[
 \frac{D^{k/2}}{(D_i(P)D_j(P))^{(k-1)/2}},\qquad
 \frac{D^2}{D_i(P)D_j(P)D_l(P)} .
\]
If this collection is nonempty, take \(W(P)\) to be its maximum. The conclusions of Theorem~\ref{conic11} for \(\mathcal B\) hold unchanged. Those for \(\mathcal B_\delta\) hold with \(L_1\) as in Theorem~\ref{localcut8}.
\end{corollary}
\begin{proof}
Include the maximizing choice among the fixed failure data of the proof of Theorem~\ref{conic11}. There are at most \((r+1)^{|T|}\) assignments of primes, and the collection of lifting choices depends only on the list. In the pair calculation take \(k\)-th roots and exclude also primes dividing \(k\). A passing order at either selected mark is a multiple of \(k\), so the classes of the two forms are supported on the permitted places up to the fixed exceptions. At a failure at either selected mark one coordinate has order at least \(1/k\), even if the failed order is itself divisible by \(k\). At any other failure the two entries are units and their ratio has prescribed \(k\)-th power in reduction. The determinant thus has norm at least
\[
 \big(D(D_i(P)D_j(P))^{1/k-1}\big)^{[L:F]}
\]
when nonzero, giving the first expression for \(W\) after raising the base to \(k/2\). For a triple the conic is defined by the three chosen forms. A failure at any other mark yields the order-three estimate by the tangent calculation. The resulting lower bound is
\[
 \big(D^3(D_i(P)D_j(P)D_l(P))^{-3/2}\big)^{[L:F]} .
\]
The archimedean subdivision therefore applies with the second expression for \(W\). This proves the uniform support bound and the Euler product gives the moment bound. The proof for \(\mathcal B_\delta\) now uses only the first-moment estimate of Theorem~\ref{localcut8} and the uniform support bound, so the same largest-cost summation applies.
\end{proof}

If \(r\ge3\) and every order is even, the product of the three smallest \(D_i(P)\) is at most \(D^{3/r}\). Thus the pointwise bound applies through height \(B_0D^{2-3/r}\). For two marks with a common divisor \(k\) the first expression reduces to \(\sqrt D\) when they are the entire list. Both endpoint statements concern upper bounds.

\subsection{The precise uniformity input and its limitations}
The height-free argument of Theorem~\ref{conditional10} needs a point bound on many twists. After a bounded extension those twists become members of a finite list of fixed models. We first identify the models and the required extension degrees. We then state separately how the external uniform Mordell input applies directly to the original twists.

The numerical bound in the external statement grows rapidly with the field degree. For nonnegative integers \(m,n\) define the Ackermann function by
\begin{align*}
 \operatorname{ack}(0,n)&=n+1,\qquad \operatorname{ack}(m+1,0)=\operatorname{ack}(m,1),\\
 \operatorname{ack}(m+1,n+1)&=\operatorname{ack}(m,\operatorname{ack}(m+1,n)).
\end{align*}

\begin{proposition}[A fixed geometric model and the external point count]\label{mordell11}
For fixed marks, it suffices for \textup{(UM2)} to bound the numbers of points on each of at most three fixed genus-two curves over individual extensions \(L/F\) of degree at most \(12\), with a bound uniform in \(L\). Separately, the external declaration \texttt{mordell\_uniform\_explicit} of \cite{umtwo10}, with the definition comparison in \cite{bridgecurve11}, supplies \textup{(UM2)} directly over \(F\) with bound
\[
 \operatorname{ack}(11,d_F+3)
\]
in its Ackermann convention. Both implications allow the full conclusions of Theorem~\ref{conditional10}.
\end{proposition}
\begin{proof}
For three doubles fix the chosen edge, so the remaining parameter \(\lambda\) is fixed. In Lemma~\ref{twists10}, pass to \(F(a,b,\sqrt[3]\beta)\), where \(a^2=\lambda/A\), \(b^2=(\lambda-1)/B'\), and the cube class representative lies in \(F(a)\). The degree is at most twelve. The coordinate \(z\) on the split torus is now an ordinary variable. Set \(X=x/a\), \(Y=y/b\), \(Z=z\sqrt[3]\beta\). The equations become
\[
 \lambda X^2-(\lambda-1)Y^2=1,\qquad
 Z^3=(X-1)/(X+1).
\]
The inverse scalings give an isomorphism of function fields and hence of smooth projective models. For two doubles pass to \(F(\sqrt A,\sqrt[3]\beta)\) of degree at most six. Now \(X=x\sqrt A\), \(Z=z\sqrt[3]\beta\) give
\(Z^3=(X^2-1)/(X^2-\lambda)\). The resulting fixed curves are defined over \(F\). Each twist injects on \(F\)-points into its fixed curve over its own extension. The maximum needed is over the three edge choices in the first signature, or a single ordering in the second. This argument bounds each set separately and requires no bound on their union.

For the second implication, the bridge \cite{bridgecurve11} compares the definitions of \texttt{SmoothCurve}, its genus and its points for the source and target statements. We check their interpretation here. The normalization used in Lemma~\ref{twists10} is a proper, smooth, geometrically integral curve of relative dimension one. Its rational points are morphisms from \(\operatorname{Spec}F\) whose composite with the structure map is the identity, exactly the sections in the definition of \texttt{Point}. In the function field \(K_C=F(C)\) the space called \texttt{formsOn} at \(x\) is
\[
 \operatorname{span}_F\{c\,du:c,u\in\mathcal O_{C,x}\}
 \ \subseteq\ \Omega^1_{K_C/F}.
\]
This is the image of the module of local differentials by its generators. That module is locally free of rank one by smoothness and injects into its generic fibre. Intersecting these images at every scheme point gives global regular differentials, since local expressions agreeing generically agree on overlaps. Thus the stated genus equals \(\dim_F H^0(C,\Omega^1_{C/F})=2\) by the ramification computation. The dimension in the statement is \(\dim_{\Q}F=d_F\). Its extended-natural cardinal bound by a natural number implies finiteness and the same ordinary cardinal bound. Substitution gives the displayed number for every twist over \(F\). More precisely, the bound in the source declaration is \(\operatorname{ack}(11,g+d_F+1)\), so \(g=2\) gives the assertion. This implication takes that declaration at the commit in \cite{bridgecurve11} as an external input. The comparison of the algebraic models with its definitions is made here on paper.
\end{proof}

The fixed models will also allow us to count points directly at bounded height. The weighted first moment in Theorem~\ref{conditional10} imposes a separate restriction. Example~\ref{triangle11} below shows why a stronger estimate on the conductor data is needed to go beyond the exponent \(3/2\) by that argument.

\subsection{A determinant using the whole cover}\label{fixedproof12}
We use local divisibility of evaluation determinants, in the tradition of the determinant method over global fields \cite{det12}. The covering curve is fixed, while the field containing the lifts varies within a bounded degree. At every failed prime we retain all places of this field lying above it. Their combined contribution is what produces the exponent \(d/(2\nu_i)\), where \(d\) is the degree of the cover and \(\nu_i\) the ramification index above the mark. We give both the fixed-degree argument and the refinement needed at the endpoint.

\begin{lemma}[Divisibility in a common fiber of reduction]\label{section12}
Let \(X/F\) be a fixed smooth projective geometrically integral curve of genus \(g\), with a finite map \(\pi:X\to\mathbb P^1_F\) of degree \(d\). Assume that over each of finitely many fixed rational marks \(m_i\) every geometric point has the same ramification index \(\nu_i\) for that mark. Ignore a fixed sufficiently large finite set of places. For pairwise disjoint finite sets \(U_i\) of remaining places put
\[
 Z=\prod_i\prod_{v\in U_i}(Nv)^{d/(2\nu_i)} .
\]
Fix \(B_0\ge1\), \(0\le\epsilon<1\), and a bound on \([L:F]\). In any one such extension \(L\), the number of \(Q\in X(L)\) with \(\pi(Q)\in\mathbb P^1(F)\) off the marks, reducing to \(m_i\) at each \(v\in U_i\) and satisfying \(H_F(\pi(Q))\le B_0 Z^{1-\epsilon}\), is at most \(C^{1+\sum_i|U_i|}\) for \(\epsilon>0\), and at most \(C^{1+\sum_i|U_i|}\log(2Z)\) for \(\epsilon=0\). The constant is uniform in the extension.
\end{lemma}
\begin{proof}
First assume \(\epsilon>0\). Choose a positive integer \(k\) with \(kd>2g\) and \(g/(kd)<\epsilon\). By Riemann--Roch a basis of \(H^0(X,\pi^*\mathcal O(k))\) has \(l=kd+1-g\) elements. Use this fixed basis over \(F\). Away from finitely many places we have smooth proper models, a finite map and integral sections. After a fixed finite field extension the finitely many points above the marks are rational and disjoint in reduction outside a fixed set. We may enlarge \(L\) by that extension, changing only the degree bound. At each of those points choose a local parameter and a trivialization from the base. The pullback of a base parameter at \(m_i\) is a unit times the \(\nu_i\)-th power of the local parameter. These choices hold on neighborhoods over the rings of integers after removing finitely many further places. Indeed the chosen parameters give \'etale coordinates near the sections and their indicated unit ratios have neither zeros nor poles there after shrinking. The fiber of the finite map outside these neighborhoods has empty generic fiber and is excluded by discarding finitely many places.

Represent each image by integral \(F\)-coordinates generating one of a fixed finite set of ideals, balanced as in Lemma~\ref{heightcostseven}. Evaluate the sections by these coordinates, using the fiber of \(\mathcal O(k)\) at the image. The resulting row lies in \(L^l\). Multiplication of every row by a fixed nonzero integer makes its entries integral everywhere. To see uniformity, evaluate with a base coordinate of maximum absolute value normalized to one at each place. On the two inverse images of the integral affine charts, the section in this frame is regular on the generic fiber and has a bounded denominator on a proper model with the map extended (one may take the graph closure). Clear the finitely many denominators on a finite affine cover. At an archimedean embedding, compactness of the preimage of the closed unit disc in each chart gives a fixed bound in the normalized frame. Restoring the base coordinates multiplies that bound by at most \(C H_F(\pi(Q))^{k/d_F}\), where \(d_F=[F:\Q]\).

For each \(w\mid v\in U_i\) separate the points by their reductions in the marked fiber. There are at most \(d\) choices there, so at most \(C^{\sum_i|U_i|}\) joint parts. At these places a base coordinate is a unit by our fixed exclusions, so a change of trivialization only scales each row by a unit. In a common residue disc let \(z\) be the chosen parameter at the section, and let \(u_i\) be a parameter at \(m_i\) on the base. The identity \(\pi^*u_i=\varepsilon z^{\nu_i}\) for a unit \(\varepsilon\) gives
\[
 \nu_i w(z(Q))=w(u_i(\pi(Q)))=v(u_i(\pi(Q)))\ge1.
\]
The middle equality uses \(\pi(Q)\in\mathbb P^1(F)\). Each section in the chosen frame has an expansion \(s_j(z)=\sum_{n\ge0}c_{jn}z^n\) with integral coefficients, since the chosen coordinate is \'etale at the section. For a truncation at \(N\), writing \(z_m=z(Q_m)\), multilinearity gives
\[
 \det\left(\sum_{n=0}^{N}c_{jn}z_m^n\right)_{m,j=1}^l
 =\sum_{0\le n_1,\ldots,n_l\le N}
  \left(\prod_{j=1}^l c_{j n_j}\right)
  \det(z_m^{n_j})_{m,j=1}^l.
\]
If two exponents coincide, two columns are equal. In every other summand \(\sum_j n_j\ge l(l-1)/2\), so the determinant has valuation at least \(l(l-1)/(2\nu_i)\). The series converge since \(w(z_m)>0\). Passing to the limit preserves the lower bound
\[
 \frac{0+1+\cdots+(l-1)}{\nu_i}=\frac{l(l-1)}{2\nu_i}.
\]
Thus if this determinant \(\Delta\) is nonzero, the norm bounds, with local degrees summed over each \(v\), give
\[
 Z^{l(l-1)/d}\le |N_{L/\Q}\Delta|^{1/[L:F]}
 \le C_k (B_0 Z^{1-\epsilon})^{kl}.
\]
Indeed one marked prime contributes at least \((Nv)^{l(l-1)/(2\nu_i)}\) to the normalized norm, and the archimedean bound follows by expanding a determinant with \(l!\) terms. The difference between the two powers of \(Z\) is
\[
 \frac{l(l-1)}{d}-(1-\epsilon)kl
 =l\left(\frac{kd-g}{d}-(1-\epsilon)k\right)
 =l(k\epsilon-g/d)>0.
\] For large \(Z\) every such determinant vanishes. The span of the rows in one part is then proper over \(L\), so some nonzero section over \(L\) vanishes at all its points. Its zero divisor has degree \(kd\). For bounded \(Z\) there are boundedly many base points by Northcott and each fiber has at most \(d\) points. This proves the uniform count with slack.

At \(\epsilon=0\) the archimedean exponent exceeds the local one by \(gl/d\). We will recover this loss at one auxiliary place. To do so we first make the height estimate uniform in \(k\). Let \(\mathcal M=\pi^*\mathcal O(1)\) and fix an integer \(k_0\) with \((k_0-1)d>2g\). Write \(s_0,s_1\) for the pulled back coordinate sections. Since they have no common zero, their evaluation gives the exact sequence
\[
 0\longrightarrow\mathcal M^{k-2}
 \longrightarrow(\mathcal M^{k-1})^2
 \xrightarrow{(s_0,s_1)}\mathcal M^k\longrightarrow0 .
\]
For \(k>k_0\), the degree \((k-2)d>2g-2\) gives vanishing first cohomology by duality. Taking global sections therefore gives
\[
 H^0(X,\mathcal M^k)=s_0 H^0(X,\mathcal M^{k-1})
                    +s_1 H^0(X,\mathcal M^{k-1}).
\]
Induction selects a basis at \(k\) from the spanning set of products of a fixed basis at \(k_0\) with coordinate monomials of degree \(k-k_0\). The denominator above is therefore independent of \(k\), and the archimedean bound per entry is \(C^k H_F(\pi(Q))^{k/d_F}\). Use
\(k=k_0+\lceil\log(2Z)\rceil\).
Absorbing \(l!\) and \(B_0^{kl}\), the upper bound is now \(\exp(C_1 k^2)Z^{kl}\).

Reserve one fixed good place \(v_0\) throughout, omitting its possible contribution to the marked product at a cost \(\exp(C_2k^2)\) in the lower bound. Select one \(w_0\mid v_0\) of \(L\). Further partition the points by reduction on the smooth model modulo \(\mathfrak p_{v_0}^a\mathcal O_{L,w_0}\) for a fixed integer \(a\ge1\). This costs a bounded number of parts for fixed \(a\), since the residue ring has bounded cardinality by the degree bound and the model has a fixed finite affine cover. In each nonempty part take one point as origin in a local smooth coordinate over the completed local ring. Explicitly, a function whose differential spans the relative cotangent space is an \'etale coordinate near its reduction; subtract its value at the chosen point. All the parameters then have valuation at least \(a\) in the normalization extending \(v_0\). Sections in a common unit frame have integral expansions, giving an extra contribution of \(a l(l-1)/2\) to the valuation at \(w_0\).

Write \(D_0\) for the degree bound after the fixed enlargement. A nonzero determinant would give
\[
 (Nv_0)^{a l(l-1)/(2D_0)}
 \le \exp((C_1+C_2)k^2) Z^{kl-l(l-1)/d}
 =\exp((C_1+C_2)k^2) Z^{gl/d}.
\]
The factor \(1/D_0\) suffices because the local degree at \(w_0\) is at least one. Since \(\log Z\le k\) and \(l\le (d+1)k\), the logarithm of the right side is at most \(C_3k^2\) with \(C_3=C_1+C_2+g(d+1)/d\), independently of \(a\). For large \(k\), we have \(l(l-1)\ge d^2k^2/4\). Fix an integer
\[
 a>\frac{8D_0 C_3}{d^2\log Nv_0}.
\]
The logarithm of the left side then exceeds \(C_3k^2\). This forces vanishing, and the divisor degree \(kd=O(\log(2Z))\) gives the claimed endpoint loss. The bounded initial range is as before.
\end{proof}

The determinant estimate separates the contribution of a single covering curve from the count of twists. We now compute the two different weights by reading the ramification indices of the maps to the parameter line.

\begin{proof}[Proof of Theorem~\ref{fixedcover12}]\hypertarget{proof.fixedcover12}{}
Fix the exact failure pattern in \(T\). Use the covers of Lemma~\ref{twists10} and the changes of coordinates in Proposition~\ref{mordell11}, using only its algebraic identification. In the first signature the map to \(t\) on the conic before adjoining \(Z\) is the degree-four map given by the two independent square roots of \(t\) and \(t-1\) up to constants. It has index two above \(0,1,\infty\). At infinity the quotient of the radicands is a geometric local square. The cubic cover then branches exactly over the four points above \(\lambda\), all with index three. Hence the composite has degree twelve with indices \(2,2,2,3\). In the second signature the square-root map has degree two with branches at zero and infinity. Its degree-three extension has simple zeros and poles of the defining function over the other two marks and is unramified over zero and infinity. The composite has degree six with indices \(2,2,3,3\). These assertions are geometric, so twists do not change the indices.

At double and triple marks the two pairs of exponents in Lemma~\ref{section12} are
\[
 \left(\frac{12}{2\cdot2},\frac{12}{2\cdot3}\right)=(3,2),
 \qquad
 \left(\frac{6}{2\cdot2},\frac{6}{2\cdot3}\right)=(3/2,1).
\]
They give precisely the weights \(Z(P)\) of Theorem~\ref{fixedcover12}. Enlarging fixed exclusions and making any of the fixed projective coordinate changes costs only a fixed height factor. For two doubles there are at most \(C^{1+|T|}\) twists, each over its own splitting extension of bounded degree. Thus the lemma, including the at most \(5^{|T|}\) patterns, gives the same exponential bound for \(N_\epsilon^\circ(T)\) times \(\Lambda(R(T))\), since \(Z\le R(T)^3\). For three doubles each of the three edge choices is available for a fixed pattern; the number for that pattern is at most
\[
 C^{1+|T|}\Lambda(R(T))\min_e G_e .
\]
Apply the triangle Cauchy--Schwarz argument of Theorem~\ref{conditional10} from this bound onwards. Its only other arithmetic input is Lemma~\ref{weighted10}. The extra logarithm costs at most \(\Lambda(Y)^s\). The three factors after squaring have exponent \(2s/3\le1\). The second signature needs only the squarefree Euler product. This proves the moment bounds. Since \(Z\gg R(T(P))^2\) and \(Z\gg R(T(P))\) respectively, the asserted ranges follow by using \(\epsilon=0\).

Finally, on the second signature the extra \(L_1\) condition bounds the first point count through \(X\) by \(O(X^\sigma)\) for some \(\sigma<1\), exactly as in the proof of Theorem~\ref{conic11}. A tuple of union cost in \([Y,2Y)\) has some member of cost \(D'\ge Y^{1/j}\). The remaining support has \(O(Y/D')\) choices and the remaining points cost \(O_{\eta,j}(Y^\eta)\) by the exponential bound just proved with its logarithmic loss. Summing over dyadic ranges of \(D'\) gives \(O_{\eta,j}(Y^{1-(1-\sigma)/j+\eta})\). The squarefree ideal summation in Theorem~\ref{supportmean} gives the claimed asymptotic. For \(\mathcal P_\beta\) with \(\beta<1\) use \(L_1\ge D\) and \(Z\ge D\) after fixed adjustments. This proves Theorem~\ref{fixedcover12}.
\end{proof}

The restriction to a common extension for each twist in Lemma~\ref{section12} is essential to this proof. Taking one extension per point before forming the determinant would allow the compositum degree and the number of residue patterns to grow. The exponent \(d/(2\nu_i)\) reflects the chosen linear series and is not asserted to be optimal.

\subsection{The cubic equations at all four branch points}\label{mixedproof13}
The four branch points admit up to three independent cubic equations. Each further equation triples the geometric degree and leaves the local indices unchanged. The arithmetic price is a new cube class to count. We calculate these two effects separately, using the coordinates and exclusions of Lemma~\ref{twists10}.

Let \(S_0=V\cup T\). In any fixed extension \(L/F\) of bounded degree consider all nonzero elements whose valuations outside the places of \(L\) over \(S_0\) are divisible by three. The number of their classes modulo cubes is at most
\[
 C^{1+|T|}|\operatorname{Cl}(L)[3]|.
\]
Indeed the valuation residues at the places over \(S_0\) have
at most \(3^{[L:F]|S_0|}\) choices. In the kernel the principal ideal
is the cube of a fractional ideal. Its ideal class is killed by three
and changing the generator after fixing that class costs at most
the unit group modulo cubes, of bounded order by Dirichlet's theorem.

Suppose on a fixed geometric rational curve we adjoin cube roots
of \(r\) functions with independent vectors of orders modulo three
at four points, each function supported there, with the union
of the supports equal to the four points. Kummer theory over the
algebraic closure of the constant field gives degree \(3^r\).
At each branch the completed field has algebraically closed residue
field of characteristic zero. All units are cubes, so the index
is three regardless of the number of equations with nonzero
order there. At every other point it is one. These facts apply
to the smooth projective normalization, including when the displayed
equations intersect singularly. Riemann--Hurwitz gives
\[
 2g-2=3^r(-2+4\cdot 2/3)=2\cdot3^{r-1}.
\]
In particular the genera are two, four and ten. The vectors of orders belong to
\[
 \{(n_1,n_2,n_3,n_4)\in\F_3^4:n_1+n_2+n_3+n_4=0\}.
\]
This space has dimension three. Conversely every such vector lifts to an integral divisor of degree zero on the four points by adjusting one coefficient by a multiple of three. Over the algebraic closure that divisor is principal on a rational curve. Thus the index range \(1\le r\le3\) accounts for the entire elementary abelian construction at these branches.

\begin{proof}[Proof of Theorem~\ref{two13}]\hypertarget{proof.two13}{}
Fix an actual failure pattern outside \(V\). In the first signature
fix \(A,B'\) as in Lemma~\ref{twists10}, and let
\(a^2=\lambda/A,\ b^2=(\lambda-1)/B'\).
With \(X=x/a,\ Y'=y/b\) the fixed conic and the map to the
parameter line are
\[
  \lambda X^2-(\lambda-1)(Y')^2=1,\qquad t=\lambda X^2.
\]
This degree-four map has index two at the three doubles and is
unramified elsewhere, by the two independent square roots of
\(t/\lambda\) and \((t-1)/(\lambda-1)\). At the points
\((\sigma,\tau)=(\pm1,\pm1)\) above \(\lambda\) consider
\[
  f_1=\frac{X-1}{X+1},\qquad
  f_2=\frac{Y'-1}{Y'+1},\qquad
  f_3=\frac{X-Y'}{X+Y'} .
\]
Their order vectors are \(\sigma,\tau,\sigma\tau\), respectively.
For the last one use \(X^2-(Y')^2=(\lambda-t)/(\lambda(\lambda-1))\).
At either point at infinity \(X/Y'\) has square
\((\lambda-1)/\lambda\ne1\), so there is no extra branch there.
Writing \(v_1,v_2,v_3\) for the vectors in that order, one has
\[
 \sum_{\sigma,\tau=\pm1}v_j(\sigma,\tau)v_k(\sigma,\tau)
 =4\,\mathbf 1_{j=k}.
\]
The Gram matrix is invertible modulo three, proving independence.

At a parameter under consideration the three values lie in
\(F(a),F(b),F(a/b)\), respectively. Their corresponding quadratic
ramification sets off \(V\) are the edges \(\{0,\infty\}\),
\(\{1,\infty\}\), \(\{0,1\}\), with an empty set possible for a
trivial extension. Indeed the square classes in question are those
of \(\lambda/t,(\lambda-1)/(t-1)\) and their quotient. Each
value is a ratio \((u-1)/(u+1)\) with \(u=X,Y'\) or \(X/Y'\).
If its order is nonzero off \(S_0\), then \(u\) is a unit reducing
to one of the signs, and the absolute value of the order equals
the order of \(u^2-1\). For the third ratio use
\[
 (X/Y')^2-1=(\lambda-t)/(\lambda(t-1)).
\]
A positive order forces \(t\) to reduce to \(\lambda\), since
a pole of \(t\) cancels in the quotient. Thus the order is
divisible by three in all three cases.

Choose any \(r\) edges \(I'\). After the square classes have been
fixed, the number of tuples of cube classes costs at most
\(C^{1+|T|}\prod_{e\in I'}G_e\). Fix representatives \(\beta_e\)
in their respective fields. All the parameters of this group lift
to the same fixed cover \(Z_e^3=f_e\) in the field
\[
 F(a,b,\sqrt[3]{\beta_e}:e\in I'),
\]
of degree at most \(4\cdot3^r\). Here and below the subscript on a
function denotes its corresponding edge when edges are used.
Indeed, the quotient by its representative already has a cube
root in the field of the value. The original points avoid the
marks, so the lifts are on the smooth open set of the cover. The
order computation proves geometric integrality and the total degree
over \(t\) is \(4\cdot3^r\). All indices at the four marks are
the prescribed ones. Lemma~\ref{section12} gives exactly \(Z_r\)
since the double and triple exponents are respectively \(3^r\)
and \(2\cdot3^{r-1}\). Its endpoint logarithm is \(O(\Lambda(Y))\).
Any further fixed exclusions needed for the finitely many covers
change the height constant by a bounded factor.

There are \(\binom3r\) choices of \(I'\), and a given edge occurs in \(\binom2{r-1}\) choices. Taking the geometric mean of these upper bounds therefore gives the exponent \(\binom2{r-1}/\binom3r=r/3\) per edge. Thus the count for this pattern is at most
\[
 C^{1+|T|}\Lambda(Y)\prod_e G_e^{r/3}.
\]
For the second signature take \(t=A x^2=X^2\) with
\(a^2=1/A,\ X=x/a\). Put \(\lambda_0^2=\lambda\) and use, in order,
\[
 \frac{X^2-1}{X^2-\lambda},\qquad
 \frac{X-1}{X+1},\qquad
 \frac{X-\lambda_0}{X+\lambda_0}.
\]
For the last function use the fixed field \(F(\lambda_0)\)
to define the cover. The order vectors at \(1,-1,\lambda_0,-\lambda_0\)
are \((1,1,-1,-1),(1,-1,0,0),(0,0,1,-1)\).
Their Gram matrix is \(\operatorname{diag}(4,2,2)\), hence they are independent modulo three. The values belong to
\(F,F(a),F(a\lambda_0)\) in order, and their orders off \(S_0\)
are divisible by three by the same unit test, now at either triple
mark. The first value uses only the fixed field. The other two
fields have ramification off \(V\) prescribed by
\(W=U_0\cup U_\infty\) if nontrivial. Thus the first \(r\) functions
cost at most \(C^{1+|T|}G(W)^{r-1}\) classes. For each group take
the common field \(F(a,\lambda_0)\) enlarged by cube roots of
the representatives. Its degree is at most \(4\cdot3^r\).
The composite degree over the parameter line is \(2\cdot3^r\).
For the use of Lemma~\ref{section12} over \(F\), replace the last
equation \(Z^3=(X-\lambda_0)/(X+\lambda_0)\), if present, by
its norm-one form over \(F\) when \(\lambda_0\notin F\). Explicitly
write \(Z=z_0+\lambda_0z_1,\ z_0^2-\lambda z_1^2=1\) and equate
coefficients. After base change, a chosen root and its inverse
supply the two conjugate coordinates. Equivalently, if \(u=(X-\lambda_0)/(X+\lambda_0)\) then
\[
 u=\frac{X^2+\lambda}{X^2-\lambda}
        -\lambda_0\frac{2X}{X^2-\lambda},\quad
 z_0=\frac{Z+Z^{-1}}2,\quad z_1=\frac{Z-Z^{-1}}{2\lambda_0}.
\]
The two coefficients of \(u\) lie in \(F(X)\), and these inverse formulas recover the point over the indicated extension whenever \(Z^3=u\). The resulting normalization is the required geometric model over \(F\). For the second signature the double and triple exponents are \(3^r/2\) and \(3^{r-1}\), respectively. The endpoint estimate is therefore
\(C^{1+|T|}\Lambda(Y)G(W)^{r-1}\) for the pattern.

For either signature there are at most \(5^{|T|}\) patterns.
Taking the largest bound before raising to \(s\), then replacing
the maximum by the sum of the powered bounds, costs only an
exponential in \(|T|\). In the first case repeat the displayed
Cauchy--Schwarz sum in the proof of Theorem~\ref{conditional10}
with \(f(U,U')=G(U\cup U')^{rs/3}\) on disjoint pairs. This
uses only exponent \(2rs/3\le1\) in Lemma~\ref{weighted10}.
In the second case sum over \(W\) first. The remaining primes cost
\(O((Y/R(W))\Lambda(Y)^A)\) apart from exponential weights on
\(W\). Partial summation with exponent \((r-1)s\le1\) finishes
the proof. The smallest weight on a failed prime gives the claimed
\(\beta\), since omitted factors have bounded product.
\end{proof}

We next remove the height restriction. On a fixed geometric model all twists share a bounded set of small-height points after identification. Large points can be separated by angle in the Mordell--Weil space of the individual twist. To track the class group exponents we need the exponential rate of this packing bound.

\begin{lemma}[Spherical bound on a fixed twist family]\label{gap13}
Let \(C/F\) be a fixed smooth projective geometrically connected
curve of genus \(g\ge2\). Write
\[
 x_g=\tfrac12((1-1/g)^{-1/2}-1),\qquad
 b_g=(1+x_g)^{1+x_g}/x_g^{x_g}.
\]
For any \(b>b_g\) and all \(F\)-twists \(C'\) of \(C\),
\[
 \# C'(F)\ll_{C,F,b} b^{\operatorname{rank}\operatorname{Jac}(C')(F)} .
\]
\end{lemma}
\begin{proof}
We spell out the dependence on rank in this application of the
classical gap method. Compare Silverman's fixed-curve bound with
base seven \cite{silv13}. Fix a tricanonical embedding of \(C\).
For a geometric isomorphism \(\varphi:C'_{\overline F}\to C_{\overline F}\),
every conjugate is of the form \(\gamma\circ\varphi\) with
\(\gamma\in\operatorname{Aut}(C_{\overline F})\). The automorphism group is finite since \(g\ge2\). The stabilizer of \(\varphi\) therefore cuts out a field \(L_\varphi/F\) with
\[
 [L_\varphi:F]\le\#\operatorname{Aut}(C_{\overline F}),\qquad
 \varphi(C'(F))\subseteq C(L_\varphi).
\] Points of bounded tricanonical height
on this fixed model in all these fields together form a finite
set by Northcott.

Write \(J'=\operatorname{Jac}(C')\), \(J=\operatorname{Jac}(C)\), and let \(K_{C'}\) and \(K_C\) denote the canonical divisor classes. The associated vectors satisfy
\[
 v_P=\frac{[(2g-2)P-K_{C'}]}{2g-2}\in J'(F)\otimes_\Z\R,\qquad
 \varphi_*v_P=\frac{[(2g-2)\varphi(P)-K_C]}{2g-2}.
\]
Isomorphisms preserve the canonical class and the principal polarization. In particular the N\'eron--Tate inner products of these vectors, given by
\[
 \langle v_P,v_Q\rangle
 =\tfrac12\big(\widehat h(v_P+v_Q)-\widehat h(v_P)-\widehat h(v_Q)\big),
\]
are preserved under \(\varphi_*\). Here \(\widehat h\) denotes the corresponding quadratic form. The vectors on the fixed model thus lie in a subspace of dimension \(h=\operatorname{rank}J'(F)\), even if \(J(L_\varphi)\) has larger rank.
Zero vectors have bounded height since the map to the Jacobian
before division is nonconstant and pulls an ample bundle back
to one of positive degree.

Let \(h_3\) be absolute logarithmic projective height for the chosen tricanonical embedding. For nonzero vectors write
\[
 \cos\theta_{P,Q}=\frac{\langle v_P,v_Q\rangle}{\|v_P\|\,\|v_Q\|}.
\]
Fix \(1/\sqrt g<\alpha<1\). The Mumford and Vojta gap inequalities
in \cite[Theorems 6.2.1 and 6.2.2]{gapalp13} on this fixed model
give \(H>0,\ 1<u<v\) such that two distinct points of heights
at least \(H\) have angle cosine at most \(\alpha\) if the ratio
of larger to smaller logarithmic tricanonical height lies in
\([1,u]\) or \([v,\infty)\). Indeed, in the notation of the quoted bounds take a common constant \(\kappa\ge2\) large enough for both. One may take \(u=1+1/\kappa\), \(v=\kappa\), and \(H\ge\max(1,\kappa h_3(C))\), where \(h_3(C)\) is the fixed projective curve height used there. The estimates apply over \(L_\varphi\) with constants independent of this extension. Enlarge \(H\) to remove zero vectors. Color the intervals
\([Hu^j,Hu^{j+1})\), \(j\ge0\), by \(j\) modulo a fixed integer
\(m\) with \(u^{m-1}\ge v\). Two heights in the same interval have ratio at most \(u\). Heights in distinct intervals of one color have ratio at least \(u^{m-1}\ge v\). In either case \(\cos\theta_{P,Q}\le\alpha<1\), so the unit vectors \(v_P/\|v_P\|\) are distinct and form a spherical code.

For \(x=((1-\alpha^2)^{-1/2}-1)/2\), the Kabatiansky--Levenshtein
bound \cite[Theorem 6.2.3]{gapalp13} gives logarithmic size at most
\(h((1+x)\log(1+x)-x\log x+o(1))\) as \(h\to\infty\).
Take \(\alpha\) close enough to \(1/\sqrt g\) for this rate
to be strictly below \(\log b\). Absorb the finitely many
smaller dimensions by packing disjoint open balls of radius \(\rho=\sqrt{(1-\alpha)/2}\) around these unit vectors. They lie in the ball of radius \(1+\rho\), so there are at most \(((1+\rho)/\rho)^h\) of them. For \(h=0\) all vectors vanish and the bounded-height argument suffices. Sum over the fixed
number of colors and restore the bounded-height points.
\end{proof}

We need the coefficient of the logarithm of each class group size in the rank estimate. A quadratic restriction for each constituent separately retains that coefficient and avoids charging both other edges for the same character.

\begin{proof}[Proof of Theorem~\ref{small13}]\hypertarget{proof.small13}{}
Recall \(S_0=V\cup T\). Write \(H^1_{S_0}(F,-)\) for first continuous cohomology of the Galois group of the maximal extension unramified outside \(S_0\) and the infinite places. Let \(\chi\) be the mod-three cyclotomic character. For a character \(\eta\) of order dividing two on this group, \(\mathbf F_3(\eta)\) denotes the one-dimensional module on which the group acts through \(\eta\). Write \(W_\eta\) for its ramified finite places outside \(V\). We claim that
\[
 \dim_{\mathbf F_3}H^1_{S_0}(F,\mathbf F_3(\eta))
 \le C(1+|T|)+\log_3G(W_\eta).
\]
Let \(L_\eta\) be the field cut out by \(\eta\chi^{-1}\). The degree divides two, so corestriction composed with restriction is invertible on \(\mathbf F_3\)-cohomology. Over \(L_\eta\) our module is \(\mu_3\). By inflation to the absolute Galois group and by Kummer theory we therefore have an injection
\[
 H^1_{S_0}(F,\mathbf F_3(\eta))
 \hookrightarrow
 \big\{[u]\in L_\eta^\times/L_\eta^{\times3}:
             \operatorname{ord}_w(u)\in3\Z\text{ for all } w\nmid S_0\big\}.
\]
Here \(w\nmid S_0\) means that the place below \(w\) does not belong to \(S_0\). Indeed, the restriction of an unramified class to inertia vanishes, so \(u\) has a cube root over the maximal unramified extension at \(w\). Its valuation is integral there. The initial valuation count of this subsection now bounds the cardinality on the right by \(C^{1+|T|}|\operatorname{Cl}(L_\eta)[3]|\). Since \(\chi\) is unramified outside \(V\), the
single quadratic field, if needed, has precisely the required
ramification support. This keeps coefficient one on the logarithm.
The same estimate applies to \(\chi\eta^{-1}\) with the same support. In the trivial-extension case the fixed class group of \(F\) is absorbed into the first term.

For each edge the genus-two curves in Lemma~\ref{twists10}
are twists of a fixed curve over \(F\) by the geometric identification
of Proposition~\ref{mordell11}. The same is true for the second
signature. Equivalently one may select any one occurring model
in each nonempty family as the reference curve. Thus
Lemma~\ref{gap13} bounds the number of points on each by
\(C b^{\operatorname{rank}J(F)}\), with \(b=3^\ell>b_2\).
We use only the algebraic identification from the proposition.

For a chosen edge \(e\) in the first signature use the two characters
of \(W_0\) and their cyclotomic duals in Lemma~\ref{twists10}.
Write \(\eta_f,\eta_g\) for the two branch characters of the other edges \(f,g\). Each of them occurs once, together with its cyclotomic dual, in the filtration of \(J[3]\), counting multiplicities. For an exact sequence of modules \(0\to M_1\to M\to M_2\to0\), the long cohomology sequence bounds \(\dim H^1(M)\) by \(\dim H^1(M_1)+\dim H^1(M_2)\). Thus the Kummer injection in Lemma~\ref{twists10} gives
\[
 \begin{aligned}
 \operatorname{rank}J(F)
 &\le \dim_{\mathbf F_3}J(F)/3J(F)\\
 &\le \sum_{i\in\{f,g\}}
  \big(\dim H^1_{S_0}(F,\mathbf F_3(\eta_i))
     +\dim H^1_{S_0}(F,\mathbf F_3(\chi\eta_i^{-1}))\big)\\
 &\le C(1+|T|)+2\log_3(G_fG_g).
 \end{aligned}
\] Multiplying the point bound by
the twist count gives \(C^{1+|T|}G_e(G_fG_g)^{2\ell}\).
Writing \(E\) for the three edges, the geometric mean contributes
\[
 \left(\prod_{e\in E}\left(G_e\prod_{f\in E\setminus\{e\}}G_f^{2\ell}\right)\right)^{1/3}
 =\prod_{e\in E}G_e^{(1+4\ell)/3}.
\] The same Cauchy--Schwarz bound
as above now requires \(2(1+4\ell)s/3\le1\).

For the second signature return to the single genus-two equation
over \(F\) in Lemma~\ref{twists10}. On the \(x\)-line its four
branches are \(\pm a,\pm a\lambda_0\), where \(a^2=1/A\) and
\(\lambda_0^2=\lambda\). The subspace of \(J[3]\) spanned by
differences of the ramification points is the augmentation space
on the four points modulo the relation \((1,1,-1,-1)\).
Indeed a function with such a supported divisor is a cubic deck
eigenfunction over the algebraic closure, so its orders modulo
three are multiples of that vector. The two vectors \((1,-1,0,0)\) and \((0,0,1,-1)\) are independent modulo that relation, as one sees by adding the first two entries. They give the characters of \(a\) and \(a\lambda_0\).
As in Lemma~\ref{twists10}, the square of the deck difference
is minus three times the generator and the quotient is the
cyclotomic dual. Locally off \(S_0\) rescale \(x\) to make \(A\) a
unit and rescale the cubic variable to make the representative
a unit. The four distinct sections after unramified base change
give smooth reduction by normalization since two, three,
\(\lambda\) and \(\lambda-1\) are units. Hence the Kummer image
is unramified there. All four constituents have ramification set
\(W=U_0\cup U_\infty\) off \(V\), allowing trivial characters
when \(W\) is empty.
The four bounds now yield
\[
 \operatorname{rank}J(F)\le C(1+|T|)+4\log_3G(W),\qquad
 (3^\ell)^{\operatorname{rank}J(F)}
 \le 3^{C\ell(1+|T|)}G(W)^{4\ell}.
\]
There are at most \(C^{1+|T|}\) twists. Enlarging \(C\) absorbs the first factor, so the point bound per pattern is \(C^{1+|T|}G(W)^{4\ell}\). The weighted average applies for
\(4\ell s\le1\). The summation over patterns and unused primes
is the one already proved, without an endpoint height factor.
\end{proof}

\paragraph{Transfer of stronger class group averages.}
Suppose that for quadratic extensions of the fixed field, ordered
by the norm of their relative discriminant up to \(X\), the sum
of the \(q\)-th powers of the sizes of their 3-torsion subgroups
is \(O(X\Lambda(X)^A)\), with \(q>1\). Then every occurrence of
the constraint that the exponent of \(G\) be at most one in the
last two moment proofs may be replaced by the constraint that it be
strictly less than \(q\). Indeed, for \(R(W)\le X\) the discriminant
norm is \(O_{F,V}(X)\). Sum the maximum to power \(q\) by bounding
it by one plus the sum over its fields. Each field occurs once.
For \(0<t<q\) and fixed \(L_0\ge1\), H\"older's inequality gives, with all sums over \(W\) disjoint from \(V\) and satisfying \(R(W)\le X\),
\[
 \sum_W L_0^{|W|}G(W)^t
 \le \left(\sum_W G(W)^q\right)^{t/q}
     \left(\sum_W (L_0^{q/(q-t)})^{|W|}\right)^{1-t/q}
 \ll X\Lambda(X)^{A'} .
\]
The second sum is the weighted squarefree Euler product estimate, and \(A'\) depends on the fixed field, \(V,L_0,t,q\) and the given exponent \(A\). This proves the required analogue of
Lemma~\ref{weighted10}. In particular, over \(\Q\) the second
moment announced in \cite{pg13} gives, as a separate implication,
\(s<3/r\) in the first signature and \((r-1)s<2\) in the second
for Theorem~\ref{two13}. This would include the first moment up
to exponent six for the first signature. Even the imaginary
quadratic input suffices, since Scholz reflection \cite{sch13}
bounds the 3-rank for \(\Q(\sqrt m)\), \(m>1\) squarefree,
by that for \(\Q(\sqrt{-3m})\), with an injective change of
square class and bounded discriminant ratio. We do not rely on
this recent input in the numbered results. We make no assertion
at the new endpoints or of the same second moment over arbitrary
number fields.

\begin{example}[The triangle exponent for abstract conductor data]\label{triangle11}
Over \(\Q\), there is a function \(G_0(W)\ge1\) satisfying the weighted bound of Lemma~\ref{weighted10} for every fixed \(L_0\), but for every \(s>3/2\) the sum
\[
 \sum_{\substack{U_1,U_2,U_3\ {\rm disjoint\ outside}\ V\\
                    \prod_i R(U_i)\le Y}}
   \left(\min_{i<j}G_0(U_i\cup U_j)\right)^s
\]
exceeds \(Y(\log Y)^A\) along a sequence for every fixed \(A\). Here each \(U_i\) is taken disjoint from \(V\).
\end{example}
\begin{proof}
For each sufficiently large \(k\), choose three different primes in \([2^k,2^{k+1})\), possible by the prime number theorem. Give each of the three two-element subsets value \(2^{2k}\), and all remaining sets value one. The excess weighted sum up to product \(Y\) is at most \(3L_0^2\sum_{2^{2k}\le Y}2^{2k}=O_{L_0}(Y)\). The constant part satisfies the weighted bound by the Euler product. Taking the three singleton sets at scale \(k\) and \(Y=2^{3(k+1)}\) gives a summand \(2^{2ks}\). This proves the claim. The example imposes no class field constraints, so it gives no counterexample for actual quadratic extensions.
\end{proof}

\section{Counting on separated ranges of height}\label{scaleproof14}
For the full count we had to separate pairs at widely different heights, which required the Vojta gap. Restricting the logarithmic height to a doubling interval lets us work with the sharper Mumford angle for comparable heights. The interval itself may move with the support. The key is to compare its endpoints with tricanonical height by constants that are uniform over the twists.

\begin{lemma}[The short range on a fixed curve]\label{localgap14}
Use the twists and the fixed tricanonical height \(h_3\) of the
proof of Lemma~\ref{gap13}, evaluated after identifying each twist
with the fixed curve. Let \(\pi\) be one of finitely many fixed
nonconstant morphisms from the geometric model to the projective
line. Put \(L_\pi=1+d_F h\circ\pi\) for absolute logarithmic
height \(h\). On a twist of Jacobian rank \(r'\), the number of
\(F\)-points whose \(L_\pi\) belongs to a union of \(m\) intervals
\([a,2a]\) with \(a\ge1\) is
\[
 O_\sigma\big((1+m)3^{\sigma r'}\big)\qquad(\sigma>\sigma_g).
\]
The constant may depend on the fixed model, field and maps.
\end{lemma}
\begin{proof}
The line bundles of the embedding and of \(\pi^*\mathcal O(1)\)
both have positive degree. Each, raised to a sufficiently large
fixed power and tensored with the inverse of the other, has positive
degree and hence a basepoint-free positive power. Its height is
bounded below by functoriality of projective height. By additivity
up to bounded error this gives
\(c_1 L_\pi\le1+h_3\le c_2 L_\pi\) with fixed positive constants.
The maps and models are fixed over a finite extension, so these
comparisons hold on geometric points.

Choose \(\alpha>1/g\) sufficiently close to \(1/g\) that the
code rate for \(x=((1-\alpha^2)^{-1/2}-1)/2\) in the proof of
Lemma~\ref{gap13} is strictly less than \(\sigma\log3\).
Use only the Mumford gap \cite[Theorem 6.2.1]{gapalp13}.
There exist \(H\ge1\) and \(u>1\) such that the angle
cosine is at most \(\alpha\) for distinct points above \(H\) in
tricanonical logarithmic height with height ratio at most \(u\).
Increase \(H\) to eliminate zero vectors as before. Below it,
Northcott gives a uniform finite bound by the same bounded degree
argument. Above it, the ratio of any two \(h_3\)'s in one interval
of \(L_\pi\) is at most \(4c_2/c_1\). Thus that interval meets
at most \(2+\lceil\log(4c_2/c_1)/\log u\rceil\) of the bins
\([Hu^j,Hu^{j+1})\), \(j\ge0\). In each bin the vectors in the
rank \(r'\) space form a spherical code after normalization. Apply
\cite[Theorem 6.2.3]{gapalp13} and the finite-dimensional argument
of Lemma~\ref{gap13}. This costs \(O_\sigma(3^{\sigma r'})\)
per bin, independently of its position. Sum over the bins.
\end{proof}

We apply this estimate on the fixed models, keeping the maps to the original parameter line explicit. This ensures that maximizing over intervals does not introduce a factor depending on their location.

\begin{proof}[Proof of Theorem~\ref{scale14}]\hypertarget{proof.scale14}{}
On the models of Proposition~\ref{mordell11} the maps to the
normalized parameter \(t\) are exactly \(\lambda X^2\) and
\(X^2\), respectively. Compose with the inverse normalizations
of the marks. These are finitely many fixed nonconstant maps,
including the three choices of edge. In particular the height
comparison does not absorb any height of the twisting parameters.

Choose \(\sigma>\sigma_2\) so close that the asserted strict
inequality on \(s\) still holds with \(\sigma\). For one pattern
and any choice of intervals, Lemma~\ref{localgap14} and the rank
estimates in Theorem~\ref{small13} bound the count in the first
signature for each edge \(e\) by
\[
 C^{1+|T|}\Lambda(R(T))^{B_2}G_e(G_f G_g)^{2\sigma}.
\]
Indeed the first factor in class numbers counts covers and the
other two come from the rank of each Jacobian. The intervals may
even be chosen separately on each cover in this upper estimate.
Take the geometric mean over edges. Each edge has exponent
\(s(1+4\sigma)/3\) after taking the power \(s\). The same
Cauchy--Schwarz summation as in Theorem~\ref{small13} applies since
twice this exponent is less than one. In the second signature the
same argument gives \(G(W)^{4\sigma s}\), of exponent less than
one. The interval factor costs at most
\(\Lambda(Y)^{s B_2}\) up to constants. The estimates are independent
of the maximizing choices, so the maximum is inside the stated sum.
Finally \(T(P)\subseteq T\) implies \(R(T(P))\le R(T)\).
The last range is covered by at most
\(1+C_1\Lambda(R(T))^{C_2}/\log2\) doubling intervals starting at
one. Adjust \(B_1,B_2\) to conclude.
\end{proof}

The full count adds the contributions of all height intervals, while the maximal count controls the largest one. Sequence norms interpolate between these two statistics and retain information about every interval.

\begin{corollary}[All scales with a summability exponent]\label{interp14}
For \(j\ge0\) let \(a_j(T)\) count the points in
\(N_{\mathbf d}(T)\) with \(2^j\le L(P)<2^{j+1}\).
Given \(1\le u\le\infty\), put
\(\delta_u=\sigma_2+(\ell_*-\sigma_2)/u\), with \(1/\infty=0\).
Theorem~\ref{scale14} holds with the sequence norm
\(\|(a_j(T))_{j\ge0}\|_u\) in place of \(M(T)\)
and \(\delta_u\) in place of \(\sigma_2\).
In particular the half moment of the Euclidean norm holds for
both signatures with all heights included.
\end{corollary}
\begin{proof}
For a nonnegative sequence,
\(\|a\|_u\le\|a\|_1^{1/u}\|a\|_\infty^{1-1/u}\),
by bounding each \(a_j^{u-1}\) by its maximum. The two norms
on the right are bounded by the full count and the maximum for
one interval. Let \(s_1,s_\infty\) approach the respective upper
limits from below in Theorems~\ref{small13} and~\ref{scale14}.
For \(1<u<\infty\) use H\"older on the support sum with reciprocal
exponents \(s/(us_1)\), \(s(1-1/u)/s_\infty\) and the remainder
applied to the constant one. To see that the remainder is positive, write
\[
 \Phi_1(x)=\frac{2(1+4x)}{3},\qquad
 \Phi_2(x)=4x.
\]
For signature \(i\), the sum of the first two reciprocal exponents tends to
\[
 s\left(\frac{\Phi_i(\ell_*)}{u}
   +\left(1-\frac1u\right)\Phi_i(\sigma_2)\right)
 =s\Phi_i(\delta_u)<1.
\]
Hence we can choose both orders strictly below their limits. There are \(O(Y)\)
supports, by counting ideals. This gives the claimed bound.
The endpoints follow directly. For \(u=2\) we have
\(\delta_u<0.379\), giving the last assertion.
\end{proof}

\paragraph{Effect of higher moments of class group torsion.}
Under the \(q\)-moment hypothesis in the paragraph following
the proof of Theorem~\ref{small13}, both strict upper limits of
Corollary~\ref{interp14} and Theorem~\ref{scale14} can be
multiplied by \(q\). Indeed one uses \(2s(1+4\sigma)/3<q\)
or \(4s\sigma<q\) in the same weighted summations, and then
interpolates. In particular the second moment input from
\cite{pg13} over \(\Q\), taken separately, would imply first
moments on the moving intervals in both signatures. It would
also suffice for the norm of all the bins for any
\(u>(\ell_*-\sigma_2)/(1/2-\sigma_2)\), since this makes
\(\delta_u<1/2\) and hence \(1+4\delta_u<3\) and
\(4\delta_u<2\). The unweighted total corresponds to \(u=1\),
which is covered by the sharper estimate below.

\subsection{The spherical rate and the unweighted total}\label{capproof15}
The direct spherical bound in Lemma~\ref{gap13} gives a genus-two rate just above \(1/2\) in base three. A narrow band around a suitable latitude improves this rate. Projecting the band to the equator strengthens the angular separation, at the cost of the reciprocal of its spherical measure. Both terms enter the definition of \(B(a)\). For the corresponding cap inequality and spherical code bound see Sardari and Zargar \cite[Section 1]{capref15}.
For \(h\ge1\) let \(A_h(a)\) be the largest number of unit
vectors in \(\R^h\) with pairwise scalar products at most \(a\)
for distinct vectors.

\begin{lemma}[A latitude band]\label{band15}
For \(0<a<1\) and every \(b>B(a)\) there is
\(a<\alpha<1\) such that \(A_h(\alpha)\ll_{a,b}3^{bh}\)
for all \(h\ge1\).
\end{lemma}
\begin{proof}
Choose \(0<t<a\) making the expression inside the infimum
less than \(b\log 3\), using continuity if necessary. Fix
\(\alpha>a\) sufficiently close that the strict inequality
persists with \(a\) replaced by \(\alpha\). Put
\(z_0=((\alpha-t)/(1-t))^{1/2}\). For a uniform pole \(e\)
on the unit sphere keep vectors with \(z=\langle v,e\rangle\)
in \([z_0,z_0+\delta]\), where \(0<\delta<1-z_0\).
For \(h\ge3\) the coordinate density is proportional to
\((1-z^2)^{(h-3)/2}\) by slicing the sphere. Its normalizing
integral is at most two. Some pole therefore retains at least
\[
 \tfrac12\delta(1-(z_0+\delta)^2)^{(h-3)/2} A_h(\alpha)
\]
vectors from a maximal code. Project to the equator by
\(v\mapsto(v-ze)/\sqrt{1-z^2}\). Two images have scalar product
at most
\[
 \frac{\alpha-zz'}{\sqrt{1-z^2}\sqrt{1-(z')^2}}.
\]
At \(z=z'=z_0\) this is \(t\). Given \(0<\eta<1-t\),
take \(\delta\) small enough to keep the bound below \(t+\eta\).
The projection is injective on the retained set since equal
images have product one. Its size is at most \(A_{h-1}(t+\eta)\).
Using \cite[Theorem 6.2.3]{gapalp13} first with \(\eta,\delta\)
fixed gives
\[
 \limsup_{h\to\infty} h^{-1}\log A_h(\alpha)
 \le K(t+\eta)-\tfrac12\log(1-(z_0+\delta)^2).
\]
Let \(\delta\) decrease to zero, then \(\eta\) to zero. Since
\(1-z_0^2=(1-\alpha)/(1-t)\), the right side tends to a value
strictly below \(b\log 3\). Compact packing absorbs the remaining
finitely many dimensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cap15}]\hypertarget{proof.cap15}{}
First take \(t=5/13\), for which \(x(t)=1/24\). We have
\(1/\sqrt2<177/250\). Using the larger argument in the cap
cost, the sufficient strict inequality after multiplying by
24 and exponentiating is
\[
 25^{25}\,2000^{12}<24^{24}\,(13\cdot73)^{12}\,3^{12}.
\]
Indeed \(K(5/13)=(25\log25-24\log24)/24\) and
\[
 \frac{1-5/13}{1-177/250}=\frac{2000}{13\cdot73}.
\]
The integer comparison therefore proves \(b_*<1/2\). For the more precise
admissible orders, substitution of \(9/20\) gives a cost
divided by \(\log 3\) less than \(0.496369\). For instance
bracket the square roots by adjacent multiples of \(10^{-12}\)
by squaring. Evaluate logarithms at the enclosing endpoints
using \(w=(x-1)/(x+1)\) for an argument \(x>0\). The sum
\(2\sum_{i=0}^{399} w^{2i+1}/(2i+1)\) has error at most
\(2|w|^{801}/(801(1-w^2))\) by the geometric series.
Since \(d((1+x)\log(1+x)-x\log x)/dx=\log((1+x)/x)>0\), we can use the upper square-root endpoint in \(x\) as well as in the cap cost. The rational enclosure in \texttt{cross15.py} gives an upper bound \(b_0=496369/10^6\). With this value,
\[
 2\left(\frac{5024}{10^4}\right)(1+4b_0)<3,
 \qquad
 4\left(\frac{5036}{10^4}\right)b_0<1.
\]
These strict inequalities justify both stated decimal moment orders.

Choose \(b>b_*\) sufficiently close to preserve the asserted
strict inequality on \(s\). Use Lemma~\ref{band15} with
\(a=1/\sqrt2\) in the proof of Lemma~\ref{gap13}. The choice
of \(\alpha\) is made before the heights and the finite coloring
are fixed. Thus every twist of each of the finitely many models
there contributes at most a constant times \(3^{b\,\operatorname{rank}J(F)}\).
This estimate concerns the whole curve, with a constant independent
of the twist. In the moving interval case use \(a=1/2\) instead
in Lemma~\ref{localgap14} and take \(b>B(1/2)\). The number of
intervals costs only a power of \(\Lambda(Y)\).

For the first signature each edge gives
\(C^{1+|T|}G_e(G_f G_g)^{2b}\) up to this possible logarithmic
factor by the rank estimate in the proof of Theorem~\ref{small13}.
Their geometric mean raised to \(s\) charges each edge exponent
\(s(1+4b)/3\). Cauchy--Schwarz in the two variables meeting
each edge requires \(2s(1+4b)/3<q\). The other signature costs
\(G(W)^{4bs}\) and requires \(4bs<q\). These are exactly the
inequalities arranged above. Use Lemma~\ref{weighted10} at
\(q=1\), and its H\"older extension following the proof of
Theorem~\ref{small13} when \(q>1\). For \(s>1\) the sum over
patterns before taking powers costs at most the number of
patterns to power \(s-1\) by convexity. There are at most
a fixed exponential in \(1+|T|\), already allowed in the
weighted summations. For \(s\le1\) use subadditivity.
Additional conditions only decrease the counts.
\end{proof}

Thus Theorem~\ref{maximal9} also applies with the new unconditional
orders as \(\delta\), taking \(A=A_\delta\) and then a sufficiently
large logarithmic weight. The separate second moment proposed in
\cite{pg13} would imply the ordinary first moments over \(\Q\)
via the reflection argument above. The theorem does not assume
that announcement for its unconditional part.

\section{Progressions, omissions and the boundary}\label{sparsesection}
We fix a progression and vary the positions of the marks. Translating a tuple of indices makes one position zero, saving a power of the progression length. The cost comes from primes at which two of the marks coincide. Averaging over the translated patterns keeps this cost within a fixed power of a logarithm.

\begin{proof}[Proof of Corollary~\ref{sparse}]\hypertarget{proof.sparse}{}
Write \(I\) for the indices being counted. For each \(k\)-element subset of \(I\) subtract its least element \(j\), giving a pattern \(0=u_1<\cdots<u_k\le M\). At fixed pattern all such \(j\) give distinct parameters \([a_0+jb_0:b_0]\), and the forms \(x+u_i y\) have orders divisible by \(d\) off \(U\). Their collision primes divide \(\prod_{i<l}(u_l-u_i)\). Since \(k(1-1/d)>2\), Theorem~\ref{markmain} gives
\[
 \binom hk\le C^{1+|U|}\sum_{0=u_1<\cdots<u_k\le M}
 \prod_{i<l} C^{\omega(u_l-u_i)},
\]
where \(\omega\) counts distinct prime divisors. Indeed,
\[
 \gcd(a_0+jb_0,b_0)=1,\qquad
 (a_0+jb_0)+u_i b_0=a_0+(j+u_i)b_0 .
\]
These are primitive evaluations, and the determinant of the parameters indexed by \(j,j'\) is \((j-j')b_0^2\), proving injectivity. Put \(r=\binom{k}{2}\). For a specified pair and positive difference \(m\), there are at most \(M^{k-2}\) patterns with that difference. For a pair involving position zero, its difference fixes the other entry. Otherwise one of the two entries is free and the other forced. For the set \(\mathcal U\) of patterns and \(F_{il}(u)=C^{\omega(u_l-u_i)}\), H\"older's inequality gives
\[
 \sum_{u\in\mathcal U}\prod_{i<l} F_{il}(u)
 \le\prod_{i<l}\left(\sum_{u\in\mathcal U}F_{il}(u)^r\right)^{1/r}.
\]
Each inner sum before taking the \(r\)-th root is bounded by
\[
 M^{k-2}\sum_{m\le M} C^{r\omega(m)}
 \ll M^{k-1}(1+\log M)^{\lceil C^r\rceil}.
\]
Indeed \(C^{r\omega(m)}\) is bounded by the number of ordered factorizations of \(m\) into \(\lceil C^r\rceil\) positive factors, as each prime power can be assigned to one factor. With \(q=\lceil C^r\rceil\), \(d_q\) the ordered \(q\)-fold divisor function and \(\sigma=1+1/\Lambda(M)\),
\[
 \sum_{m\le M} C^{r\omega(m)}
 \le M^\sigma\sum_{m\ge1}d_q(m)m^{-\sigma}
 =M^\sigma\zeta(\sigma)^q
 \le eM(1+\Lambda(M))^q .
\] For \(h\ge k\), use \(\binom hk\ge(h/k)^k\). Enlarging the constant covers smaller \(h\).

For the second assertion take subsets of \(k-1\) indices and add the mark \(y=0\). Its order at the parameter is the order of \(b_0\), and its determinant with each \(x+u_i y\) is a unit. Thus there are again \(k\) marks for Theorem~\ref{markmain}. The pattern sum now has \(k-2\) free indices and \(\binom{k-1}2\) differences. Taking \(k-1\) in the pattern count, with H\"older exponent one allowed, yields
\[
 (h/(k-1))^{k-1}\le\binom h{k-1}
 \ll C^{1+|U|} M^{k-2}\Lambda(M)^{\lceil C^{\binom{k-1}2}\rceil}
 \quad(h\ge k-1).
\]
Taking the \((k-1)\)-st root proves the assertion. Increasing the constant covers smaller \(h\).
\end{proof}
\subsection{Omitting arbitrary positions}
The preceding argument counts indices at a fixed parameter. One may instead count parameters for which enough marks survive a support test.

\begin{corollary}[Permitted omissions]\label{markomit}
Let \(d=p^a>1\) be a prime power and \(k=5,4,3\) according as \(d=2,\ d=3,\ d\ge4\). Fix \(s\) distinct marks over \(F\) and \(k\le h\le s\). Count parameters over \(F\) off the marks for which some \(h\) marks can be retained with the product of the norms of all \(d\)-divisibility failures outside \(S\) on these marks at most \(Y\ge1\). Write \(\Delta\) for all collision primes of the \(s\) marks. The count is at most
\[
 C^{1+|S\cup\Delta|}\frac{\binom{s}{k}}{\binom{h}{k}}
 Y^{k/h}(1+\log Y)^{A+1}
\]
with \(C,A\) depending only on \(F,p\). In particular for a fixed list of rational marks at order two the exponent of \(Y\) is \(5/h\).
\end{corollary}
\begin{proof}
Ignore the primes of \(\Delta\) as well. For each counted parameter take a retained set \(H\) of size \(h\), and write \(R_J(P)\) for the product restricted to a \(k\)-element subset \(J\subseteq H\). No remaining prime meets two marks. Every failure in \(H\) occurs in exactly \(\binom{h-1}{k-1}\) such products. Writing \(R_H(P)\) for the reduced cost of the retained set, we have
\[
 \prod_{\substack{J\subseteq H\\ |J|=k}} R_J(P)
 = R_H(P)^{\binom{h-1}{k-1}},\qquad
 \frac{\binom{h-1}{k-1}}{\binom hk}=\frac kh.
\]
The arithmetic-geometric mean inequality on the reciprocals gives
\[
 \sum_{J\subseteq H,\ |J|=k}\frac1{R_J(P)}
 \ge\binom hk\,Y^{-k/h}.
\]
For a fixed \(J\), Theorem~\ref{markmain} and partial summation bound the sum of \(1/R_J(P)\) over all \(P\) with \(R_J(P)\le Y\) by
\[
 C^{1+|S\cup\Delta|}\left((1+\log Y)^A+
 \int_1^Y(1+\log t)^A\frac{dt}{t}\right).
\]
Sum over the \(\binom sk\) choices of \(J\) and enlarge \(C\) to absorb the numerical factor. The retained set can depend on \(P\).
\end{proof}

The proof needs a hyperbolic sublist after the omissions. At equality the covering curve may have genus one, and a single point of infinite order can invalidate every bound at fixed support. A local valuation detects this phenomenon in the following example.

\begin{example}[At the threshold]\label{fourcounter}
For four marks with order two the strict weight inequality in Theorem~\ref{markmain} cannot in general be removed. Take the marks \(-1,0,1,\infty\) over \(\Q\) and omit \(2,3\). The curve
\[
 6y^2=t(t-1)(t+1)
\]
gives even orders at the four marks. In fact at an odd prime away from three, with \(t\) integral, at most one factor has positive valuation. At a pole the product has valuation three times that of \(t\). This proves the assertion away from the marks. With \(X=6t,\ Y=36y\) the equation becomes \(Y^2=X^3-36X\), with point \((12,36)\). The tangent slope at \((12,36)\) is \((3\cdot12^2-36)/(2\cdot36)=11/2\), so the double has \(X=(11/2)^2-24=25/4\). Whenever \(v_2(X)<0\), the duplication formula
\[
 X(2P)=\frac{(X^2+36)^2}{4X(X^2-36)}
\]
gives \(v_2(X(2P))=v_2(X)-2\). Both \(X^2+36\) and \(X^2-36\) have valuation \(2v_2(X)\). The numerator has valuation \(4v_2(X)\) and the denominator has valuation \(2+3v_2(X)\). Thus the \(n\)-th double has \(v_2(X)=-2n\) for \(n\ge1\), so none is a pole or a branch point. Hence successive doubling gives infinitely many distinct parameters with no charged primes. The same example prevents lowering the threshold in Corollary~\ref{markomit} from five retained marks to four in general.
\end{example}

\subsection{Mixed orders and the price of the parity restriction}
In the next application the first three double marks have a fixed parity restriction. The last mark has a lower bound on positive orders and can carry an arbitrary varying exceptional set. For four distinct marks on \(\mathbb P^1(\Q)\) choose primitive integral linear forms \(f_i\) and use primitive coordinates for \(P=[a:b]\) off the marks. Write \(H(P)=\max(|a|,|b|)\) and put \(e_i(\ell)=v_\ell(f_i(a,b))\). Fix a finite set \(S_0\) of primes. For \(k\ge3\) write
\[
 D(P)=\prod_{\substack{\ell\notin S_0\\
 2\nmid e_i(\ell)\ \text{for some }i\le3}}\ell,\qquad
 W_k(P)=\prod_{\substack{\ell\notin S_0\\0<e_4(\ell)<k}}\ell .
\]
In \(D(P)\) the indices are \(1,2,3\). Put \(L_A(Z)=Z(1+\log Z)^A\) for \(Z\ge1\).

\begin{corollary}[Counts for mixed multiplicities]\label{mixparity}
For \(B,Y\ge1\) the following estimates hold for a fixed \(A>0\) and constants depending on the forms, \(S_0\) and \(k\). All counts exclude the marks.
\begin{align*}
 \#\{H(P)\le B,\ D(P)=1,\ W_k(P)\le Y\}
   &\ll L_A(Y B^{1/(k+1)}),\\
 \#\{H(P)\le B,\ \operatorname{lcm}(D(P),W_k(P))\le Y\}
   &\ll L_A(Y B^{1/\nu}),\qquad
 \nu=\min\{j\ge k:4\nmid j\}.
\end{align*}
If \(D(P)=1\) and \(W_k(P)\) is replaced by the product of primes off \(S_0\) with \(k\nmid e_4(\ell)\), the first bound is \(O(L_A(Y))\) with no height restriction.
\end{corollary}
\begin{proof}
Choose a prime power \(d'\mid k\) with \(d'\ge3\), using \(4\) if \(k\) is a power of two. Theorem~\ref{mixfixed} applies to the fixed list \((2,2,2,1)\) and full list \((2,2,2,d')\). To exhibit this particular cover in the case \(D(P)=1\), normalize the three double marks to \(0,1,\infty\). After enlarging \(S_0\) by fixed primes, both \(t\) and \(t-1\) have even valuations away from \(S_0\). They belong to finitely many square classes by factorization over \(\Q\). Thus a fixed number field contains both square roots for every parameter under consideration. Put
\[
 x=\sqrt t+\sqrt{t-1},\qquad
 t=\frac{(x^2+1)^2}{4x^2}.
\]
In fact \((\sqrt t+\sqrt{t-1})(\sqrt t-\sqrt{t-1})=1\), so \(2\sqrt t=x+x^{-1}\). The map \(x\mapsto t\) has degree four and
\[
 \frac{dt}{dx}=\frac{x^4-1}{2x^3},\qquad t-1=\frac{(x^2-1)^2}{4x^2}.
\]
The double poles are \(0,\infty\), and the other critical points lie over \(0\) or \(1\). The fourth mark lifts to four distinct marks on the \(x\)-line since the only branch values are \(0,1,\infty\). Enlarge the fixed field to split that fiber. Apply Theorem~\ref{markmain} there with four orders \(d'\), since \(4(1-1/d')>2\). Outside fixed primes any positive intersection with one lifted mark has order equal to the order at the fourth mark after base change. Indeed the four linear factors have distinct reductions and the map has good reduction there. Thus a \(d'\)-divisibility failure upstairs lies over one downstairs.

For a fixed set \(T\) of rational failure primes the first estimate of Theorem~\ref{markmain} now gives \(C^{1+|T|}\), since the number of places over each such prime is bounded. Sum over rational squarefree products as in that theorem. This gives \(O(L_A(Y))\) without a height cutoff for the stronger condition of divisibility by \(k\). Under the weaker lower-order test every extra failure at a prime not counted in \(W_k(P)\) has order at least \(k+1\), since \(d'\mid k\). Their product is therefore at most \(|f_4(a,b)|^{1/(k+1)}\ll B^{1/(k+1)}\). This proves the first bound.

For the second estimate apply Theorem~\ref{markmain} directly over \(\Q\) with \((2,2,2,4)\). Its sum of weights is \(9/4\). Every extra failure at the fourth mark has order at least \(\nu\). Its prime product is bounded by \(|f_4(a,b)|^{1/\nu}\). This proves the second estimate.
\end{proof}

For \(k=3\) the two powers of \(B\) are \(1/4\) and \(1/3\). A valuation of three at any of the first three marks is still charged in \(D(P)\). This count therefore charges divisibility failures even when the positive order is already admissible for a weak inequality. It leaves open the unrestricted fixed-support problem for weak orders \((2,2,2,3)\).

\subsection{Two signatures with a powerful term}
For positive coprime \(A,C\) and \(J=A+C\) or \(J=|A-C|>0\), the ordered triple \((J,A,C)\) comes from the three forms \(x\pm y,x,y\), up to signs. The signatures \((2,4,6)\) and \((2,5,5)\) occur in Pineda Montoya's weak Campana problem \cite{weakcamp}. The following bounds concern restricted subfamilies. The height argument of \cite[Theorem A]{dessins} treats weak split three-point conditions over \(\Q\) and fixed imaginary quadratic fields using an external spectral inequality. Here the extra divisibility hypotheses permit a counting argument over any fixed number field without that inequality.

Regard \([A:C]\) as the parameter and fix one sign at a time. Let \(W_{\mathbf d}\) be the product of the primes \(\ell\notin S\) for which some entry \(n_i\) of \((J,A,C)\) satisfies \(0<v_\ell(n_i)<d_i\). A large valuation can enter \(R_{\mathbf d}\) without contributing to \(W_{\mathbf d}\).

\begin{corollary}[Fixed parts for two signatures]\label{campmix}
Fix \(S\) and let \(B,Y\ge1\). Suppose every prime order off \(S\) in \((J,A,C)\) is divisible by the corresponding entry of the fixed list in the second column below. Under the additional condition \(R_{\mathbf d}\le Y\), the number of pairs is \(O(L_\alpha(Y))\) for a constant \(\alpha\), without any height cutoff. If instead \(\max(A,C)\le B\) and the product of primes outside \(S\) at which a positive order is below its entry of \(\mathbf d\) is at most \(Y\), the bounds are as follows.
\[
\begin{array}{c|c|c}
 \mathbf d&\mathbf b&\text{count with lower bounds}\\ \hline
 (2,4,6)&(2,4,2)& O(L_\alpha(YB^{1/8}))\\
 (2,5,5)&(1,5,5)& O(L_\alpha(YB^{1/3}))
\end{array}
\]
\end{corollary}
\begin{proof}
For the two rows respectively take \(p=3,2\) in Theorem~\ref{mixfixed}. The decompositions and weights are
\[
 \begin{array}{c|c|c}
 \mathbf b & (p^{a_1},p^{a_2},p^{a_3}) & w(\mathbf d)\\ \hline
 (2,4,2)&(1,1,3)&1/2+3/4+5/6=25/12\\
 (1,5,5)&(2,1,1)&1/2+4/5+4/5=21/10 .
 \end{array}
\]
After deleting the ones, the preliminary lists are a triple and an equal pair. Both qualify for Theorem~\ref{mixfixed}. A positive primitive pair is determined by its projective point. For the first row additional failures occur only in \(C\) at even orders at least six that are indivisible by six, hence at least eight. Their product of primes is at most \(C^{1/8}\). For the second row extra failures occur only at odd orders at least three in \(J\). Their product of primes is at most \(J^{1/3}\le(2B)^{1/3}\). Consequently
\[
 R_{(2,4,6)}\le W_{(2,4,6)}\,C^{1/8},\qquad
 R_{(2,5,5)}\le W_{(2,5,5)}\,J^{1/3}
\]
under the respective preliminary assumptions. Apply the support estimate with these larger arguments and sum over the two choices of sign.
\end{proof}
This gives no exclusion for either unrestricted weak signature. For first moments with an intrinsic height constraint one can remove the fixed part in both examples of \cite{weakcamp}. For the three forms with only lower bounds on positive orders, use the pair calculation after Lemma~\ref{heightcostseven}. Write \(w_i=1-1/d_i\) and \(c=2/\sum_i w_i^{-1}\). The inclusion weights \(c/w_i\) are at most one in both rows. With \(a=2-3c\) and \(j=1\), the criterion in Proposition~\ref{heighttupleseven} is \(c+\beta a<1\). Substitution gives
\[
 \begin{array}{c|c|c|c|c}
 \mathbf d&\sum_i w_i^{-1}&c&a&(1-c)/a\\ \hline
 (2,4,6)&2+4/3+6/5&15/34&23/34&19/23\\
 (2,5,5)&2+5/4+5/4&4/9&2/3&5/6
 \end{array}
\]
and hence the two strict first-moment ranges. For a fixed sign and positive primitive pairs, restrict the series in the first moment to the corresponding projective points. The tuple bound is inherited by any such subset. The height-free assertion of Corollary~\ref{campmix} still requires the stated fixed part.

We may let the preliminary failures vary with the point if their product grows only as a power of the logarithm. This is where the two separate support parameters of Theorem~\ref{markmobile} become useful.

\begin{corollary}[Allowing a small moving product]\label{markpolylog}
For each \(M\ge0\) the following changes are permitted, increasing the logarithmic exponents and constants in terms of \(M\).
\begin{itemize}
\item In the first estimate of Corollary~\ref{mixparity} one can allow \(D(P)\le(1+\log X)^M\) with \(X=Y B^{1/(k+1)}\). In its height-free assertion use the same relaxation with \(X=Y\).
\item In Corollary~\ref{campmix} one can replace the preliminary divisibility requirement by \(R_{\mathbf b}\le(1+\log X)^M\), where \(X\) is the argument of \(L_\alpha\) in the respective bound.
\end{itemize}
\end{corollary}
\begin{proof}
Put \(Z=(1+\log X)^M\). In the first application take \(\mathbf d=(2,2,2,d')\) as in the proof of Corollary~\ref{mixparity}. In all cases \(R_{\mathbf b}\le Z\), and the preceding order arguments applied away from the preliminary failures give \(R_{\mathbf d}\ll ZX\). In particular an order seven in the last entry of \((2,4,6)\) need no longer be excluded: its prime is already charged to the preliminary product. Theorem~\ref{markmobile} gives a bound \(\ll X Z^{1+B'}(1+\log(XZ))^{A'}\) for fixed exponents \(A',B'\), as required.
\end{proof}

\section{Lower bounds on positive orders under a height hypothesis}\label{sec:octic}
A condition on small positive orders alone calls for another argument. We first identify the three exceptional curves in a four-term height estimate. We then bound the number of parameters whose images on a line, conic or rational cubic meet these octics. The geometry is unconditional. The deductions about heights use the hypothesis in Section~\ref{externalSH}.

For a projective tuple \(z=[z_0:z_1:z_2:z_3]\) with nonzero coordinates put
\[
 \nu_{v,i}(z)=\operatorname{ord}_v(z_i)-\min_{0\le j\le3}\operatorname{ord}_v(z_j).
\]
Scaling adds the same number to all four valuations, so \(\nu_{v,i}\) depends only on \(z\). Call \(z\) seven-full outside \(S\) if every \(\nu_{v,i}(z)\) for \(v\notin S\) is zero or at least seven. In the plane \(\sum_i z_i=0\) call a point nondegenerate when no nonempty proper subsum vanishes. A vanishing triple is equivalent to a zero coordinate, and the six pairs give just three complementary partitions.

\subsection{Three explicit octics}\label{octicgeometry}
The exceptional equations come from one parametrization by permutation of the coordinates. We verify both the normalization and the equation, since the uniform progression estimate will need a bound on the coefficients after substitution.

On the smooth projective curve \(E:y^2=x^3+x+2\), with origin \(O\), consider
\[
 \phi(x,y)=[(x^2+3-2y)^2:(x^2+3+2y)^2:-2(x+1)^4:-32].
\]
Write \(u_0,\ldots,u_3\) for the displayed entries and let \(\tau_j\) interchange positions \(1,j\) for \(j=1,2,3\), including the identity when \(j=1\). Set \(C_j=(\tau_j\phi)(E)\). For homogeneous coordinates \(u\) put
\[
 P_u=u_0u_1,\qquad D_u=u_2u_3,\qquad M_u=(u_0-u_1)^2-4D_u
\]
and define
\begin{align*}
 \mathcal O(u)=M_u^4-P_uD_u\big(&5248M_u^2+81920M_u(P_u+D_u)\\
                          &+262144(P_u^2+D_u^2)+192512P_uD_u\big).
\end{align*}

We give the calculation underlying \cite[Lemma 3.1]{companion} for the map of \cite{octgeom}. The discriminant of the Weierstrass model is \(-16(4+27\cdot 2^2)\ne0\), and substitution of \(y^2=x^3+x+2\) gives
\[
 u_0+u_1=2(x^2+3)^2+8(x^3+x+2)=2(x+1)^4+32.
\]
Thus the image lies in the zero-sum plane. The pole orders of \(x,y\) at \(O\) are two and three. The first three entries have pole order eight and the fourth is constant nonzero. As sections of \(\mathcal O_E(8O)\) they have no common zero. On the chart normalized by \(u_3=-32\), the image field contains
\[
 (x+1)^4=-u_2/2,\qquad
 (x^2+3)^2(x^3+x+2)=(u_1-u_0)^2/64 .
\]
The degrees of these polynomials are four and seven. The index of the subfield they generate in \(\overline{\Q}(x)\) divides both degrees by the tower law, hence equals one. Since \(u_1-u_0=8(x^2+3)y\), the function field of the image also contains \(y\). The map is therefore birational. The pullback of a line has degree eight, proving that \(C_1\) is a geometrically irreducible octic with normalization \(E\).

A factorization verifies its equation without expanding a polynomial of degree twenty-eight. Put \(a=(x-1)^2,\ b=x+1,\ q=ab\), and
\[
 T_0=(x^2+7)(x^2+x+2)=5q+a^2+8b^2.
\]
The identity \((x^2+3)^2-4y^2=(x-1)^4\) gives \(P_u=a^4\), while \(D_u=64b^4\) and
\[
 M_u=64\big((x^2+3)^2(x^3+x+2)-4(x+1)^4\big)=64qT_0 .
\]
Since \(P_uD_u=64q^4\), in the function field we obtain
\[
 \frac{\mathcal O(\phi)}{64^4q^4}
  =(T_0^2+9q^2)^2-(10qT_0+P_u+D_u)^2=0 .
\]
Indeed \((T_0-5q)^2=(a^2+8b^2)^2=P_u+D_u+16q^2\), which gives equality of the two expressions being squared. The polynomial identity extends across \(q=0\). At the point \([0:1:1:-2]\) of the plane we find \(\mathcal O=9^4\ne0\). Thus its restriction is a nonzero octic containing the irreducible degree-eight image, and the two plane curves agree, including multiplicity. Applying \(\tau_j\) gives \(\mathcal O(\tau_j u)=0\) for \(C_j\).

\subsection{The external height input}\label{externalSH}
The arithmetic input peculiar to this section is the following assertion, denoted by \textup{(SH)}. It is the statement \texttt{SevenFullHeightBound} in the public edition of \cite{octheight}. Its local test uses a coordinate of minimum additive valuation as denominator. Dividing by that coordinate gives exactly the four orders \(\nu_{v,i}(z)\) above. Its permutations are the three \(\tau_j\). Thus the exceptional equations are precisely those just verified. We retain \textup{(SH)} as an explicit hypothesis throughout this section.

The height bound uses the same Ackermann function as Proposition~\ref{mordell11}.
Write \(h\) for the absolute logarithmic projective height and \(\operatorname{disc}F\) for the absolute field discriminant.

For a degree \(d_F\) number field and \emph{any} finite set \(S\) of finite places, a nondegenerate four-term zero sum seven-full outside \(S\) is on one of \(C_1,C_2,C_3\), or its projective logarithmic height in the normalization of that statement is at most
\[
 \operatorname{ack}(13,28)\sum_{v\in S}\log N v+
 \operatorname{ack}(13,d_F+28)(1+\log|\operatorname{disc}F|).
\]
Over \(\Q\), the convention is the logarithm of the maximum absolute coordinate of a primitive representative. Over a fixed number field any change between relative and absolute height in the displayed estimate is absorbed into the implied constant. The explicit constants below are used only over \(\Q\).

\subsection{Linear configurations with fixed or varying exceptions}\label{linex}
We first fix the four forms and choose a relation among them once and for all. The resulting line has only finitely many intersections with the exceptional octics. This gives a height bound uniform in the exceptional primes, with a constant depending on the forms.

\begin{proposition}[Four linear marks]\label{markprop}
Let \(f_0,\ldots,f_3\) be four pairwise nonproportional binary linear forms over a number field \(F\). Let \(S\) contain the places needed to make the coefficients integral and every pairwise determinant a unit. Suppose that, outside \(S\), the orders of the four values after choosing locally primitive coordinates on \(\mathbb P^1(F)\) are zero or at least \(k_i\), where all \(k_i\ge7\). Assuming \textup{(SH)}, there are only finitely many possible parameters for fixed \(S\). With \(S\) varying, their absolute logarithmic height is
\[
 O_{F,f}\left(1+\sum_{v\in S}\log Nv\right).
\]
In particular this applies to any four retained marks of a longer progression, even with omissions elsewhere.
\end{proposition}
\begin{proof}
The linear map \(F^4\to(F^2)^*\) with columns \(f_i\) has a two-dimensional kernel. No coordinate vanishes identically on the kernel since any two of the remaining columns span. Over the infinite field \(F\) choose a kernel vector \(c\) with all entries nonzero. Discard the fixed finite set of places where a coefficient \(c_i\) is not a unit by adjoining it to \(S\). Write \(L\) for the matrix with rows \(c_i f_i\) in the fixed basis, and obtain a left inverse \(B\) from two independent rows. For the operator norm induced by the local maximum norm, \(\|Lx\|_v\le\|L\|_v\|x\|_v\) and \(\|x\|_v\le\|B\|_v\|Lx\|_v\). All but finitely many local operator norms are at most one. Summing logarithms with the absolute height weights gives \(|h([Lx])-h([x])|\le C_{F,L}\). In particular the map
\[
 [u:v]\longmapsto [c_i f_i(u,v)]_{i=0}^3
\]
embeds the line into the zero-sum plane, has a linear inverse on its image and changes height by a bounded amount. At most one coordinate vanishes modulo a remaining place by the unit determinants. Thus the normalized orders satisfy the required inequalities. Zero coordinates and vanishing pair sums account for at most \(4+3\) parameters by nonproportionality and the zero-sum relation. Each irreducible octic meets the line in at most eight geometric points by B\'ezout. This gives an unconditional bound of \(31\) for the union of these exceptional sets. The heights of the exceptional \(F\)-parameters are bounded by a constant depending only on the chosen line. If \(S_c\) is the fixed set added for the coefficients, the remaining parameters satisfy
\[
 h(P)\le C_{F,L}+
 \operatorname{ack}(13,28)\left(\sum_{v\in S}\log Nv+
                      \sum_{v\in S_c}\log Nv\right)
 +\operatorname{ack}(13,d_F+28)(1+\log|\operatorname{disc}F|).
\]
This is the claimed bound. Northcott's theorem now gives finiteness for fixed \(S\).
\end{proof}

There is also an unconditional geometric interpretation of the exclusion. For any nonconstant morphism from \(\mathbb P^1\) into the zero-sum plane with image not contained in a forbidden line, the image cannot be one of these octics. Otherwise the map factors through the normalization \(E\), contradicting Riemann--Hurwitz. If the morphism has pullback degree \(b\), the three octic inverse images have at most \(24b\) geometric points in total. Under \textup{(SH)} this gives finiteness for normalized seven-full values at fixed support on every such rational curve. These conclusions leave the unrestricted low mixed-order problem open.

\subsection{A quantitative consequence for progressions}
Reading the height estimate in the other direction gives a lower bound for the exceptional prime product of a large primitive pair. Over \(\Q\), take four fixed distinct integer positions \(i\) and primitive coordinates \([a:b]\), so \(f_i=a+ib\). Enlarge the exceptional set by the fixed primes of the differences and of the chosen coefficients. The inverse linear map and the explicit \textup{(SH)} bound in Section~\ref{sec:octic} give
\[
 \log\!\prod_{\ell\in S}\ell\ \ge\
 \frac{\log \max(|a|,|b|)}{\operatorname{ack}(13,28)}-O_{f}(1)
\]
when every positive order of these four nonzero terms is at least seven outside \(S\), using the rational logarithmic height convention. The finitely many exceptional parameters are absorbed in the constant. For variable positions the constant can change. In particular the bound is not a uniform omission-density estimate.

\subsection{A uniform bound with omitted positions}
One can remove the geometric exceptions in Proposition~\ref{markprop} by varying the linear relation. This makes the dependence on the positions explicit. The following estimate concerns the product of exceptional primes. We make no assertion of optimality for the number of exemptions.

\begin{proposition}[Uniformity for arithmetic progressions]\label{markuniform}
Let \(M\ge3\) be an integer and \(I\subset\{0,\ldots,M\}\) have size \(r\ge4\). Let \(a,b\) be coprime integers with every \(a+ib\) for \(i\in I\) nonzero. Put
\[
 Y=\prod_{\ell:\ \exists i\in I,\ 1\le v_\ell(a+ib)\le6}\ell,\qquad
 H=\max(|a|,|b|).
\]
Under \textup{(SH)}, with \(A_0=\operatorname{ack}(13,28)\), \(A_1=\operatorname{ack}(13,29)\), we have
\begin{align*}
 \log H &\le A_0\bigl(W+4\log(31M)\bigr)+A_1+\log(62M^2),\\
 W&=\min\{\log Y,\ (4/r)\log Y+(8M/r)\log M\}.
\end{align*}
Thus under this input a positive retained proportion and \(\log Y=O(r\log M)\) imply a polynomial bound for \(H\).
\end{proposition}
\begin{proof}
First choose any four indices and locally relabel them \(i_0,\ldots,i_3\), with forms \(f_j=a+i_jb\) and \(\Delta_{jk}=i_k-i_j\). A basis of the relation space is
\[
 B=(\Delta_{12},-\Delta_{02},\Delta_{01},0),\qquad
 D=(\Delta_{13},-\Delta_{03},0,\Delta_{01}).
\]
For this fixed parameter the map \([c]\mapsto[c_j f_j]\) embeds the projective relation line into the zero-sum plane since every \(f_j\) is nonzero. No pair sum vanishes identically on this line. Indeed the corresponding functional on the coefficient space has two nonzero entries. If it killed both relations it would be a row combination of the two defining rows \((1)_j,(i_j)_j\). Vanishing in the other two positions forces such a row combination to vanish everywhere. Hence the three pair partitions exclude at most three parameters on the relation line. The three irreducible octics exclude at most \(24\) more.

Among \(c=B+tD\), \(1\le t\le30\), the last two entries are \(\Delta_{01},t\Delta_{01}\), and each of the first two is a nonconstant affine function of \(t\). At most two choices therefore give a zero entry. The \(30\) points on the relation line are distinct because \(B,D\) are independent, and \(2+3+24=29<30\). At least one of the thirty choices therefore avoids all exclusions. For that choice \(0<|c_j|\le31M\). At every prime not dividing the product of the coefficients the minimum valuation of the four entries \(c_j f_j\) is zero. Indeed \(\Delta_{01}=c_2\) is a unit and the coordinates \(a,b\) are primitive. We apply \textup{(SH)} with the primes of the coefficients and the primes of orders one through six in the four selected terms. For \(z_j=c_j f_j\) the pair
\[
 (i_1 c_1 z_0-i_0 c_0 z_1,\ c_0 z_1-c_1 z_0)
\]
equals \(c_0c_1\Delta_{01}(a,b)\), and so represents \([a:b]\). Its coefficients have row sums at most \(62M^2\). Applying this linear inverse to a primitive representative of \([z]\) gives \(\log H\le h([z])+\log(62M^2)\). The coefficient primes cost at most \(4\log(31M)\).

To select the indices, sum the logarithms of the individual bad-prime products over \(I\). A prime \(\ell\mid Y\) cannot divide \(b\), so it occurs in at most \(1+\lfloor M/\ell\rfloor\) terms. The sum is at most
\[
 \log Y+M\sum_{\ell\le M,\ \ell\ {\rm prime}}\frac{\log\ell}{\ell}
 \le \log Y+2M\log M .
\]
The last inequality uses \(M/\ell\le2\lfloor M/\ell\rfloor\) and the prime factorization of \(M!\). Let \(w_i\) be the sum of \(\log\ell\) over the bad primes of the \(i\)-th term. For the set \(J\) of the four smallest \(w_i\), the log cost of their union is at most
\[
 \min\left\{\log Y,\sum_{i\in J}w_i\right\}
 \le\min\left\{\log Y,\frac4r\sum_{i\in I}w_i\right\}
 \le W.
\]
Substitution in \textup{(SH)} and the inverse estimate gives the displayed bound. If \(r\ge cM\) with \(c>0\) fixed and \(\log Y\ll r\log M\), the second term in the minimum gives \(W\ll_c\log M\). Exponentiating proves the polynomial assertion.
\end{proof}

\subsection{Lowering the threshold by taking squares}
There is a second way to use the four-term height estimate. Taking squares of four distinct linear forms forces a relation in dimension three. This retains a rational parametrization while doubling the orders. For \(k=4\) this gives orders at least eight.

\begin{proposition}[The square variant]\label{marksquare}
In Proposition~\ref{markprop}, the same height and finiteness conclusions under \textup{(SH)} hold with every \(k_i\ge4\). There are at most \(48\) geometric parameters meeting the three octics for the map below, at most six giving vanishing pair sums, and at most four with zero coordinates. These geometric bounds are unconditional.

In the notation of Proposition~\ref{markuniform}, redefine \(Y\) by charging just the orders \(1,2,3\), use that \(Y\) in \(W\), and put \(R=M^3(1+M)^2\). Then under \textup{(SH)} one has
\[
 \log H\le\max\left\{22\log 2+8\log R,\
 \frac{A_0(W+6\log M)+A_1+\log 4+10\log M}{2}\right\}.
\]
\end{proposition}
\begin{proof}
Over \(F\), any three of the four binary quadratics \(f_j^2\) are independent. In coordinates given by the first two of the three linear forms, the third square has a nonzero cross term. Thus there is a unique relation up to scaling, with all coefficients \(c_j\ne0\). The map
\[
 P\longmapsto [c_j f_j(P)^2]_{j=0}^3
\]
is the quadratic Veronese map followed by a linear embedding onto the zero-sum plane. Its image is a smooth conic and its logarithmic height equals twice the parameter height up to a bounded term, by applying the linear map and a left inverse. No pair sum vanishes identically. Each of three pair partitions gives at most two zeros and each octic cuts out at most sixteen points on this conic by B\'ezout. Off the fixed primes where some coefficient is not a unit and the original exceptional set, the minimum order is zero and the positive orders are at least \(2k_i\). Now apply \textup{(SH)}. The finitely many excluded parameters have bounded height for fixed marks.

For the uniform assertion choose the four indices as in Proposition~\ref{markuniform}, now using orders \(1,2,3\). With the same local indexing \(0\le j\le3\) use
\[
 c_j=(-1)^j\prod_{\substack{k<l\\ k,l\ne j}}(i_l-i_k),
 \qquad z_j=c_j(a+i_j b)^2.
\]
Expansion by minors of the matrix with columns \((1,i_j,i_j^2)^t\) gives \(\sum z_j=0\). We have \(1\le |c_j|\le M^3\). All coefficient primes divide the product of the six differences. Their total logarithmic cost is at most \(6\log M\). Off those primes the first two forms are independent modulo the prime, so the minimum is zero. If there are no geometric exclusions, \textup{(SH)} gives \(h([z])\le A_0(W+6\log M)+A_1\).

Put \(F_j=a+i_j b\), \(g=\gcd(F_0,F_1)\) and \(G=\gcd_j(z_j)\), with positive gcds. The relations
\[
 i_1 F_0-i_0 F_1=\Delta_{01}a,\qquad
 F_1-F_0=\Delta_{01}b
\]
give \(g\mid\Delta_{01}\) and \(H\le2M\max_j|F_j|\). Prime by prime,
\[
 G\mid\gcd(c_0F_0^2,c_1F_1^2)\mid c_0c_1 g^2,
 \qquad G\le M^6 M^2=M^8.
\]
As \(\max_j |F_j|^2\le\max_j|z_j|=G\exp(h([z]))\), we obtain
\[
 2\log H\le h([z])+\log4+10\log M .
\] To handle the exclusions, use the sum of the absolute coefficients as a polynomial norm. Each quadratic \(z_j\) has norm at most \(R\). In the octic equation in Section~\ref{sec:octic} the two products have norms at most \(R^2\), and their auxiliary quadratic difference has norm at most \(8R^2\). Consequently the substituted polynomial has norm at most
\[
 (8^4+5248\cdot64+81920\cdot16+262144\cdot2+192512)R^8
 <2^{22}R^8 .
\]
Each substituted pair sum has norm at most \(2R\). These homogeneous integral polynomials are nonzero by the conic argument. A primitive rational zero with both coordinates nonzero has height \(H\) at most the polynomial norm, by removing monomial factors and applying the rational root theorem. A zero with one coordinate zero has \(H=1\). This proves the maximum bound.
\end{proof}

A mixed variant uses four harmonic marks, with forms proportional after a change of variables to \(u+v,u-v,u,v\). In this order take the thresholds \(3,3,7,4\). The identity
\[
 (u+v)^3+(u-v)^3-2u^3-6uv^2=0
\]
gives a map of degree three without a base point. No two coordinates are proportional. The image degree is at most three, so it cannot coincide with an octic. The orders of the first two terms are at least nine whenever positive away from the fixed bad places. A prime meeting \(u\) contributes at least seven to the last term and one meeting \(v\) contributes at least eight. Since \(u,v\) are locally primitive, the minimum is zero. Thus the same bound of Proposition~\ref{markprop} follows under \textup{(SH)} by a cubic height comparison. To see this, put \(z=[(u+v)^3:(u-v)^3:-2u^3:-6uv^2]\). At a place \(w\) the entries are bounded above by a fixed factor times \(\max(|u|_w,|v|_w)^3\). Conversely \(v=(u+v)-u\) bounds the same cube by a fixed factor times \(\max(|z_0|_w,|z_2|_w)\). The factors are one outside the archimedean and dyadic places. Thus \(h(z)=3h([u:v])+O_F(1)\). A nonzero pair sum has at most three zeros, and pulling back the three octic equations excludes at most \(3\cdot8\cdot3=72\) further geometric points. For example one may use \(u=a+2b,\ v=2b\), giving the marks \(a+4b,a,a+2b,b\).

\section{Moving the ignored primes through the cubic estimate}\label{variableproof16}
When the marks vary, a bound based only on the size of the
discriminant pays for every prime where the marks collide.
A prescribed discriminant divisor recovers this cost for a
large outside support. The key is to reserve enough of the
available modulus for some primes of that support as well.
This leaves room for the exponential weights from the choice
of a twist.

\begin{proof}[Proof of Theorem~\ref{variable16}]\hypertarget{proof.variable16}{}
\emph{The discriminant estimate.}
Keep \(D=R(V)\) and write \(D_K=N\mathfrak d_{K/F}\). A quadratic field counted at \(W\) has a uniquely determined subset \(J\) of ramified places in \(V\) away from two. Set \(\mathfrak j=\prod_{v\in J}v\), \(m=N\mathfrak j\). Tame quadratic exponents are one, so
\[
 mR(W)\le D_K\le c_F mR(W).
\]
There are only finitely many possibilities for the local quadratic \'etale algebras at two by finiteness of the local square-class groups. In particular \(c_F\) depends only on \(F\).

Fix \(J\) and consider shells \(X\le D_K<2X\) with \(X\ge2\). On the range \(R(W)\ge D^\alpha\) we have
\[
         m^{1+\alpha}\le mD^\alpha\le mR(W)<2X .
\]
Put \(\beta_* =6597/16388\) for \(F=\Q\) and \(2/5\) otherwise.
Fix \(\max(3/8,1/(1+\alpha))<\beta<\beta_*\), possible since
\(\alpha>1/\beta_*-1\), and take an integer \(k\ge\alpha/(\beta(1+\alpha)-1)\). Order the places of \(W\) by norm, breaking ties arbitrarily. Let \(\mathfrak b\) be the product of its first \(\lfloor|W|/k\rfloor\) primes. Averaging their logarithms gives \(N\mathfrak b\le R(W)^{1/k}\), also valid for the empty product. Hence
\[
 m N\mathfrak b\le m^{1-1/k}(2X)^{1/k}
 \le (2X)^{(1+\alpha/k)/(1+\alpha)}
 \le (2X)^\beta.
\]
The squarefree ideal \(\mathfrak j\mathfrak b\) divides \(\mathfrak d_{K/F}\), and its norm is in the range of the quadratic field estimate proved in Lemma~\ref{dualshell19} or Corollary~\ref{qshell19}, as applicable. This simultaneously charges all primes of \(J\) and the selected primes of \(W\). Indeed,
\(
 L_0^{|W|}\le L_0^k (L_0^k)^{\omega(\mathfrak b)}.
\)
Each field determines \(W\) uniquely. Sum first over the possible \(\mathfrak b\), coprime to \(\mathfrak j\) and satisfying the modulus bound, and for each one enlarge the field sum by requiring only divisibility of the discriminant by \(\mathfrak j\mathfrak b\) in the shell. The resulting bound for the sum of \(L_0^{|W|}|\operatorname{Cl}(K)[3]|\) is
\[
 \ll_{F,\alpha,L_0}
 3^{|J|}\frac{X}{m}
 \sum_{\substack{N\mathfrak b\le 2X\\\mathfrak b\ {\rm squarefree}}}
 \frac{(3L_0^k)^{\omega(\mathfrak b)}}{N\mathfrak b}
 \ll_{F,\alpha,L_0}3^{|J|}\frac{X}{m}\Lambda(X)^A .
\]
The last sum is bounded by a power of \(\Lambda(X)\) by the Euler product. If \(L_0=1\), take \(\mathfrak b=(1)\) throughout. Then \(m\le(2X)^\beta\), and the same shell bound holds with \(A=0\).

The bounded discriminants cost a bounded amount. In the nonempty range \(D^\alpha\le Z\) we have \(\Lambda(c_FmZ)\ll_F\Lambda(Z)\). Indeed \(m\le D\le Z^{1/\alpha}\), and the two sums needed
to remove the shell and the choice of \(J\) are
\[
 \sum_{\substack{X\le c_FmZ\\X\ {\rm dyadic}}}
 \frac{X}{m}\Lambda(X)^A
 \ll_{F,\alpha,A} Z\Lambda(Z)^A,\qquad
 \sum_{J\subseteq\{v\in V:v\nmid2\}}3^{|J|}\le4^{|V|}.
\] Finally replace the maximum in \(G_V(W)\) by one plus the sum over fields. The extra one costs \(O_{F,L_0}(Z\Lambda(Z)^A)\) by the weighted squarefree ideal bound, increasing \(A\) if necessary. For \(L_0=1\) this extra term is \(O_F(Z)\) by the ordinary ideal count, so \(A=0\) suffices. This proves the first assertion. Keep the same \(\alpha\) for the point counts.

\emph{Uniformity of the covering construction.}
The change of coordinates in Lemma~\ref{twists10} is integral and invertible projectively outside \(V\). Indeed any three distinct reductions give a projective integral transformation to the standard triple by the unit pairwise determinants. The normalized fourth coordinate and its difference from one are units there. In bounding the number of cube and square classes the allowed valuation residues above \(V\) cost at most \(C_F^{1+|V|}\), since the auxiliary fields for these counts have degree at most two over \(F\) and their unit ranks are bounded. In the estimate for the rank, the Kummer calculation in fields of degree at most four over \(F\) adds \(O_F(|V|)\) to the dimension bound. The only varying class groups occur through \(G_V\). The rank-dependent point bound of \cite[Theorem 1.1]{dghmarks} for genus two is uniform in the cross-ratio.

For the filtered assertion, fix the designated large edge and let \(W\) be its union of failed primes. The proof of Theorem~\ref{twoedges10} now bounds the number of points per pattern by
\[
 C_F^{1+|V|+|T|}G_V(W)(H\Lambda(Y)^B)^a .
\]
There are at most three choices of designated edge. Outside \(V\) each prime of \(T\) has at most five assignments, including no failure. At primes inside \(V\) we can drop all tests for an upper bound. Absorbing the pattern count into a fixed exponential and summing over the remaining primes of \(T\) gives, for fixed \(W\),
\[
 \sum_{\substack{T\supseteq W\\R(T)\le Y}} C^{|T|}
 \ll_{F,C} C^{|W|}\frac{Y}{R(W)}\Lambda(Y)^{A_1}
\]
by the squarefree ideal estimate. By partial summation the first assertion bounds the remaining sum of \(C^{|W|}G_V(W)/R(W)\) over large \(W\) of product at most \(Y\) by \(O_{F,\alpha,C}(4^{|V|}\Lambda(Y)^{A+1})\), taking \(L_0=C\). This gives the filtered estimate. Under the uniform genus-two point bound the number of curves alone controls the count up to a fixed factor, so we can discard both filters and the entire factor \((H\Lambda(Y)^B)^a\). This proves the bound for \(N_{\rm large}\).

\emph{The remaining small conductors.}
For the unrestricted moments define \(\widetilde G(W)=G_V(W)\) if \(R(W)\ge D^\alpha\), and \(\widetilde G(W)=1\) otherwise. The first assertion and the weighted ideal estimate give
\[
 \sum_{\substack{W\cap V=\varnothing\\ R(W)\le Z}}
 L_0^{|W|}\widetilde G(W)\ll_{F,\alpha,L_0}4^{|V|} Z\Lambda(Z)^A .
\]
For \(R(W)<D^\alpha\), the discriminant inequality gives \(D_K<c_FD^{1+\alpha}\). Hence \(G_V(W)\le\mathcal B_{F,\alpha}(D)\widetilde G(W)\) on the whole range. Factor \(\mathcal B_{F,\alpha}(D)^s\) out of the minimum over the three edges in the proof of Theorem~\ref{conditional10}. Its triangle Cauchy--Schwarz bound now involves
\[
 \left(\sum_{\substack{R(W)\le Y^2\\W\cap V=\varnothing}}
       \frac{(2C)^{|W|}\widetilde G(W)^{2s/3}}{R(W)}\right)^{3/2}.
\]
Since \(0<s\le3/2\) we have \(\widetilde G^{2s/3}\le\widetilde G\). Partial summation of the weighted estimate bounds this expression by \(O_{F,\alpha,C}(8^{|V|}\Lambda(Y)^{3(A+1)/2})\). All exponentials in \(|V|\) are absorbed in \(C_s^{1+|V|}\). With two doubles the cover count itself is \(C_F^{1+|V|+|T|}\) under the point input, and the ideal estimate suffices for each \(s>0\).

For the last substitution, each line in the vector space of cubic class characters of \(K\) gives a distinct unramified cubic extension of \(K\) inside a fixed algebraic closure. Their number is \((|\operatorname{Cl}(K)[3]|-1)/2\). Their absolute degrees are \(6[F:\Q]\) and the rational ramification is supported on the prime divisors of \(|\operatorname{Disc}F|D_K\) by the discriminant tower formula. For fields entering \(\mathcal B_{F,\alpha}(D)\) we have \(D_K\le c_F D^{1+\alpha}\). Applying \textup{(UF)} with exponent \(\epsilon/(2s(1+\alpha))\) yields \(\mathcal B_{F,\alpha}(D)^s\ll_{F,\alpha,s,\epsilon}D^{\epsilon/2}\). The fixed exponential in \(|V|\) costs at most a further \(O_{F,\alpha,s,\epsilon}(D^{\epsilon/2})\) by separating the primes of bounded norm. In the estimate for \(N_{\rm large}\) and the case of two doubles only this last elementary step is needed.

\end{proof}
This argument isolates the precise issue with a direct application of a discriminant bound of size \(D Z\). It removes the factor \(D\) at large conductor. For small conductor it retains an explicit finite maximum without asserting an unconditional subpower bound for that maximum.

\subsection{A transfer from pointwise torsion to the ramification range}
A pointwise torsion estimate changes the count of quadratic
resolvents. The gain in that count also makes it necessary to
control cubics of discriminant zero in longer boxes. We isolate
the two effects by keeping the torsion exponent as a parameter.
For a fixed number field \(F\) and \(0\le\theta\le1/3\), write
\(\mathrm{T}_\theta\) for the following input, with \(D_K\) as in
Lemma~\ref{shell18}.
\[
 (\mathrm{T}_\theta)\qquad
 |\operatorname{Cl}(K)[3]|\ll_{F,\epsilon,\theta}D_K^{\theta+\epsilon}
 \quad\text{for every quadratic }K/F\text{ and every }\epsilon>0 .
\]
\begin{proposition}[A variable torsion exponent]\label{transfer20}
Assume \(\mathrm{T}_\theta\). Then Lemma~\ref{dualshell19}
holds up to \(m\le(2X)^\beta\) for every fixed
\[
   0<\beta<\frac{1+\theta}{2+4\theta}.
\]
All conclusions of Theorem~\ref{variable16}, with their respective
additional inputs, hold for
\(\alpha>(1+3\theta)/(1+\theta)\).
In particular, \textup{(UF)} alone as a torsion input gives the
open ranges \(\beta<1/2\) and \(\alpha>1\).
\end{proposition}
\begin{proof}
As in Corollary~\ref{qshell19}, replace \(1/3\) by \(\theta\)
in the nonexceptional count of Lemma~\ref{orders19}, with no
exceptions. For a dyadic shell \([H,2H)\), this gives
\[
 \ll_{F,\theta,\epsilon}
 \frac{H^{1+\theta+O(\epsilon)}}e
 \sum_{N\mathfrak g\le \sqrt{2H}}
 \frac{N\gcd(\mathfrak g,\mathfrak e)}
      {(N\mathfrak g)^{1+2\theta}}.
\]
For \(\theta>0\) the sum is bounded above by
\(\zeta_F(1+2\theta)\sum_{\mathfrak a\mid\mathfrak e}
 (N\mathfrak a)^{-2\theta}\).
At \(\theta=0\) the sum over \(\mathfrak g\) is
truncated at \(N\mathfrak g\le\sqrt{2H}\). Expanding the gcd
norm by the upper bound
\(\sum_{\mathfrak a\mid\gcd(\mathfrak e,\mathfrak g)}N\mathfrak a\)
bounds that sum by \(O_F(2^{\omega(\mathfrak e)}\log(2H))\)
also in this case. The count of nonsingular forms is therefore
\[
       \ll_{F,\theta,\epsilon} t^2 U^{1+\theta+\epsilon}/e .
\]
Indeed the orbit cost in Lemma~\ref{skew19} is unchanged.
After the divisor sums the whole count is at most
\[
 \ll_{F,\theta,\epsilon}
 \frac{t^2 U^{1+O(\epsilon)}}{e}
 \sum_{\substack{1\le H\ll U\\ H\ {\rm dyadic}}} H^\theta .
\]
This last sum is \(O_\theta(U^\theta)\) for \(\theta>0\) and
\(O(\log(2U))\) for \(\theta=0\).
All these losses are absorbed by rescaling \(\epsilon\).

It suffices to consider \(2/5\le\beta<1/2\) subject to the
stated bound. In the range \(\mathsf B_3<m\) we have
\(\mathsf B_0\gg W_0^{2-4\beta}\). Retain only tuples of planes for
which the product of the norms at \(r=0\) is at most \(C_F \mathsf B_0\).
The norm of the nonzero leading coefficient proves the
majorization as in Corollary~\ref{qshell19}, and the same local
argument gives \(a\le C_F \mathsf B_0\) for contributing frequencies.
Consequently
\[
 P(a)\ll_F e^{-1}+\mathsf B_1^{-1}+e/W_0^2+e^2/(W_0^3t^5)
\]
saves a fixed power for \(e\le W_0^{7/5}\), using \(e\gg_F \mathsf B_0\).

For \(e>W_0^{7/5}\) use the injective map to cubics in the proof
of Lemma~\ref{dualshell19} with \(L=e/W_0\), \(U=L^4\). Now
\(t\ll W_0^{1/3}\le U\) for large \(X\). The nonsingular
cost in units of \(X/m\), before local products, is
\[
 \ll U^\epsilon\, e^{2+4\theta}/X^{1+\theta},
\]
which saves a power because \((2+4\theta)\beta<1+\theta\)
and \(U=e^4/X\ll X\). We need a sharper singular estimate for
large \(t\). A contributing cubic cannot be divisible by \(s^2\):
its last two lifts would vanish, giving \(a=e\le C_F \mathsf B_0\),
impossible for large \(X\) since \(\mathsf B_0\le W_0\).
Thus in \(f=\ell^2 l\) the coefficient of \(z\) in \(\ell\)
is nonzero.

Use the same fixed content representatives as in
Lemma~\ref{skew19}, but balance the sizes of \(\ell\) after
rescaling the variables by
\((s,z)\mapsto(t^{-1/d}s,t^{1/d}z)\). This is a change of
archimedean norms only. For dyadic product size \(J\) the two
original coefficients of \(\ell\) have respective bounds
\(O_F((Jt)^{1/d})\) and \(O_F((J/t)^{1/d})\). The second
is nonzero, so \(J\gg_F t\), and there are \(O_F(J^2)\)
choices. The rescaled cubic has size \(O_F(L^{1/d})\).
Norm comparison for products bounds the two coefficients
of \(l\) by \(O_F((Lt/J^2)^{1/d})\) and
\(O_F((L/(tJ^2))^{1/d})\). As \(l\ne0\), we have
\(J^2\ll_F Lt\). Counting in the fixed fractional ideals gives
at most
\[
 \ll_F\sum_{\substack{J\gg_F t\\J^2\ll_F Lt\\J\ {\rm dyadic}}}
       J^2\frac{Lt}{J^2}\left(1+\frac{L}{tJ^2}\right)
 \ll_F Lt\log(2X)+L^2/t^2
\]
singular forms. Dividing by \(et^2\) leaves
\(O_F(\log(2X)/(W_0t)+e/(W_0^2t^4))\), again saving a
power. The summations and passage to quadratic fields are
as in Lemma~\ref{dualshell19}.

For the conductor application one has
\[
 \frac{1}{1+\alpha}<\frac{1+\theta}{2+4\theta}
 \quad\Longleftrightarrow\quad
 \alpha>\frac{1+3\theta}{1+\theta}.
\]
Choose
\(\max(3/8,1/(1+\alpha))<\beta<(1+\theta)/(2+4\theta)\).
The argument in the proof of Theorem~\ref{variable16} uses only
the shell bound in this range and the displayed choice of \(k\)
there. Finally each line of cubic class characters supplies an
unramified cubic extension of \(K\) of absolute degree \(6[F:\Q]\)
ramified over the rationals only at primes dividing
\(|\operatorname{Disc}F|D_K\). Counting the lines as in that proof
gives \(\mathrm{T}_0\) from \textup{(UF)}.
\end{proof}

The subpower input by itself would allow a factor \(X^\epsilon\)
in the shell bound by direct summation. Here the loss is
\(3^{\omega(\mathfrak m)}\), with a constant uniform in the
individual squarefree modulus throughout each fixed open range.
The endpoint \(\beta=1/2\) under \textup{(UF)} remains a question.

\paragraph{Rounding in the rational case.}
The strict inequalities used with \(\vartheta=0.3194\) do not
represent a barrier at those rounded values. In the proof of
\cite[Section~4, following (4.6)]{ck19}, take \(\gamma=11/25\).
With \(t_\gamma=\sqrt{(1+\gamma)(3-\gamma)}/2=24/25\), the
function \(g\) defined in Section~3 of that paper gives
\[
 u=\frac{2g(\gamma)}{\log 3}
 =\frac{49\log(49/48)+\log 48}{24\log 3}
 <\frac5{27}.
\]
The last inequality is equivalent to the integer comparison
\(49^{441}<48^{432}3^{40}\). Their bound for quadratic fields
uses the larger of the two exponents
\[
 \frac{1+\gamma}{2(2+\gamma-u)}
   <\frac{243}{761},\qquad
 \frac{1+\gamma}{6(1-u)}
   <\frac{81}{275}<\frac{243}{761},
\]
up to an arbitrarily small positive loss. Both are strictly below
\(0.3194\), so one may choose a fixed \(\theta<0.3194\) in
Proposition~\ref{transfer20}. Since \((1+\theta)/(2+4\theta)\)
decreases strictly and \((1+3\theta)/(1+\theta)\) increases
strictly with \(\theta\), the same argument covers
\(\beta=6597/16388\) and \(\alpha=9791/6597\) over \(\Q\).
The respective hypotheses concerning rational points stay in force.

\section{Limitations and open problems}
There are two distinct obstacles to a first-moment formula for unrestricted mixed orders. The first is to obtain a near-linear upper bound for the sum over permitted supports. The second is to prove that the associated series of local probabilities is summable. Even a bound of size \(Y\Lambda(Y)^A\) for the first sum permits slow divergence of that series.

Theorem~\ref{cap15} crosses the half moment for the full counts
at fixed marks. Its first moment implication uses an additional
class group estimate. We have no unconditional first moment for
these two full counts over every fixed number field.

\smallskip
The count in Theorem~\ref{markmain} is uniform in the exponents and the positions with the specified collision cost. It supplies neither an effective height cutoff nor numerical values of the constants inherited from \cite{dghmarks}. In Theorem~\ref{markmobile} a change of preliminary field costs a power of the product of the corresponding primes. 

The fractional moment of Theorem~\ref{markmoment} controls the typical support in two signatures. Theorems~\ref{heightseven} and~\ref{localcut8} leave out the tail above their respective height bounds. The displayed ranges of \(\beta\) are sufficient and no optimality is claimed. The input \textup{(UF)} in Corollary~\ref{mixedum} gives an arbitrarily small fixed power loss. Even that bound for a singleton support can grow with the norm of its prime. A bound for arbitrary mixed orders with the same quantitative dependence on a single moving exceptional set remains outside this argument. 

The four-mark lower-order estimates in Section~\ref{sec:octic} depend on \textup{(SH)}. We do not infer an unrestricted lower-order count from divisibility.

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880843}{\texttt{10.5281/zenodo.25880843}}.

The programs accompanying this article check finite identities and model calculations. Running \texttt{python3 verify\_iic.py} from the \texttt{IIC/} directory of the supplement compares eight programs with their reference outputs. Use Python 3.10 or later with assertions enabled. These checks use the standard library and require no GPU.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
In that collection run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

The finite Fourier calculation in Lemma~\ref{shell18} can be
checked from the package root by running \texttt{python3 checks/growth18.py}. For the primes
\(5,7,11,13\) it enumerates all cubic coefficient vectors, tests
the union of repeated-root planes against discriminant zero and
checks the two-coordinate restriction on every nonzero dual
frequency. It also checks the elementary product bounds on a
dyadic grid. The output is in \texttt{checks/growth18.txt}.
This tests the local calculation and does not prove the estimate
for fields.

The script \texttt{checks/mark11.py} checks two local orders in Theorem~\ref{conic11} on \(X^2+Y^2=Z^2\) for eight primes from 7 to 31. In the first model it uses \(X=\sqrt p\,x\), \(Z=1\) and the lift \(Y\equiv1\bmod p\). The second model uses the integral parametrization \((1-t^2,2t,1+t^2)\) at \(t=2+px\). For all 10,612 triples of distinct \(x\) in \(1,\ldots,p-1\), the orders equal \(3/2\) and \(3\), respectively. These are local checks of the determinant estimates. The optimizing cost calculation is also sampled at 301 proportions. Use ordinary Python with assertions enabled.

The rational interval checks in \texttt{checks/cross14.py} and \texttt{checks/cross15.py} bound the angular rates, including the comparison with \(1/2\). The program \texttt{checks/cross16.py} includes an enumeration of the possible final coefficients of binary cubics with zero discriminant over four small finite fields. The programs shared with other papers retain their complete reference output.

The script \texttt{checks/support6.py} compares direct moments of a finite model with the coprime multiplicity calculation for \(1\le j\le4\). Its support list has repetitions. The largest run uses \(15^4\) ordered tuples. This tests the combinatorics of Section~\ref{supportmeanproof}.

The proofs use exact identities and estimates. Run \texttt{python3 checks/iic\_tests.py} with Python 3.10 or later and its standard library. The output in \texttt{checks/iic\_tests.txt} records 6,199 hyperbolic examples among lists of length three to five with exponents from one through eight at \(p=2,3,5,7,11\). The script checks the truncations and genera, five mixed profiles, six doublings, the octic identity and the conic coefficient bound. For four indices in \(0,\ldots,9\), \(|a|\le5\), \(1\le b\le5\), with primitive pair and no zero term, it also checks 7,686 instances of the choice of a linear relation. The companion script \texttt{checks/marks5.py} checks 42,268 hyperbolic lists for selection of preliminary triples and the strict inequality after removing factors. It also checks 734 split four-point fibers over finite fields. Its output is in \texttt{checks/marks5.txt}. These CPU checks are illustrative. They play no role in the universal arguments.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The declarations beginning with \texttt{octic} in \texttt{RingIdentities.lean} check the polynomial steps in Section~\ref{octicgeometry}. In \texttt{DiscreteBounds.lean}, \texttt{roundedExponent} verifies \(49^{441}<48^{432}3^{40}\), while \texttt{capFirst} and \texttt{capSecond} check the rational margins in the proof of Theorem~\ref{cap15} once the angular bound is supplied. These checks are independent of the input \textup{(SH)}.

\section*{Acknowledgments}
We thank F. Fidanza for discussions that motivated the question about mixed orders.

\section*{Provenance}
ChatGPT and Codex assisted with literature searches, proofs, adversarial checks, computations and drafting. The external formal developments have not been replayed here.

\end{document}